\documentclass[11pt,letterpaper,twoside]{article}
\usepackage[letterpaper,textwidth=6.22in,textheight=9.15in,centering,headheight=15pt,headsep=17pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{fancyhdr}
\usepackage{xcolor}
\definecolor{ink}{RGB}{22,63,88}
\usepackage[unicode,bookmarksnumbered,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Quantitative Two-Term Weyl Laws on Smooth Bounded Euclidean Domains},
 pdfauthor={Qian Peng and Peiwei Wu},pdfsubject={Spectral theory and Euclidean billiards}}
\setlist{leftmargin=*,topsep=.4em,itemsep=.22em,parsep=0pt}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\meas}{\mathsf L}
\newcommand{\Tobs}{\mathcal T}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\dif}{\mathrm d}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}
\title{\LARGE\bfseries Quantitative Two-Term Weyl Laws\\[3pt]
on Smooth Bounded Euclidean Domains}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 15, 2026; expanded December 19, 2026}
\begin{document}
\maketitle
\begin{abstract}
We estimate the sharp two-term Weyl remainder on smooth bounded
Euclidean domains by the volume of near returns of the billiard flow,
weighted by the reciprocal return time. The estimate permits tangencies
of infinite order. Each reflected Schrödinger packet has its own
observation time, and positivity controls the part of the trace left
over. The bound applies to smooth weighted traces with mixed
Dirichlet and Robin projections, allows bounded nonlocal Robin
terms and transfers to Maxwell frequencies,
mixed elasticity and Stokes flow with Navier friction.

For convex domains with real-analytic boundary we obtain
$O(\lambda^{d-1}/\log\log\log\lambda)$ in frequency units, including
at points of zero curvature. For algebraic walls in this class the denominator improves
to $\log\log\lambda$. Both estimates are independent of a
nonperiodicity theorem. Using the formal path theorem of Peng and Wu,
we obtain the latter rate on every smooth boundary contained in a
proper algebraic hypersurface, without convexity or regularity of
the defining equation.
For general smooth domains we use the
finite jet obstruction of Peng and Wu to compute a divergent saving
from bounds on signed-distance derivatives. Closing the polygon before
truncation saves one jet order. We also construct positively curved
real-analytic tables with prescribed periods and high-order returns.
Finally, a first variation reduces spatial loops to periodic rays
up to a null set. With the regular return theorem of Peng and Wu
this gives a pointwise remainder $o(\lambda^{d-1})$ at almost every
interior point. For algebraic boundaries we obtain the double logarithmic
saving at almost every interior point, with a locally square-integrable
majorant uniform in frequency.
\end{abstract}

\begingroup\small
\endgroup

\section{Introduction}\label{sec:intro}
The second term in the sharp Weyl law is a boundary term. Its size
is also the error one incurs by smoothing the counting function over
a fixed interval in frequency. To see the boundary term one has to
resolve shorter intervals, hence follow the dynamics for longer
times. A nearly tangent ray can have many reflections even in a
short time. In a nonconvex domain there is a second difficulty.
A line passing just above an obstacle can acquire an extra reflection
under a small perturbation. Its observed angles of incidence give no
warning of this event.

Ivrii \cite{I80} obtained the two-term law for the scalar Laplacian
under a measure-zero hypothesis on periodic billiards. Melrose
\cite{Mel} treated concave boundary. The scalar theory of Safarov and
Vassiliev \cite{SV} also covers higher orders and expresses the
boundary coefficient by a one-dimensional scattering problem.
The regular return theorem of Peng and Wu \cite{PW} supplies the
measure-zero hypothesis for smooth Euclidean tables. Even knowing
that every fixed iterate has a null fixed set gives no rate as the
iterate grows.

Our main estimate, Theorem~\ref{thm:C}, separates the spectral problem
from this last question. We stop each packet when it has used up a
bound on the distortion of its profile or when the ray is about to
return. The mean reciprocal time lost to reflection is small. A
positive resolution of the identity lets us use the remaining times
without differentiating the stopping rule. We then estimate the
volume of near returns by three methods. The analytic argument uses the
length of the next chord to measure transverse displacements.
For algebraic walls, counting complex solutions on a line improves
the propagation of small values. The
smooth argument uses the finite jet theorem of \cite{PW}.
For nonconvex algebraic walls we bound the volume of a projection
that includes all transverse choices of hits. Even if the wall has
arbitrary real coefficients, a ball contained in this projection
can be tested by an integer polynomial system.

\subsection{Conventions and the two billiard inputs}
Let $\Omega\subset\R^d$ be bounded with $C^\infty$ boundary $Y$, $d\ge2$.
Write $V=|\Omega|$, $S=|Y|$ and
\[
 \omega_j=|B^j|=\frac{\pi^{j/2}}{\Gamma(1+j/2)},\qquad
 a_j=\frac{\omega_j}{(2\pi)^j},\qquad b_d=\frac14a_{d-1}.
\]
The unit normal $\nu$ points \emph{outwards}. The signed distance $r$
is positive inside, so $n=\nabla r=-\nu$ on $Y$ is the inward unit
normal. We use a closed tube strictly inside the smooth tubular
neighborhood and extend $r$ smoothly to a positive function farther
inside. The Euclidean metric identifies vectors and covectors. Put
\[
 X=S^*\Omega=\Omega\times S^{d-1},\qquad dL=dx\,dS(v),
 \qquad \meas(A)=\int_A dL .
\]
Here $dS(v)$ is ordinary sphere area. Thus $\meas(X)=d\omega_d V$.
We reserve the integer $L$ for the observation bound in the quantitative
estimates. A regular orbit consists of straight flights between successive
transverse first contacts, with specular reflection and no intervening
touch. The collision map $B$ takes one outgoing state to the next.

We use two consequences of the formal path theorem in the
companion preprint \cite{PW}. Their roles differ.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Regular return theorem} \cite[Theorem A]{PW}.
For each $q\ge1$ and every regular fixed point of $B^q$, some
positive-order derivative of $B^q-\id$ in local coordinates is nonzero.
For the qualitative conclusions it suffices that the regular periodic
section points have zero flux measure.
\item \emph{Finite jet obstruction} \cite[Appendix A]{PW}.
For fixed $d,q$, the polynomial tests $T_j(d,q)$ of
Section~\ref{sec:test} have a first infeasible index $N(d,q)$.
Real quantifier elimination finds it by testing successive orders.
In particular the assertion concerns jets with independent contact
germs and includes rank and positivity conditions. It supplies no
growth bound as $q$ increases.
\end{enumerate}
Section~\ref{sec:nonconvex} also invokes the underlying formal path
theorem \cite[Theorem B]{PW} directly for algebraic mirrors.
We use these results as stated. The dynamical estimate and the
analytic convex case below are independent of that theorem.
The general smooth-domain conclusions require no extra hypothesis
on the domain, but their dependence on \cite{PW} is essential to
the proofs given here.

\subsection{Generalized rays and the sharp counting laws}
We use physical time on the unit shell. At an interior return the
position and the \emph{oriented} covector must agree. The time coordinate
is suppressed. Let $\Pi_{\rm gen}$ be the set of $z\in X$ from which
some generalized Melrose--Sjöstrand bicharacteristic returns to $z$
at some positive time.

\begin{mainthm}[Generalized periodic rays]\label{thm:A}
There exists a Liouville-null set $E\subset X$ such that the ordinary billiard
through every $z\in X\setminus E$ is complete in both time directions
and has only finitely many impacts on each compact interval, all transverse.
Every generalized bicharacteristic through $z$ agrees with this billiard
throughout its interval of definition. Moreover,
$\meas^*(\Pi_{\rm gen})=0$, where the star denotes outer measure.
\end{mainthm}

The exceptional set and the agreement assertion are independent of
\cite{PW}. Only the last assertion uses the regular return theorem.
This formulation also bounds the set obtained by requiring a complete
periodic continuation. It leaves open the choice of continuation at
a singular contact.

For order $2m$, with $m\in\N$, $m\ge1$, we count eigenvalues $\mu_j$ through $\lambda^{2m}$
with multiplicity. For a scalar Laplacian with boundary condition $b$,
write
\begin{equation}\label{eq:scalar}
 \begin{aligned}
 N_b(\lambda)&=\#\{j:\mu_j(-\Delta_b)\le\lambda^2\},\\
 R_b(\lambda)&=N_b(\lambda)-a_d V\lambda^d-\epsilon_b b_d S\lambda^{d-1}.
 \end{aligned}
\end{equation}
The signs are $\epsilon_D=-1$, $\epsilon_N=\epsilon_\sigma=1$
for Dirichlet, Neumann and $\partial_\nu u+\sigma u=0$, respectively.
Thus $\lambda=\sqrt{\mu}$ for a positive eigenvalue $\mu$ of the Laplacian,
and the two powers in eigenvalue units
are $d/2$ and $(d-1)/2$.

\begin{mainthm}[Two-term counting laws]\label{thm:B}
For the following fixed realizations the unsmoothed count has the form
\begin{equation}\label{eq:B}
 N(\lambda)=A_{\rm vol} V\lambda^d+A_{\rm surf} S\lambda^{d-1}
                   +o(\lambda^{d-1}).
\end{equation}
The assertion holds with either convention at the cutoff.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For Dirichlet, Neumann and fixed real Robin data
$\sigma\in L^\infty(Y)$ the coefficients are $a_d,\epsilon_b b_d$.
The spectral powers $(-\Delta_b)^m$ have the same coefficients.
\item For the full Dirichlet jet of $(-\Delta)^m$, $m\ge1$, they are
$a_d,B_{m,d}$, with $B_{m,d}$ given by \eqref{eq:clamp}.
Section~\ref{sec:plates} gives the three further coefficients for the
Navier, Kuttler--Sigillito and free plates.
\item For the relative and absolute Hodge Laplacians the full and
co-closed positive counts satisfy \eqref{eq:hodge}. In three dimensions
the homogeneous perfect-conductor Maxwell cavity of speed $c$ has
coefficients $1/(3\pi^2c^3),0$ for positive electric frequencies.
\item For homogeneous isotropic elasticity with the two mixed conditions
\eqref{eq:mixed} the coefficients are those of \eqref{eq:lame}.
For impermeable Stokes flow with fixed bounded Hermitian Navier friction
they are those of \eqref{eq:stokes}.
\end{enumerate}
\end{mainthm}

The proof of Theorem~\ref{thm:B} in Part~\ref{part:one} uses
Theorem~\ref{thm:A} through the regular flow.
For systems we use a single metric on transverse forms, followed by
a comparison of quadratic forms on spectral subspaces. Pure displacement
or pure traction with mode conversion, no-slip Stokes flow and general
anisotropic Maxwell systems lie outside the assertion.

\subsection{A dynamical estimate independent of the billiard inputs}
Let $z_s=(x_s,v_s)$ denote the unit-speed billiard from $z=(x,v)$,
with the outgoing convention at a hit. Write $j_z(s)$ for the number
of impacts in $(0,s]$. For $\varepsilon>0$ set
\begin{equation}\label{eq:W}
 W_{L,\varepsilon}(z)=\sup\left\{\frac{1}{1+s}:
 \begin{array}{l}
 0<s\le L,\quad 1\le j_z(s)\le L,\\
 |x_s-x|+|v_s-v|\le\varepsilon
 \end{array}\right\},\qquad \sup\varnothing=0 .
\end{equation}
Set $W_{L,\varepsilon}=0$ on the exceptional set of Theorem~\ref{thm:A}. These functions are measurable.
Indeed on each flight the velocity is fixed and the positional constraint
cuts out an interval obtained from a quadratic inequality in $s$. Intersect
it with the half-open flight interval and $(0,L]$, testing the included
endpoints with the outgoing convention. Its left endpoint, when the
intersection is nonempty, is measurable in $z$. Taking the first such
time as an infimum gives \eqref{eq:W}. All logarithms are natural.

Write
\[
 \mathcal E_\beta(\lambda)=
 \inf_{\substack{2\le L\le\log\lambda\\L\in\N}}
 \left(\frac1L+\int_X W_{L,\lambda^{-\beta}}\,dL\right).
\]
We formulate the estimate also for the componentwise Laplacian on
$\mathbb C^{r_0}$ in a fixed Cartesian frame. Here $r_0$ is
the rank. Let $P(y)$ be a smooth orthogonal projection on the wall,
$Q=I-P$, and let $\Sigma=Q\Sigma Q$ be a smooth Hermitian endomorphism.
Use the realization $A$ given by
\[
 Pu=0,\qquad Q\partial_\nu u+\Sigma u=0 .
\]
Its form is $\|\nabla u\|^2+\int_Y\langle\Sigma u,u\rangle\,dS$ on
$H^1$ with $Pu|_Y=0$. The trace inequality and compact embedding give
a semibounded self-adjoint problem with compact resolvent. The
complementary principal rows are Dirichlet and Neumann, so elliptic
regularity gives smooth eigenfunctions. For an orthonormal eigenbasis
$A\phi_j=\mu_j\phi_j$ and $\psi\in C^\infty(\overline\Omega;\mathbb C)$ put
\[
\begin{split}
 R_A^\psi(\lambda)={}&
 \sum_{\mu_j\le\lambda^2}\int_\Omega\psi|\phi_j|^2\,dx
 -r_0 a_d\lambda^d\int_\Omega\psi\,dx\\
 &-b_d\lambda^{d-1}\int_Y\psi\,\operatorname{tr}(Q-P)\,dS .
\end{split}
\]
In rank one the boundary conditions may vary between components of
$Y$. There is no interface within a component.

\begin{mainthm}[Dynamical remainder estimate]\label{thm:C}
For $0<\beta<1/2$ and either cutoff convention, as $\lambda\to\infty$,
\begin{equation}\label{eq:dynamic}
 \lambda^{1-d}|R_A^\psi(\lambda)|\le C_{A,\psi,\Omega,\beta}
 \mathcal E_\beta(\lambda).
\end{equation}
For every such $\psi$ the bound holds also with $\Sigma$ replaced
by any bounded self-adjoint operator on $Q L^2(Y;\mathbb C^{r_0})$,
interpreted through the form, with $P$ smooth. In fact changing
this term from zero changes the sharp spectral projector in trace
norm by $O(\lambda^{d-1}\mathcal E_\beta(\lambda))$. It applies in particular to
$R_b$ in \eqref{eq:scalar}. The remainders in \eqref{eq:hodge},
\eqref{eq:maxwell}, \eqref{eq:lame} and \eqref{eq:stokes} satisfy
the same bound after multiplication by $\lambda^{1-d}$, with constants
depending on the fixed problem. No nonperiodicity theorem is used.
\end{mainthm}

The integral is at most the volume of the union of the near returns.
The weight discounts late returns. For example, a bound $O(L^{-1})$
on this integral for admissible $L\asymp(\log\lambda)^\alpha$,
$0<\alpha\le1$, gives $R_b=O(\lambda^{d-1}(\log\lambda)^{-\alpha})$.
This log-power conclusion requires the stated additional estimate.

Variable observation times occur already in Ivrii
\cite[Theorem~7.4.6, p.~684]{I1}. On microlocal pieces of scale
$\gamma$ he permits separate times $T_{*i}$ under (4.5.28), (4.5.30),
(4.5.31) and the propagation hypotheses of Theorem~2.4.17 or 3.5.3.
He obtains (4.5.32)--(4.5.34) with the factor term $C'h$ replaced
by $C'h\gamma^{-2}$. In \eqref{eq:dynamic} the retained packets and
their stopping times need only be measurable. We charge the cost of
near tangencies, including near misses, to an integrated $O(L^{-1})$
term. The remaining integral uses the actual return distances and
times, with no derivative bounds to verify on a prescribed partition.
The system assertions use the single-speed Hodge problem. We pass to
the two speeds of mixed elasticity only after taking the count.

\subsection{Rates from boundary data}
Let $M_k\ge2$ be nondecreasing integers bounding all absolute coordinate
derivatives of $r$ through order $k$ on the fixed closed tube. Set
\[
 n_q=\max\{1,N(d,q)-1\}.
\]
The loss of one degree in the normal equations of the polynomial
test allows this improvement over using $N(d,q)$ itself.
With the positive integers $p(d,q)$ specified by \eqref{eq:exponents},
define
\begin{equation}
 B_q(L)=L^4 M_{n_q+2},\qquad
 D_\Omega(L)=\max_{1\le q\le L}n_q\bigl(p(d,q)+3\bigr)\log B_q(L).
 \label{eq:complexity}
\end{equation}
For fixed $\beta$ as in Theorem~\ref{thm:C} put
\begin{equation}\label{eq:rate}
 \Psi_\Omega(\lambda)=
 \max\bigl(\{1\}\cup\{L\in\N:2\le L\le\log\lambda,\
                   D_\Omega(L)\le\beta\log\lambda\}\bigr).
\end{equation}

\begin{mainthm}[Quantitative rates]\label{thm:D}
Let $R$ be any of the remainders in Theorem~\ref{thm:C}.
On every smooth bounded domain as above,
$\Psi_\Omega(\lambda)\to\infty$ and
\begin{equation}\label{eq:quant}
 |R(\lambda)|\le C\lambda^{d-1}/\Psi_\Omega(\lambda).
\end{equation}
More precisely,
\begin{equation}\label{eq:sum}
 \lambda^{1-d}|R(\lambda)|\le C
 \inf_{\substack{2\le L\le\log\lambda\\ L\in\N}}
 \left(\frac1L+\sum_{q=1}^L B_q(L)^{p(d,q)}\lambda^{-\beta/n_q}\right).
\end{equation}
These estimates use the finite jet obstruction. They include nonconvex
domains with glancing contact of infinite order.
Independently of both inputs from \cite{PW}, if $\Omega$ is convex
with real-analytic boundary, then
\begin{equation}\label{eq:analytic}
 |R(\lambda)|\le C\lambda^{d-1}(\log\log\log\lambda)^{-1}.
\end{equation}
This includes zero curvature. If moreover $Y$ lies in the zero set
of a nonzero real polynomial, then
\begin{equation}\label{eq:algebraic}
 |R(\lambda)|\le C\lambda^{d-1}(\log\log\lambda)^{-1}.
\end{equation}
With \cite[Theorem B]{PW}, \eqref{eq:algebraic} holds more generally
whenever a nonzero real polynomial vanishes on $Y$. Neither convexity
nor a nonvanishing gradient is needed in this last assertion.
No arithmetic condition on the coefficients is imposed.
Constants may depend on the fixed
problem, weight, domain and $\beta$. All bounds hold with either
cutoff convention. In the smooth estimates one may alternatively use
$n_q=N(d,q)$ throughout, recomputing $p(d,q)$ with that choice.
\end{mainthm}

For an effective choice take $\beta=1/4$. Given the integer derivative
majorants, the searches of Sections~\ref{sec:test} and~\ref{sec:branch}
return, for any requested integer $L\ge2$, the integer threshold
\[
 \Lambda_\Omega(L)=\max_{1\le q\le L} B_q(L)^{4n_q(p(d,q)+3)}.
\]
Indeed $\lambda\ge\Lambda_\Omega(L)$ is equivalent to the test on
$D_\Omega(L)$ and already implies $L\le\log\lambda$ by
\eqref{eq:exponents}. These thresholds increase to infinity. Successive
comparisons compute \eqref{eq:rate} exactly at integer or rational
frequencies. At a real frequency a certified positive integer lower
bound gives a certified lower bound for the saving, avoiding equality
tests at jumps. The algorithm returns neither the implicit constant
nor the initial scale in \eqref{eq:quant}. Common majorants give a
common rate function.

If $D_\Omega(L)=O(L^A)$ for $A\ge1$, choosing
$L=\lfloor c(\log\lambda)^{1/A}\rfloor$ with $c$ small gives the log
power $1/A$. Smoothness, even supplemented by strict convexity or
finite contact, supplies neither the majorants algorithmically nor a
useful upper growth estimate on $n_q$. In the other direction,
Theorem~\ref{thm:orders} constructs positively curved real-analytic tables with a
regular $q$-gon whose return agrees with the identity through degree
$\lfloor q^{1/(d-1)}\rfloor-2$ when $q\ge3^{d-1}$. Proposition~\ref{thm:closing} also gives a finite test for the largest
order realizable on a single smooth table. For periods two and three
the maxima are one and two in every dimension, respectively. We claim no universal
positive log power or optimality of the rates.

\subsection{Loops and local spectral asymptotics}

The diagonal of a spectral projector detects a return to the same
\emph{point}, even with a different final direction. Let
$\mathcal L_{\rm gen}\subset X$ consist of states $(x,v)$ from which
some generalized ray returns to $x$ at a positive time, and put
$\mathcal L(x)=\{v:(x,v)\in\mathcal L_{\rm gen}\}$. For the scalar
Laplacian $A$ impose Dirichlet conditions on $\Gamma_D$ and
$\partial_\nu u+\sigma u=0$ on $\Gamma_R$, with $\sigma$ real and
smooth. Here $Y=\Gamma_D\sqcup\Gamma_R$ is a partition into unions
of whole boundary components, possibly empty. This includes the pure
Neumann problem. In an orthonormal eigenbasis write
\[
 A\phi_j=\mu_j\phi_j,\qquad
 e_A(\lambda;x,x)=\sum_{\mu_j\le\lambda^2}|\phi_j(x)|^2 .
\]

\begin{mainthm}[Loops and local Weyl laws]\label{thm:E}
On every domain as above, $\meas^*(\mathcal L_{\rm gen})=0$.
For Lebesgue almost every $x\in\Omega$, $\mathcal L(x)$ has sphere
measure zero and
\begin{equation}\label{eq:local}
 e_A(\lambda;x,x)=a_d\lambda^d+o(\lambda^{d-1}).
\end{equation}
For every $\psi\in C^\infty(\overline\Omega;\mathbb C)$,
\begin{equation}\label{eq:weighted}
\begin{split}
 \int_\Omega\psi(x)e_A(\lambda;x,x)\,dx
 &=a_d\lambda^d\int_\Omega\psi\,dx\\
 &\quad+b_d\lambda^{d-1}
 \left(\int_{\Gamma_R}\psi\,dS-\int_{\Gamma_D}\psi\,dS\right)
 +o(\lambda^{d-1}).
\end{split}
\end{equation}
More precisely, at every $x$ where almost all directions have
regular complete trajectories without spatial returns,
\[
 \lim_{\substack{\lambda\to\infty\\y\to x}}
 \lambda^{1-d}|e_A(\lambda;y,y)-a_d\lambda^d|=0 .
\]
The error in \eqref{eq:weighted} is bounded quantitatively as in
Theorems~\ref{thm:C} and~\ref{thm:D}. All conclusions hold also for
the open cutoff. If a nonzero real polynomial vanishes on $Y$, then
for every compact $K\Subset\Omega$,
\begin{equation}\label{eq:rms}
 \left\|\sup_{\lambda\ge e^e}
  \frac{\log\log\lambda}{\lambda^{d-1}}
  |e_A(\lambda;x,x)-a_d\lambda^d|\right\|_{L^2(K,dx)}<\infty .
\end{equation}
In particular the double logarithmic saving holds for almost
every $x$, with a constant depending on $x$. The supremum can be
taken over rational frequencies by one-sided continuity, including
the lower endpoint separately. This last estimate uses \cite[Theorem B]{PW} even for convex tables.
In the Dirichlet unit three-ball \eqref{eq:local}
fails at its center.
\end{mainthm}

For the local spectral function on a closed manifold the loop
criterion is classical. For quantitative estimates under a
non-looping hypothesis see \cite[Theorem~3]{CG}. See Sogge and Zelditch
\cite[Theorem~1.2]{SZ} for the Laplacian and Ivrii
\cite[Theorem~2.14(i), p.~394]{I16} in the interior setting of
his Theorem~2.6(ii). For reflected rays we give the
passage to the sharp local cutoff directly. A symplectic identity
reduces loops, up to a null set, to the periodic returns of
Theorem~\ref{thm:A}. The local estimate then uses propagation only
on compact families of transverse rays. Short reflected loops can
shrink to zero length at the wall. For \eqref{eq:weighted} we instead
insert the weight in the positive packet decomposition from the start.

\subsection{Plan of the proof}
Part I first counts impacts with their times. This excludes finite-time
accumulation before one chooses any singular continuation. We then
reduce arbitrary return times to a countable family of collision
itineraries. After computing the scalar and plate coefficients, we
separate exact and co-closed modes. The key estimate for physical
boundary conditions bounds the number of eigenvalues crossing a
frequency cutoff under a boundary form perturbation.

Part II develops \eqref{eq:dynamic} from short-time spectral information.
For smooth geodesic flows Canzani and Galkowski \cite{CG} relate Weyl
remainders to near-periodic geodesics by geodesic beams. Savale
\cite{Sav} treats elliptic semiclassical pseudodifferential operators.
Reflection introduces singularities of the return map. Ivrii
\cite[\S\S 3.5, 7.4]{I1} treats transverse propagation under separation
and derivative hypotheses. Here a collar controls even near misses.
The stopping rule bounds the accumulated losses in the packet
profiles. Positivity then allows the use of a different time interval
for each ray. We estimate the near-return volume first by polynomial tests on
jets and then by
analytic continuation on a connected part of the collision space.
Section~\ref{sec:nonconvex} then treats algebraic walls with
multiple branches.
Finally Section~\ref{sec:pointwise} combines the loop argument of
Section~\ref{sec:loops} with packet propagation. A moment bound for impact counts allows
a single local majorant to work for all large frequencies.

\part{Periodic rays and spectral coefficients}\label{part:one}

\section{Transverse trajectories and the exceptional set}\label{sec:regular}

\subsection{The collision section and its flux}\label{sec:flux}

Use outgoing velocities pointing into the domain,
\[
M=\{(y,v)\in Y\times S^{d-1}:v\cdot\nu(y)<0\},
 \qquad d\mu=|v\cdot\nu(y)|\,dS_y\,dS(v).
\]
The tangential component $\eta=v^\flat|_{T_yY}$ identifies $M$ with $B^*Y$. Orthogonal
projection of the hemisphere onto the unit tangent ball has Jacobian $|v\cdot\nu|$.
Hence $\mu$ is canonical cotangent volume and $\mu(M)=\omega_{d-1}S$.

Let $\ell(y,v)$ be the first positive boundary time. It is positive by transversality at
departure and bounded by $\operatorname{diam}\Omega$ by boundedness. First contact
includes a mere touch. The sets $\{\ell>c\}$ are open for $c>0$ by the inward pointing
condition at departure and compactness of the remaining subsegment. In particular $\ell$
is measurable. For $0<s<\ell(y,v)$ the map
\begin{equation}\label{eq:suspension}
F(y,v,s)=(y+sv,v),\qquad F^*dL=d\mu\,ds
\end{equation}
is one-to-one. Its inverse takes the first backward contact, when transverse. The
determinant follows by adjoining $v$ to a tangent frame of $Y$ at fixed velocity. These
local coordinates are smooth by the implicit function theorem. A transverse first hit
persists as the first hit locally because a compact subsegment away from both endpoints
has positive distance from $Y$.

On the open set of transverse arrivals define $B(y,v)=(y',v')$ by first contact and
specular reflection,
\[
y'=y+\ell v,\qquad v'=v-2(v\cdot\nu(y'))\nu(y').
\]
Backward flight after undoing reflection gives the inverse on the image. If
$\theta=\eta\,dy$ is the canonical one-form, then
\[
d\ell=v\cdot(dy'-dy)=B^*\theta-\theta.
\]
Exterior differentiation and top exterior power give $B^*\mu=\mu$ on its domain. This
computation does not require the two endpoints to parametrize all chords globally.

\subsection{Tangency of arbitrary order}\label{sec:tangent}

Let $U$ be the unit tangent bundle of $Y$. All interior states on lines that are tangent
somewhere on $Y$ belong to the image of
\[
U\times\mathbb R\longrightarrow \mathbb R^d\times S^{d-1},
 \qquad (y,w,s)\longmapsto (y+sw,w).
\]
The source has dimension $(d-1)+(d-2)+1=2d-2$, strictly less than $2d-1$. Its image is
null by a countable cover by compact coordinate pieces and the Lipschitz image estimate.
This also treats $d=2$, when the unit tangent fiber is discrete. It bounds both first
forward and first backward tangencies.

The section set $G_{\rm tan}$ with a tangential next contact is measurable since the
contact point is measurable. Every open flight over $G_{\rm tan}$ lies in the preceding
null image. By \eqref{eq:suspension}, $\int_{G_{\rm tan}}\ell\,d\mu=0$, hence
$\mu(G_{\rm tan})=0$. Time reversal on the outgoing section sends $(y,v)$ to
$(y,-R_yv)$, with $R_y$ the orthogonal reflection in $T_yY$. This preserves $\mu$ and
exchanges forward and backward singular contacts. Since every regular branch of $B$ and
its inverse preserves volume, the data with a tangency after any finite number of
regular flights form a null set in either direction. The union is countable. Suspending
these section sets by \eqref{eq:suspension} and adding initial backward tangencies
proves the corresponding interior assertion.

\subsection{Finite-time accumulation}\label{sec:accumulation}

For $T>0$, let $D_j(T)$ consist of initial interior data whose first $j$ impacts occur
transversely, with no intervening contact, at times $0<t_1<\cdots<t_j<T$. Only the
indicated initial segment is required. These sets are open and nested. Write $z_j$ for
the outgoing state of impact $j$.

\begin{lemma}[Impact count]\label{thm:imp}
With $K_T=\sum_{j\ge1}\mathbf{1}_{D_j(T)}$ one has
\begin{equation}\label{eq:impact}
\int_X K_T\,dL\le T\omega_{d-1}S,\qquad
 \meas\{K_T\ge n\}\le\frac{T\omega_{d-1}S}{n}.
\end{equation}
\end{lemma}
\begin{proof}
Map each $D_j(T)$ to $M\times(0,T)$ by $z\mapsto(z_j,t_j)$. For $j=1$ the inverse uses
the incident velocity $R_{y_1}v_1$ and travels backwards for $t_1$. Reflection at fixed
$y_1$ preserves the absolute normal flux, so \eqref{eq:suspension}, with the direction
reversed, gives the volume identity $dL=d\mu\,dt_1$. Each further step is
\[
(w,t)\longmapsto(Bw,t+\ell(w)).
\]
Its derivative is block triangular and preserves $d\mu\,dt$. The images of the maps,
even for different $j$, have no overlap. From a given outgoing state and a given elapsed
time, the regular backwards path is forced for that whole time whenever a preimage
exists. Its endpoint is interior, and counting its impacts including the prescribed
terminal collision recovers $j$. Thus the disjoint union embeds by local diffeomorphisms
preserving volume. Summation gives the first bound, and the second follows by
integration on $\{K_T\ge n\}$.
\end{proof}

In particular $\meas\{K_T=\infty\}=0$. Taking integer $T$ and reversing the velocity
excludes all finite accumulation times in either direction. No bound from below on the
free path, or assumption about the state at the limiting time, has entered
\eqref{eq:impact}.

One can also prove the corresponding claim on the collision section, as in
\cite[\S~18.3]{PW}. After deletion of all finite singular iterates in both directions,
$B$ is an invertible measure-preserving transformation on a conull set of finite
measure. For each $j$ almost every point of $\{\ell\ge1/j\}$ returns to this set
infinitely often forwards and backwards by recurrence. The union of these sets covers
the section, so the sums of flight lengths diverge in both directions almost everywhere.
This also proves nonaccumulation for section data.

Let $E$ be the union of the finite-stage tangency and accumulation exceptions just
proved null, in both directions. Every state outside $E$ has the complete regular
trajectory asserted in Theorem~\ref{thm:A}. At every finite stage boundedness guarantees
a next hit. Divergence of the impact times guarantees that the construction fills the
time axis.

Translation in the flight coordinate preserves the product measure until a hit.
Across a hit the change of variables is $(w,s)\mapsto(Bw,s-\ell(w))$,
again of Jacobian one in the product volume. Partitioning by the finite
number of hits in a fixed time interval shows that the resulting
almost-everywhere flow preserves $dL$. Its inverse is the negative-time
flow. At a fixed time the data landing on the section are null, by the
same time coordinate used in Lemma~\ref{thm:imp}. This construction,
also described in \cite[Theorem~7.4.8]{I1}, supplies the invariant flow
used in Part~\ref{part:two}.

\section{Generalized rays and the return set}\label{sec:rays}

\subsection{Propagation at a hyperbolic boundary point}\label{sec:hyperbolic}

For the wave symbol $\tau^2-|\xi|^2$, take a nonzero characteristic, fix the sign of
$\tau$, normalize $|\tau|=1$, and use physical time, with the orientation giving
velocity $v$. Equivalently use the spatial Hamiltonian $|\xi|$ on the unit shell. At the
boundary one retains the tangential covector $\eta$ and identifies the two normal lifts
when they exist. Recall the following local clauses of the Melrose--Sjöstrand definition
\cite{MS1,MS2}. A convenient modern statement is given by Burq and Sun
\cite[Definition~4.2 and Remark~4.3]{BS}.

\begin{enumerate}
\item The compressed curve is continuous, and in the interior its lift is an ordinary
bicharacteristic.
\item A hyperbolic boundary hit ($|\eta|<1$) is isolated locally in time, with incoming
and outgoing lifts over the same boundary point and the same tangential covector.
\end{enumerate}

In boundary normal coordinates the two roots are $\xi_\nu=\pm\sqrt{1-|\eta|^2}$. The
incoming root points out of $\Omega$ and the only outgoing root into $\Omega$ is its
opposite. Hence the continuation at such a hit is the specular one. The glancing set is
$|\eta|=1$. No rule about which of several continuations at glancing must be selected is
needed here. In particular we use no global theorem asserting uniqueness of the
compressed flow at contacts of infinite order.

Fix $z\notin E$ and any finite interval containing the initial time. From $z$ the
interior Hamilton equation forces a straight segment up to the first ordinary hit or the
end of the interval. Continuity forces the same boundary point and tangential covector
at the hit. The hit is hyperbolic, so clause 2 forces the next segment. Induction
terminates on this interval by \eqref{eq:impact} and the definition of $E$. The reverse
argument works for negative times. This proves agreement with \emph{every} generalized
continuation on its domain. A boundary glide entered from the interior, a tangency of
infinite order, or an accumulation followed by a new branch therefore requires initial
data in $E$.

\subsection{Reduction to a countable union}\label{sec:countable}

For each $q\ge1$ the domain of $B^q$ consisting of $q$ regular first contacts is open.
In local coordinates near a fixed point consider a component $g$ of $B^q-\mathrm{id}$.
By \cite[Theorem A]{PW} we may choose $g$ and a multi-index $\alpha$ of minimal positive
order for this component with $\partial^\alpha g\ne0$ at the point. Write
$\alpha=\beta+e_i$. The point lies on
\[
\{\partial^\beta g=0,\ \partial_i\partial^\beta g\ne0\},
\]
a smooth hypersurface. One may use a countable atlas on $M$, restricting each chart to
points with image in that chart. Components, multi-indices and iterates form countable
families. Taking fixed points only on regular domains, we conclude that
\begin{equation}\label{eq:pm}
P_M=\bigcup_{q\ge1}\operatorname{Fix}(B^q),\qquad \mu(P_M)=0.
\end{equation}

A regular return in the interior must encounter at least one boundary point because a
unit-speed straight line cannot close in positive time. The previous outgoing state of
the returning point is the same as at departure by uniqueness of the previous straight
segment. The positive finite number $q$ of intervening impacts thus gives $B^q w=w$ for
this state. In particular
\begin{equation}\label{eq:inclusion}
\Pi_{\rm gen}\ \subset\
 E\ \cup\ F\{(w,s):w\in P_M,\ 0<s<\ell(w)\}.
\end{equation}
The image on the right is null by \eqref{eq:suspension} and \eqref{eq:pm}. This proves
Theorem~\ref{thm:A}, including the existential quantifier over branches and over all
real periods. There is no uncountable union of fixed-time null sets. The hypersurface
argument of \cite[Theorem A]{PW} bounds the dimension of the \emph{regular} flow returns by $2d-2$ and gives no
such bound for $E$.

The same conclusions about nullity hold on $S^*\overline{\Omega}$ with interior
Liouville volume extended across $Y$, since the added base points have zero volume. For
the separate transverse section measure one uses \eqref{eq:pm} and the section
recurrence argument. Polar coordinates give the corresponding nullity for nonzero
covectors of arbitrary length, since changing speed only reparametrizes each path. No
conclusion about intrinsic measure on a boundary gliding flow is required.

\subsection{From spatial loops to periodic trajectories}\label{sec:loops}

We prove the geometric part of Theorem~\ref{thm:E}. Eliminate the
unknown return time by projecting $x$ onto the last outgoing line.
This keeps the first variation of the length available even off the
loop set.

On the open set of initial data with $q\ge1$ regular first contacts,
let $P_0=x$, $P_1,\ldots,P_q$ be the successive points and
$u_0=v,u_1,\ldots,u_q$ the directions after them. Set
\[
 s=(x-P_q)\cdot u_q,\quad F_q=P_q+s u_q-x,\quad
 L_q=\sum_{i=1}^q |P_i-P_{i-1}|+s .
\]
These functions are smooth. A loop on the next flight has $F_q=0$
and $s>0$, with no further contact before the endpoint. We use only
this implication. Since $(u_{i-1}-u_i)\cdot\dif P_i=0$ at every reflection,
the first variation telescopes to
\[
 \dif L_q=-v\cdot\dif x+u_q\cdot\dif P_q+\dif s
         =(u_q-v)\cdot\dif x-F_q\cdot\dif u_q .
\]
Here $\dif s=u_q\cdot(\dif x-\dif P_q)+(x-P_q)\cdot\dif u_q$
and $u_q\cdot\dif u_q=0$.
Taking the exterior derivative gives
\begin{equation}\label{eq:loopform}
 \sum_j \dif(u_q-v)_j\wedge \dif x_j
       =\sum_j \dif(F_q)_j\wedge \dif(u_q)_j .
\end{equation}

Where $\dif F_q\ne0$, the zero set is contained locally in a smooth
hypersurface, by using one component. At a zero with $\dif F_q=0$
test \eqref{eq:loopform} on $(0,V),(W,0)$ for $V\perp v$ and
arbitrary $W\in\R^d$. We obtain $D_vu_q[V]=V$. Thus $u_q$ is
orthogonal to $v^\perp$ and equals either $v$ or $-v$. In the latter
case $u_q+v=0$ has derivative $2V$ in every vertical direction $V$.
There is a nonzero such $V$ since $d\ge2$. These retracing loops
are again locally contained in a hypersurface. In the former case
every actual loop is periodic in phase space.

The hypersurface covers may be taken countable by second
countability. Outside $E$ in Theorem~\ref{thm:A} every generalized
loop has one of these finite itineraries. Taking the union over $q$
and adding $E$ and $\Pi_{\rm gen}$ proves the asserted outer
nullity. Take a Borel null hull of this union, including also its
image under $v\mapsto-v$. Fubini gives a set $\Omega_*\subset\Omega$
of full measure where almost every direction has a complete regular
orbit with no return to $x$ in either time direction. This avoids
any measurability assumption on the possible singular continuations.

\section{The scalar Laplacian}\label{sec:scalar}

\subsection{The dynamical hypotheses in the spectral theorems}\label{sec:hypotheses}

The dynamical assumptions in the scalar spectral results can be stated
on the transverse flow. We record the identifications, since two distinct
conditions enter the higher-order applications.

In Ivrii \cite[p.~98]{I80}, periodicity is defined on a full-measure flow of transverse
geodesic billiards with locally finite itineraries. The normal in his condition $(+)$
points \emph{inwards}. For our Laplacian the lower-order interior term is zero, and the
coefficient in $(+)$ is $\gamma=-\sigma$. Condition $(-)$ is Dirichlet. His
nonperiodicity hypothesis follows already from the regular part of \eqref{eq:inclusion}.

Melrose \cite{Mel} treats concave boundary. The all-domain assertion here uses Ivrii's
theorem. The Melrose--Sjöstrand results enter through the local ray description in
Section~\ref{sec:hyperbolic}.

In the formulation of Safarov and Vassiliev \cite[\S~1.3]{SV}, the periodicity test is
Definition~1.3.7 as extended to billiards, and the nonblocking test is Definition
1.3.22. The latter excludes a positive measure of dead ends. Section~\ref{sec:regular}
verifies it directly. For the Hamiltonian $|\xi|$ there is a single reflected branch, which gives
simple reflection. Equation \eqref{eq:pm} and suspension
verify nonperiodicity. The scalar two-term theorem is \cite[Theorem~1.6.1]{SV}, with
boundary coefficient given by the half-line spectral shift. This theorem does not by
itself assert the same result for a system with several characteristic speeds.

In Ivrii \cite[\S~7.4.3]{I1}, Theorem 7.4.8 constructs the full-measure Hamiltonian
billiard. Theorem 7.4.14 uses condition (7.4.44). For $p=|\xi|^2$ at energy 1,
$dxd\xi:dp=\tfrac12 dL$, $H_p$ has speed 2, and the radial derivative of $p$ is 2. In
particular the energy is regular and microhyperbolic. The bad sets in
\cite[Remark~11.1.8]{I2}, (11.1.55)--(11.1.56), consist of returns and dead ends in the
indicated time directions. We have nullity in each direction separately. The displayed
numbering here and below follows the author's online text linked in \cite{I1}. We use
the scalar specialization, without identifying all possible generalized propagation
relations for systems.

In particular, the stronger assertion about arbitrary generalized returns in
Theorem~\ref{thm:A} is compatible with the classical formulation, which already permits
removal of exceptional starting data.

\subsection{Boundary coefficients and counting conventions}\label{sec:constants}

First let $\sigma$ be real and smooth. The Dirichlet form has domain $H^1_0(\Omega)$.
The Robin form on $H^1(\Omega)$ is
\[
q_\sigma(u)=\int_\Omega|\nabla u|^2+\int_Y\sigma |u|^2.
\]
The trace inequality $\|u|_Y\|_2^2\le\delta\|\nabla u\|_2^2+C_\delta\|u\|_2^2$ gives a
closed lower-bounded form, with compact resolvent by compact embedding. There are at
most finitely many nonpositive eigenvalues. Their treatment changes the count by
$O(1)=o(\lambda^{d-1})$. If a positive operator is desired, shift it by a fixed constant
$c$ and use
\[
N_{A+c}(\lambda)=N_A\big(\sqrt{\lambda^2-c}\big),\qquad
 (\lambda^2-c)^{j/2}=\lambda^j+O(\lambda^{j-2}).
\]
This shift is an interior scalar addition. Changing $\sigma$ does not in general
translate all eigenvalues by a constant.

The two-term theorem now applies. The principal symbol contributes
$(2\pi)^{-d}V\omega_d$. There is no interior subprincipal contribution. At tangential
frequency $|\eta|<1$ the frozen normal operator on the inward half-line is
$-\partial_s^2+|\eta|^2$. The principal boundary condition gives reflection $-1$ for
Dirichlet and $+1$ for Neumann and fixed Robin, since the rescaled Robin term is of
order $\lambda^{-1}$. With $k=\sqrt{1-|\eta|^2}$ the diagonal spectral projector
difference from the full line is
\[
\epsilon\,\frac{\sin(2ks)}{2\pi s}.
\]
Its integral over $s>0$ is $\epsilon/4$, for instance by exponential damping followed by
a limit. There is no principal half-line bound state. The set $|\eta|=1$ is negligible
in the tangential integral. Thus the boundary term is
$\epsilon(2\pi)^{1-d}S\omega_{d-1}/4$, giving $R_b(\lambda)=o(\lambda^{d-1})$ in
\eqref{eq:scalar}. The two-term theorem justifies the remainder, including the
transition through glancing. The half-line calculation identifies its coefficients.

For real $\sigma\in L^\infty(Y)$ the same form estimate applies.
Ordering the forms on $H^1(\Omega)$ and using the min--max principle gives
\[
 N_{+\|\sigma\|_\infty}(\lambda)\le N_\sigma(\lambda)
                      \le N_{-\|\sigma\|_\infty}(\lambda).
\]
Both constant Robin problems are smooth and have the same two terms.
This proves the scalar assertion for bounded coefficients.

The conventions $<$ and $\le$ give the same two terms. Indeed sandwich one count between
the other at $\lambda-\delta$ and $\lambda+\delta$ for fixed $\delta>0$, divide the
difference from the proposed expansion by $\lambda^{d-1}$, take upper and lower limits,
then let $\delta\downarrow0$. This also proves that the individual jumps are
$o(\lambda^{d-1})$.

\section{Powers of the Laplacian and plate problems}\label{sec:powers}

\subsection{Spectral powers}\label{sec:spowers}

Write $A_b=-\Delta_b$. For $m\in\N$, $m\ge1$, use cutoff $\lambda^{2m}$. The spectral powers
$A_D^m,A_N^m,A_\sigma^m$ satisfy the same two-term law as in Section~\ref{sec:scalar}
with exactly the original sign, by the spectral theorem. For even $m$ the finitely many
negative Robin eigenvalues have all been included once $\lambda$ is sufficiently large.
For smooth boundary coefficients, on smooth eigenfunctions the iterated boundary
conditions are $B(-\Delta)^j u=0$ for $0\le j<m$, with $B$ here denoting the scalar
boundary operator. These conditions must be distinguished from prescribing the full
Dirichlet jet.

\subsection{The clamped problem}\label{sec:clamped}

\begin{theorem}[Full Dirichlet jet]\label{thm:poly}
Let $P_m$ be the Friedrichs realization of $(-\Delta)^m$ with form domain
$H^m_0(\Omega)$, so $\partial_\nu^j u=0$ for $0\le j<m$. For integer $m\ge1$,
\[
\#\{j:\mu_j(P_m)\le\lambda^{2m}\}
 =a_d V\lambda^d+B_{m,d} S\lambda^{d-1}+o(\lambda^{d-1}),
\]
where, with $\varrho=|\eta|$, $k=\sqrt{1-\varrho^2}$ and $\rho_j=\sqrt{\varrho^2-e^{2\pi
i j/m}}$ chosen with positive real part,
\begin{equation}\label{eq:clamp}
B_{m,d}=(2\pi)^{1-d}\int_{|\eta|<1}
 \left[-\frac14-\frac1\pi\sum_{j=1}^{m-1}
       \operatorname{Re}\arctan\!\left(\frac{k}{\rho_j}\right)\right]\,d\eta .
\end{equation}
The arctangents are continued from zero at the threshold as described below.
\end{theorem}
\begin{proof}
The form on the zero extension has Fourier multiplier $|\xi|^{2m}$, is positive and
controls the $H^m$ norm after addition of the $L^2$ norm. The principal boundary problem
is elliptic. For example, at zero energy and $\varrho>0$ the decaying solutions are
$e^{-\varrho s}$ times polynomials of degree less than $m$, determined by the first $m$
jets. At a spectral parameter off the nonnegative axis the decaying roots are distinct
and the jet matrix is Vandermonde. The homogeneous root Hamiltonian is $|\xi|$. The two
real lifts at a transverse contact and the simple reflection law are unchanged. Thus
\cite[Theorem~1.6.1]{SV} applies by Sections~\ref{sec:regular} and~\ref{sec:rays}. Only
the boundary shift remains to be computed.

Freeze $\varrho>0$. The half-line operator $(\varrho^2-\partial_s^2)^m$ has no spectrum
below $\varrho^{2m}$ by zero extension in its form. For energy $E>\varrho^{2m}$ define
\[
k_E=\sqrt{E^{1/m}-\varrho^2},\qquad
 \rho_j(E)=\sqrt{\varrho^2-E^{1/m}e^{2\pi i j/m}},\quad 1\le j<m .
\]
In the convention $e^{izs}$ the bounded modes have distinct roots
$-k_E,k_E,i\rho_1(E),\ldots,i\rho_{m-1}(E)$. The decaying modes alone are linearly
independent on the first $m$ jets, so there are no embedded eigenvalues. At threshold
the sole multiple real root is a double root at zero, with second derivative $2m
\varrho^{2m-2}>0$. The bounded modes then consist of a constant and the $m-1$ decaying
modes. The corresponding square jet matrix is invertible, so no nonzero bounded solution
satisfies the conditions. The threshold is therefore rigid in the terminology of
\cite[\S~1.6]{SV}.

Let $p(z)$ be the monic polynomial with the $m+1$ bounded-mode roots above. The weights
$1/p'(z)$ annihilate powers $0,\ldots,m-1$ upon summing over its roots, by interpolation
of these powers. They span the one-dimensional nullspace of the jet matrix. Accordingly
the outgoing to incoming ratio is
\[
R(E)=\frac{p'(-k_E)}{p'(k_E)}
     =-\prod_{j=1}^{m-1}\frac{1-i k_E/\rho_j(E)}{1+i k_E/\rho_j(E)} .
\]
The two real modes have equal flux magnitudes. Pairing conjugate $\rho_j(E)$ shows that
$|R|=1$. For the scalar shift rule of \cite[\S~1.6]{SV} use the
formulation in \cite[Theorem~2.2, (2.6), (2.11)--(2.13)]{CFLV}.
There is one real channel above threshold, no bound state and no
bounded threshold solution. Thus the threshold multiplicity is one
and $j_*=0$ in that rule. The shift is zero below threshold and
$\arg_0(iR)/(2\pi)$ above it, with initial phase $-\pi/2$ and
initial shift $-1/4$. Since
$\operatorname{Re}(k_E/\rho_j(E))>0$, the complex arctangent continues from zero in the
right half-plane with no branch crossing. The continuous phase is
\[
-\frac{\pi}{2}-2\sum_{j=1}^{m-1}\operatorname{Re}\arctan(k_E/\rho_j(E)).
\]
At $E=1$ this gives \eqref{eq:clamp}. As $\varrho\downarrow0$
each $k_E/\rho_j$ approaches the unit circle in the open right
half-plane, where $\operatorname{Re}\arctan z=\pi/4$ for $|z|=1$
by $\arctan z+\arctan(1/z)=\pi/2$. The limiting shift is $-m/4$.
The sets $\varrho=0,1$ are null in tangential
integration for $d\ge2$. The real parts lie between $0$ and $\pi/2$, so the
integral is finite.
\end{proof}

For $m=1$ the sum is empty, so $B_{1,d}=-b_d$. For $m=2$ the angle is
$\tfrac12\arccos(\varrho^2)$. Radial integration by parts gives
\[
B_{2,d}=-b_d\left(1+\frac{\Gamma((d+1)/4)}
                                  {\sqrt\pi\,\Gamma((d+3)/4)}\right).
\]
This agrees with Buoso, Provenzano and Stubbe \cite[(3.14)]{BPS}.
The correction in units of $-b_d$ is $2/\pi$ times either side of
\[
 (d-1)\int_0^1\varrho^{d-2}\arccos(\varrho^2)\,d\varrho
   =\int_0^{\pi/2}(\cos t)^{(d-1)/2}\,dt
\]
as is seen by integrating $\dif(\varrho^{d-1})$ by parts and taking
$t=\arccos(\varrho^2)$. The beta integral gives the stated gamma quotient.

\subsection{Other plate conditions}\label{sec:plates}

For $-1/(d-1)<a<1$ take the form
\[
\int_\Omega\big((1-a)|D^2u|^2+a|\Delta u|^2\big).
\]
On $H^2\cap H^1_0$, on $\{u\in H^2:\partial_\nu u=0\}$, and on $H^2$, respectively, the
coefficients multiplying $S\lambda^{d-1}$ are
\[
-b_d,\qquad +b_d,\qquad
 b_d\left(4 f(a)^{(1-d)/4}-1-\frac{4(d-1)}{\pi}
                    \int_0^1 t^{d-2}\arctan g(t,a)\,dt\right),
\]
where
\[
\begin{aligned}
 f(a)&=4a-1-3a^2+2(1-a)\sqrt{2a^2-2a+1},\\
 g(t,a)&=\frac{\sqrt{1-t^2}\,[1+(1-a)t^2]^2}
               {\sqrt{1+t^2}\,[1-(1-a)t^2]^2}.
 \end{aligned}
\]
Take the limiting angle $\pi/2$ at an interior pole and also at
$(t,a)=(1,0)$, where the limit is taken as $t\uparrow1$ with $a=0$. The leading term and remainder are
those of Theorem~\ref{thm:poly} with $m=2$. This is the direct specialization of
\cite[Theorem B and (3.15)--(3.18)]{BPS}, whose smoothness, nonblocking and
nonperiodicity hypotheses have been checked above. In particular the free plate has its
own boundary contribution. The three domains give the Navier,
Kuttler--Sigillito and free conditions, respectively. For $a\ne0$ and $|\eta|>0$
the frozen free problem has the surface eigenvalue $f(a)|\eta|^4$,
which contributes the volume of $|\eta|<f(a)^{-1/4}$ in the
tangential integral. At zero tangential frequency a zero-energy
solution is a cubic polynomial or lower, hence cannot be a nonzero
square-integrable mode. At $a=0$ the threshold phase changes and
$f(0)=1$, giving the same expression \cite[(3.17)--(3.18)]{BPS}.

\section{Differential forms and Maxwell frequencies}\label{sec:hodge}

Write $\mathrm d$ for exterior differentiation, $\delta$ for its formal adjoint and
$\Delta_H=\mathrm d\delta+\delta\mathrm d$ for the nonnegative Hodge Laplacian. The
symbol $d$ by itself denotes the dimension. Use the same condition along the whole
boundary. Write $t$ for pullback to $Y$ and $\iota_\nu$ for contraction with the normal.
The conditions on a smooth $p$-form are
\begin{equation}\label{eq:conditions}
\begin{array}{lll}
 \text{relative }(\epsilon=-1)& tu=0,&t\delta u=0,\\
 \text{absolute }(\epsilon=+1)& \iota_\nu u=0,&\iota_\nu\mathrm du=0.
 \end{array}
\end{equation}
Let $H_p^\epsilon(\lambda)$ count the full \emph{positive} spectrum through $\lambda^2$
and $C_p^\epsilon(\lambda)$ the co-closed part ($\delta u=0$) of that spectrum. Set
$C_{-1}^\epsilon=0$, and set binomial coefficients outside their range to zero. Removing
the finite harmonic spaces avoids any topological restriction.

\begin{theorem}[Full and co-closed counts]\label{thm:forms}
For $0\le p\le d$,
\begin{equation}\label{eq:hodge}
\begin{aligned}
 H_p^\epsilon(\lambda)
 &=\binom dp a_d V\lambda^d
 +\epsilon\left[\binom{d-1}{p}-\binom{d-1}{p-1}\right]
          b_d S\lambda^{d-1}+o(\lambda^{d-1}),\\
 C_p^\epsilon(\lambda)
 &=\binom{d-1}{p} a_d V\lambda^d
 +\epsilon\left[\binom{d-2}{p}-\binom{d-2}{p-1}\right]
          b_d S\lambda^{d-1}+o(\lambda^{d-1}).
\end{aligned}
\end{equation}
\end{theorem}
\begin{proof}
We first obtain existence for the \emph{full} relative operator.
Its energy is $\|\dif u\|^2+\|\delta u\|^2$ on $H^1$ forms with
$tu=0$. In a frame parallel along normal lines write
$u=u_T+\nu^\flat\wedge u_N$. Green's formula gives $t\delta u=0$
as the natural condition. Since tangential derivatives of the zero
trace of $u_T$ vanish, this is a normal derivative of $u_N$ plus a
smooth curvature endomorphism of $u_N$. Equivalently the energy is
$\|\nabla u\|^2$ plus a bounded boundary quadratic form, by integration
by parts on smooth forms with $tu=0$ and density in this trace space
(use local frames and approximation componentwise). The trace
inequality therefore gives coercivity after a fixed shift.

The full symbol $|\xi|^2 I$ has a single eigenvalue of constant
multiplicity $\binom dp$ off the zero section. The principal boundary
rows are complementary Dirichlet and Neumann rows. On a decaying
normal mode the latter multiply the amplitude by a nonzero normal
exponent, so the complementing condition holds, also with parameter
off the nonnegative real axis. Thus we have a regular self-adjoint
elliptic system with compact resolvent and a smooth eigenbasis.
Reflection has just one geometric branch. Sections~\ref{sec:regular}
and~\ref{sec:rays} give nullity of dead ends and of all periodic
points, hence also of absolutely periodic points.

Apply Vasil'ev \cite[Theorem~1, pp.~227--229]{V86} to this full
order-two problem. See also \cite[Assumption~2.1 and Theorem~2.2]{CFLV}.
The spectral cutoff in the second-order count is $\Lambda=\lambda^2$.
Its powers $\Lambda^{d/2},\Lambda^{(d-1)/2}$ give the two powers
asserted for $H_p^-$, after removal of a finite kernel and the
cutoff comparison of Section~\ref{sec:constants}. A fixed shift has
no effect on these terms. The Hodge star gives existence for $H_p^+$.

We next split each positive eigenspace into exact and co-closed parts. For an
eigenform $u$ at $s>0$ with relative conditions,
\[
u=s^{-1}\mathrm d\delta u+s^{-1}\delta\mathrm du.
\]
Both summands obey the same boundary conditions. Indeed $t\mathrm d=\mathrm d_Y t$,
$t\delta u=0$ and $\delta\mathrm du=su-\mathrm d\delta u$.
In particular $t\dif\delta u=\dif_Yt\delta u=0$,
$t\delta\dif\delta u=s\,t\delta u=0$ and
$t\delta\dif u=s\,tu-t\dif\delta u=0$. The last remaining trace
vanishes by $\delta^2=0$. The two components are
orthogonal by Green's formula. The map $s^{-1/2}\mathrm d$ is an isometry of the
relative co-closed eigenspace in degree $p-1$ onto the exact summand, with inverse
$s^{-1/2}\delta$. In fact for a relative co-closed eigenform $v$ in
degree $p-1$, Green's formula gives
$\|\dif v\|^2=\langle\delta\dif v,v\rangle=s\|v\|^2$.
Conversely $\delta u$ is a relative co-closed eigenform whenever
$u$ is a relative eigenform. The Hodge star exchanges relative and absolute conditions and
exchanges exact and coexact summands. Equivalently, the same decomposition for absolute
conditions follows by duality. Hence
\begin{equation}\label{eq:split}
H_p^\epsilon=C_p^\epsilon+C_{p-1}^\epsilon,\qquad
 H_p^+=H_{d-p}^- .
\end{equation}
Starting with $C_0^\epsilon=H_0^\epsilon$, subtraction gives existence
inductively in every degree. At $p=d$ the positive co-closed space is
zero since both $\dif u$ and $\delta u$ vanish.

To identify the coefficients, use the first two mixed heat coefficients of Vassilevich
\cite[(5.27)--(5.30)]{Vas}. For a bundle of rank $r_0$ with $r_R$ Robin and $r_D$ Dirichlet components
the trace begins with
\[
r_0(4\pi t)^{-d/2}V+\tfrac14(r_R-r_D)(4\pi t)^{-(d-1)/2}S.
\]
For absolute conditions $r_R=\binom{d-1}{p}$ and $r_D=\binom{d-1}{p-1}$, interchanged
for relative conditions. Here $r_0=\binom dp$. A term $c\lambda^j$ in the frequency count contributes
$c\Gamma(1+j/2)t^{-j/2}$ to the heat trace by integration against $2t\lambda
e^{-t\lambda^2}\,d\lambda$. The little-oh error transfers by splitting at a fixed large
frequency. Harmonic forms add $O(1)$. Since $a_j\Gamma(1+j/2)=(4\pi)^{-j/2}$, this
determines the first line of \eqref{eq:hodge}. Subtraction in \eqref{eq:split} and
Pascal's identity give the second line. The heat computation only identifies
coefficients in an expansion whose existence was obtained from the sharp spectral
theorem.
\end{proof}

\subsection{The positive Maxwell block}\label{sec:block}

For $0\le p<d$ let $D$ be the minimal exterior derivative in degree
$p$, the graph closure on compactly supported smooth forms. Its
adjoint is the maximal distributional codifferential. Consider
\[
 \mathcal M=\begin{pmatrix}0&D^*\\D&0\end{pmatrix}
 \quad\text{on }\operatorname{Dom}D\oplus\operatorname{Dom}D^* .
\]
At frequency $\sqrt{s}>0$ the second component is $s^{-1/2}Du$,
where $u\in\operatorname{Dom}D$, $Du\in\operatorname{Dom}D^*$ and
$D^*Du=su$. Applying $\delta$ distributionally gives $\delta u=0$,
so $u$ is in the maximal codifferential domain in its degree.

To identify this weak eigenvector, let $w$ be any smooth full relative
eigenform of degree $p$. Both $w$ and $\delta w$ have zero tangential
trace and lie in the corresponding minimal derivative domains.
Indeed for either form $v$ multiply by $\chi(r/\varepsilon)$ with
$\chi=0$ near zero and $\chi=1$ above 2. In the collar,
$\dif r\wedge v=O(r)$, so the derivative of the cutoff contributes
$O(\sqrt{\varepsilon})$ in $L^2$. The omitted parts of $v$ and
$\dif v$ have the same bound. Since $\dif w$ is smooth it belongs
to the maximal codifferential domain. Adjointness now gives
\[
 \langle u,\Delta_H w\rangle
 =\langle Du,\dif w\rangle+\langle\delta u,\delta w\rangle
 =s\langle u,w\rangle .
\]
In degree zero the lower-degree terms are absent. Completeness puts
$u$ in the full relative $s$-eigenspace, hence in its smooth co-closed
part. Conversely every such $u$ gives the block eigenvector
$(u,s^{-1/2}\dif u)$ by the same cutoff argument. This preserves
multiplicities and identifies the positive count through $\lambda$
with $C_p^-(\lambda)$, without a topological assumption.

\subsection{The three-dimensional Maxwell cavity}\label{sec:cavity}

In a homogeneous medium of speed $c>0$, count positive electromagnetic frequencies once
per independent electric field. For a perfect electric conductor,
$\operatorname{curl}\operatorname{curl}E=(\lambda_j/c)^2 E$, $\operatorname{div}E=0$ and
$\nu\times E=0$ give \eqref{eq:conditions} in relative degree one. Magnetic duality
gives the absolute problem. By \eqref{eq:hodge},
\begin{equation}\label{eq:maxwell}
N_{\rm Maxwell}(\lambda)=\frac{V}{3\pi^2c^3}\lambda^3+0\cdot S\lambda^2
                                      +o(\lambda^2).
\end{equation}
The cancellation is $d-3=0$. Counting both fields independently would double the answer.
Static modes and the longitudinal kernel of unconstrained curl-curl are excluded.

\section{Stability under boundary quadratic forms}\label{sec:stability}

On a curved boundary the mixed traction conditions of elasticity differ from the
corresponding Hodge conditions by terms of order zero. A global trace inequality alone
permits frequency shifts of order one. To control the second coefficient we need a
smaller effect on the number of crossings. The following argument uses the distribution
of boundary traces in a spectral window.

\begin{lemma}[Boundary form stability]\label{thm:perturb}
Let $A\ge0$ be self-adjoint with compact resolvent, closed form $q$, and an orthonormal
eigenbasis $Ae_j=s_j^2 e_j$, $s_j\ge0$. Suppose its count through $R^2$ is
$A_0R^d+A_1R^{d-1}+o(R^{d-1})$. Let $\Gamma$ be a linear trace into a Hilbert space,
bounded in the form norm, with
\[
\|\Gamma u\|^2\le \eta q(u)+C_\eta\|u\|^2\quad(\eta>0).
\]
Put $w_j=\|\Gamma e_j\|^2$. Assume
\begin{equation}\label{eq:trace}
\sum_{s_j\le R} w_j=O(R^d),\qquad
 \lim_{\delta\downarrow0}\limsup_{R\to\infty}
 R^{-d}\sum_{|s_j-R|\le\delta R} w_j=0.
\end{equation}
Then every Hermitian form $b$ on the same domain satisfying $|b[u]|\le C\|\Gamma u\|^2$
leaves both counting coefficients unchanged for $q+b$.

There is also a quantitative comparison, independent of the assumed
two-term expansion. If
\begin{equation}\label{eq:bandmass}
 \sum_{|s_j-u|\le1} w_j\le C(1+u)^{d-1}\qquad(u\ge0),
\end{equation}
then for $R$ large and $0<h\le1$,
\begin{equation}\label{eq:bracket}
 N_A(R-h)-D(R,h)\le N_{q+b}(R)\le N_A(R+h)+D(R,h),
 \qquad D(R,h)=C'R^{d-2}(h^{-1}+\log R).
\end{equation}
The same bounds hold with strict cutoffs.
\end{lemma}
\begin{proof}
Infinitesimal form boundedness gives closedness, semiboundedness and compact form
embedding for the perturbed problem. Fix $h>0$ in frequency units. On the span $s_j\le
R-h$, the positive form $C\|\Gamma u\|^2$ measured in the inner product with squared
norm $R^2\|u\|^2-q(u)$ has trace
\begin{equation}\label{eq:weight}
\sum_{s_j\le R-h}\frac{Cw_j}{R^2-s_j^2}=o(R^{d-1}).
\end{equation}
Indeed, for $s_j\le(1-\delta)R$ it is $O_\delta(R^{d-2})$. In the remaining window
divide the trace mass there by $hR$ and use \eqref{eq:trace}, taking the limit in $R$
first. Discarding eigenvectors of this finite-dimensional positive form with eigenvalues
at least one costs at most its trace in dimension. On the rest $q+b<R^2\|\cdot\|^2$ for
nonzero vectors.

For the opposite bound take the subspace $s_j>R+h$ and decompose $u=v+w$ at $2R$, with
$w$ the high part. Write $D(u)=q(u)-R^2\|u\|^2$, which is additive on these two parts.
Then
\[
|b[u]|\le 2C\|\Gamma v\|^2+2C\|\Gamma w\|^2.
\]
For large $R$ the last term is at most $D(w)/2$, since $D(w)\ge3q(w)/4$ and the relative
bound is zero. The trace of $2C\|\Gamma v\|^2$ in the inner product with squared norm
$D$ is
$\sum_{R+h<s_j\le2R}2Cw_j/(s_j^2-R^2)=o(R^{d-1})$
by the same split. Discard the directions with eigenvalue at least $1/2$, at a cost of
at most twice this trace. On the remaining subspace $q+b>R^2\|\cdot\|^2$ for nonzero
vectors. No trace sum over arbitrarily high frequencies was used.

The min--max principle now gives
\[
N_A(R-h)-o_h(R^{d-1})\le N_{q+b}(R)
                         \le N_A(R+h)+o_h(R^{d-1}),
\]
where the subscript on the error means that $h$ is fixed. After subtracting the proposed
two terms and dividing by $R^{d-1}$ the limiting uncertainty is at most $dA_0h$. Send
$h\downarrow0$.

For \eqref{eq:bracket} retain the two trace sums in this proof.
For $h\le|s_j-R|\le1$ the denominator is at least $Rh$.
On $k<|s_j-R|\le k+1$, $1\le k\le R$, it is at least $Rk$.
Up to $2R$ each pair of unit bands has mass $O(R^{d-1})$ by
\eqref{eq:bandmass}. Summing the reciprocals proves the stated
error, including the fixed factors used in the dimension bounds.
The estimate on $w$ is uniform in $h$. The strict inequalities on
the retained subspaces give both counting conventions.
\end{proof}

\begin{lemma}[Traces on Hodge spectral subspaces]\label{thm:weights}
Condition \eqref{eq:trace} holds for the ordinary $L^2(Y)$ trace of a full Hodge
eigenbasis in \eqref{eq:conditions}, for any subcollection of such a basis, and for any
finite partition of that basis with each part rescaled by a fixed positive speed.
\end{lemma}
\begin{proof}
Let $H$ denote the full Hodge problem with
$q_H(u)=\|\dif u\|^2+\|\delta u\|^2$. Let $H_\pm$ have forms
$q_H\pm\|\Gamma u\|^2$. The form domain is $H^1$ with the essential trace condition in
\eqref{eq:conditions}. Indeed integration by parts gives the rough gradient energy plus
a smooth order-zero form on the free trace components, as follows also from the mixed
boundary description in Section~\ref{sec:hodge}. The trace inequality gives equivalence
of the shifted form norm and the $H^1$ norm. With inward normal convention $(\nabla_{\rm
in}+S_0)u_R=0$, the endomorphism on the $r_R$ free components changes to $S_0\mp I$ for
$H_\pm$. These are again smooth mixed Laplace problems.

Write $Z_B(t)=\operatorname{Tr}e^{-tB}$. Applying the spectral Jensen inequality to each
$H$-eigenvector for $H_\pm$, then using $e^x\ge1+x$, yields
\begin{equation}\label{eq:jensen}
\frac{Z_H(t)-Z_{H_+}(t)}{t}\ \le\
 \sum_j e^{-t s_j^2}\|\Gamma e_j\|^2
 \ \le\ \frac{Z_{H_-}(t)-Z_H(t)}{t}.
\end{equation}
Indeed, the diagonal matrix element of $e^{-tH_\pm}$ at $e_j$ is at least
$e^{-ts_j^2}e^{\mp t w_j}\ge e^{-ts_j^2}(1\mp t w_j)$.
The expectation of the generator is a form expectation, so the operators
need no common operator domain. The first two heat coefficients are unchanged. In the coefficient of
$t^{1-d/2}$ the endomorphism term is $2(4\pi)^{-d/2}\int_Y\operatorname{tr}S_0$ by
\cite[(5.31)]{Vas}. Both bounds therefore equal
$2(4\pi)^{-d/2}r_R S\,t^{-d/2}+o(t^{-d/2})$.

For clarity, let $K=2(4\pi)^{-d/2}r_R S$. The positive measures $R^{-d}\sum
w_j\,\delta_{s_j^2/R^2}$ have Laplace transforms tending to $K u^{-d/2}$ at every $u>0$.
This gives convergence on bounded intervals to the measure with density $K
x^{d/2-1}/\Gamma(d/2)$ on $x>0$. To see it directly, multiply by $e^{-x}$ and push
forward by $x\mapsto e^{-x}$ to $[0,1]$. All polynomial moments, including the total
mass, converge to those of the correspondingly weighted proposed limit. Polynomial
approximation gives weak convergence, and the weight can be removed on bounded intervals
since the limit has no atoms. In particular,
\[
 R^{-d}\sum_{s_j\le R}w_j\longrightarrow \frac{K}{\Gamma(1+d/2)} .
\]
The limiting mass on $[(1-\delta)^2,(1+\delta)^2]$ tends to zero as
$\delta\downarrow0$. This proves \eqref{eq:trace}. If $r_R=0$ the traces vanish
identically. Nonnegativity gives the assertion for subcollections by domination.
Replacing $R$ by $R/c$ in each part proves the assertion for fixed speeds $c>0$.
We will prove the stronger local estimate \eqref{eq:bandmass} for
these traces in Section~\ref{sec:short}, independently of the
two-term law.
\end{proof}

For scalars the comparison in Section~\ref{sec:constants} suffices.
In the systems below the comparison operator separates into Hodge
subspaces with different speeds or acts on a constrained subspace.
Even a constant boundary perturbation need not preserve that splitting.
Lemma~\ref{thm:perturb} uses the boundary mass of the unperturbed
modes, so no sharp asymptotic for the perturbed systems is needed.

\section{Mixed elasticity and Stokes flow with slip}\label{sec:systems}

In this section all speeds are constant and the mass density is one. Set $e(u)=(\nabla
u+\nabla u^{\mathsf T})/2$ and write $u=u_T+u_\nu\nu$ on $Y$. Use $W=\nabla_T\nu$ for
the shape operator, positive on the unit sphere, and $H=\operatorname{tr}W$. Take Lamé
parameters $\ell_0,\mu$ satisfying $\mu>0$ and $d\ell_0+2\mu>0$. Our convention is
\[
T(u)=2\mu e(u)\nu+\ell_0(\operatorname{div}u)\nu,\qquad
 \mathcal L u=-\mu\Delta u-(\ell_0+\mu)\nabla\operatorname{div}u .
\]
Set $c_s=\sqrt\mu$, $c_p=\sqrt{\ell_0+2\mu}$. Denote the two mixed conditions by
\begin{equation}\label{eq:mixed}
\begin{array}{lll}
 \mathrm{FD}\ (\epsilon=+1)&u_\nu=0,& T(u)_T=0,\\
 \mathrm{DF}\ (\epsilon=-1)&u_T=0,&T(u)_\nu=0.
 \end{array}
\end{equation}

\begin{theorem}[Mixed isotropic elasticity]\label{thm:el}
With cutoff $\lambda^2$ the counts for \eqref{eq:mixed} satisfy
\begin{equation}\label{eq:lame}
\begin{aligned}
 N_{\mathcal L}^\epsilon(\lambda)
 &=a_d V\big[(d-1)c_s^{-d}+c_p^{-d}\big]\lambda^d\\
 &\quad+\epsilon b_d S\big[(d-3)c_s^{1-d}+c_p^{1-d}\big]\lambda^{d-1}
       +o(\lambda^{d-1}).
\end{aligned}
\end{equation}
This agrees with the coefficients of Capoferri and Mann \cite[Theorem~1.8]{CM}.
\end{theorem}
\begin{proof}
Use the $H^1$ form domain with the essential condition in \eqref{eq:mixed}. The
reference form on one-forms is
\[
q_0(u)=\mu\|\mathrm du\|^2+(\ell_0+2\mu)\|\delta u\|^2 .
\]
With \eqref{eq:conditions} it diagonalizes in a full Hodge eigenbasis split into the
co-closed and exact parts. Indeed the terms involving $\mathrm d$ vanish on exact forms
and those involving $\delta$ vanish on co-closed forms. The Hodge eigenfunction span is
a form core, and adding $\|u\|^2$ gives equivalent form norms for $q_0$ and $q_H$. Up to
the harmonic space the reference count is therefore
\[
C_1^\epsilon(\lambda/c_s)+C_0^\epsilon(\lambda/c_p).
\]
Equation \eqref{eq:hodge} gives \eqref{eq:lame} for this count. For example in $d=3$ the
shear term in the surface coefficient is zero. The longitudinal term still carries the
boundary sign.

We verify the precise perturbation needed for traction. Put
\[
P(u)=\operatorname{Re}\int_\Omega\sum_{i,j}
             \partial_i u_j\,\overline{\partial_j u_i}.
\]
Then $\|\mathrm du\|^2=\|\nabla u\|^2-P(u)$ and
$2\|e(u)\|^2=\|\nabla u\|^2+P(u)$. The physical form satisfies
\[
q_{\rm el}(u)-q_0(u)
 =2\mu\big(P(u)-\|\operatorname{div}u\|^2\big),\qquad
 q_{\rm el}=2\mu\|e(u)\|^2+\ell_0\|\operatorname{div}u\|^2 .
\]
To see the cancellation of the interior terms, integrate the derivative
on $\bar u_i$ in each integral. Both bulk terms become
$-\operatorname{Re}\int_\Omega\bar u\cdot\nabla\operatorname{div}u$.
The difference is therefore
\begin{equation}\label{eq:curvature}
\operatorname{Re}\int_Y
 \big(\nu\cdot\nabla_{\bar u}u-\bar u_\nu\operatorname{div}u\big)
 =
 \begin{cases}
 -\int_Y\langle Wu_T,u_T\rangle &(\mathrm{FD}),\\
 -\int_Y H|u_\nu|^2 &(\mathrm{DF}).
 \end{cases}
\end{equation}
For FD, differentiate the zero normal component tangentially. For DF, extend $\nu$
constantly along normals and use $\operatorname{div}u=\partial_\nu u_\nu+Hu_\nu$ on $Y$,
since the trace of $u_T$ vanishes. This proves \eqref{eq:curvature} on smooth fields.
Smooth fields with the essential condition are dense in the form domain, by boundary
frames, approximation of the zero-trace components in $H^1_0$ and ordinary smooth
approximation of the others. Thus \eqref{eq:curvature} extends to the form domain.

The tensor $W$ is bounded by compactness. Lemma~\ref{thm:weights} applies to the two
rescaled spectral subspaces, and the trace inequality for $q_0$ follows from its form
norm equivalence. Lemma~\ref{thm:perturb} transfers \eqref{eq:lame} to $q_{\rm el}$. Its
natural conditions on the free components are precisely \eqref{eq:mixed}, by integration
by parts. The same reasoning allows a bounded Hermitian order-zero term on the free
trace.
\end{proof}

\subsection{Incompressibility and tangential friction}\label{sec:friction}

\begin{theorem}[Navier slip]\label{thm:slip}
Consider the form domain
\[
\mathcal V=\{u\in H^1(\Omega;\mathbb C^d):
             \operatorname{div}u=0,\ u_\nu=0\},
\]
in its $L^2$ closure. For constant viscosity $\mu>0$ and fixed bounded Hermitian
tangential endomorphism $K$, let the Stokes operator be defined by
\[
q_{\rm St}(u)=2\mu\|e(u)\|^2+\int_Y\langle Ku_T,u_T\rangle,
 \quad u\in\mathcal V .
\]
For smooth data the natural tangential condition is $(2\mu e(u)\nu)_T+Ku_T=0$. The
pressure drops out against $\mathcal V$. At cutoff $\lambda^2$,
\begin{equation}\label{eq:stokes}
N_{\rm St}(\lambda)=(d-1)a_d V(\lambda/\sqrt\mu)^d
             +(d-3)b_d S(\lambda/\sqrt\mu)^{d-1}
             +o(\lambda^{d-1}).
\end{equation}
\end{theorem}
\begin{proof}
Restrict the absolute Hodge form to $\mathcal V$ and multiply by $\mu$. Its positive
count is $C_1^+(\lambda/\sqrt\mu)$. To see that no extra modes enter the restriction, an
element of $\mathcal V$ is orthogonal to all gradients by integration by parts. The
exact absolute eigenforms are gradients of Neumann eigenfunctions by \eqref{eq:split}.
The expansion in the remaining Hodge eigenvectors converges in the form norm for every
element of $\mathcal V$, and these eigenvectors are themselves in $\mathcal V$. Formula
\eqref{eq:curvature} shows that the perturbation on this space is $\int_Y\langle(K-2\mu
W)u_T,u_T\rangle$. Apply Lemmas~\ref{thm:perturb} and~\ref{thm:weights} to this
subcollection of the absolute basis and use \eqref{eq:hodge}. This includes zero
friction and the absolute Hodge slip condition $K=2\mu W$.
\end{proof}

\subsection{Limits of the reduction to a single metric}\label{sec:scope}

For the Lamé system with pure Dirichlet (displacement) or pure
traction data the boundary equations couple the longitudinal and
shear polarizations. At fixed temporal frequency $\tau\ne0$ and
tangential covector $\eta$ the two normal momenta have magnitudes
$\sqrt{\tau^2/c_p^2-|\eta|^2}$ and $\sqrt{\tau^2/c_s^2-|\eta|^2}$
when real. A propagating $P\leftrightarrow S$ conversion obeys
Snell's law, with angles to the normal,
\[
 \frac{\sin\theta_P}{c_p}=\frac{\sin\theta_S}{c_s}
                         =\frac{|\eta|}{|\tau|}.
\]
Both channels are open below $1/c_p$ in this ratio. Above $1/c_p$
the $P$ mode is evanescent. The existence of two open channels does
not force every conversion amplitude to be nonzero. The
regular theorem of \cite{PW} concerns paths composed solely of ordinary specular
reflections. It gives no estimate on all switching itineraries, or on dead ends for that
branching relation. See Capoferri, Friedlander, Levitin and Vassiliev
\cite[Fact~1.5]{CFLV}. The proof of \eqref{eq:lame} avoids that hypothesis specifically
by \eqref{eq:curvature} on the two indicated domains.

Separate results for pure displacement and traction on balls,
concentric spherical shells and noncircular algebraic domains appear
in \cite[Theorem A]{Elastic}. They concern different boundary
conditions and use the branching dynamics.

No-slip Stokes imposes the additional essential constraint $u_T=0$, changing the form
domain. Lemma~\ref{thm:perturb} does not apply, and sending a fixed friction to infinity
in \eqref{eq:stokes} is unjustified. For a separate two-term law under the scalar
nonperiodicity hypothesis see \cite[Theorem 1.1]{Stokes}. Likewise \eqref{eq:maxwell} concerns the single
Euclidean speed of a homogeneous isotropic cavity. No two-term assertion for the general
branching, no-slip or anisotropic problems follows here.

The scalar argument, the half-line calculation, the Hodge decomposition
and the applications of boundary form stability together prove
Theorem~\ref{thm:B}.

\section{Model spectra and normalization}\label{sec:models}

Two examples separate features that the volume term alone cannot detect.

On an interval of length $L$ with the same positive Robin coefficient $\sigma$ at both
ends, positive frequencies obey
\[
(\sigma^2-k^2)\sin(kL)+2\sigma k\cos(kL)=0,\qquad
 k_m L=m\pi+2\arctan(\sigma/k_m),\quad m\ge0 .
\]
Indeed a solution normalized at zero is $\cos(kx)+(\sigma/k)\sin(kx)$, and the two
outward normals have opposite signs. Thus
$k_m^2-(m\pi/L)^2\to4\sigma/L$. On a unit ball the regular radial solution of degree $l$
is proportional to $t^{1-d/2}J_\alpha(kt)$ at radius $t$, $\alpha=l+d/2-1$. Its Robin
determinant is
\[
(l+\sigma)J_\alpha(k)-kJ_{\alpha+1}(k).
\]
For $\sigma=-l$ the positive roots in that sector are the order-$\alpha+1$ Dirichlet
roots, and the harmonic solid of degree $l$ gives zero. These are concrete shifts of
different kinds.

On the unit \emph{round} hemisphere of $S^d$ the geodesic flow unfolds to great circles.
At $x_k=\sqrt{k(k+d-1)}$ the Dirichlet and Neumann counts through that cluster are
$\binom{k+d-1}{d}$ and $\binom{k+d}{d}$, respectively. To see this, odd spherical
harmonics about the equator are determined by the homogeneous polynomial of degree $k-1$
giving their normal derivative there. Even ones are determined by the polynomial of
degree $k$ giving their value. The harmonic equation recursively supplies all higher
normal coefficients. Summing the two resulting multiplicity sequences separately gives
the stated counts. Here $a_d V=1/d!$ and $b_d S=1/[2(d-1)!]$. On subtracting the
proposed two terms, the two one-sided residuals divided by $x_k^{d-1}/(d-1)!$ tend to
$-1/2$ just before and $+1/2$ at the cluster, for either condition. Thus a periodic
Riemannian example fails the little-oh test. Indeed
$x_k=k+(d-1)/2+O(k^{-1})$, while the coefficients of $k^{d-1}/(d-1)!$
in the two binomial counts are $(d-1)/2$ and $(d+1)/2$.
The two proposed polynomials in $x_k$ have corresponding coefficients
$(d-2)/2$ and $d/2$. Each jump is asymptotic to
$k^{d-1}/(d-1)!$. The Euclidean half-ball has a flat disk as part of its boundary and a
different spectrum.

\part{Quantitative remainders}\label{part:two}

\section{Geometry up to a ray-dependent time}\label{sec:geometry}

We use the invariant flow of
Section~\ref{sec:regular}. In particular, the proof of
Theorem~\ref{thm:C} will use neither the nullity of periodic points
nor the sharp expansion of Part~\ref{part:one}. Two different geometric
bounds are needed. In the unit ball an orbit of normal speed $\alpha$
has chord length $2\alpha$ and can make arbitrarily many hits in unit
time. In a nonconvex domain even a line with transverse impacts can pass
arbitrarily close to another component of the wall in between.
We control the latter instability by occupation times and the former
by summing losses over the actual itinerary.

\subsection{A collar that includes near misses}\label{sec:collar}

Fix $a=L^{-1}$ for large $L$. Remove initial points with $r(x)<a$, and points that at
any arclength in $[-D,2L+D]$, $D=2+\operatorname{diam}\Omega$, satisfy
\begin{equation}\label{eq:collar}
r(x_s)\le a^2,\qquad |\nabla r(x_s)\cdot v_s|\le a .
\end{equation}
The losses are $O(a)$ and $O((L+D)a^2)$, respectively. Indeed the absolute normal
component is continuous through reflection and Lipschitz along the path with constant
bounded by $\|\nabla^2 r\|_\infty$. For arclength $a$ after a visit the component is at
most $Ca$, and $r\le Ca^2$ by integration. This enlarged set has volume $O(a^3)$ by tube
coordinates and the equatorial sphere band, also for $d=2$. Integrate occupation time
over the interval enlarged by $a$ and divide by $a$. More explicitly,
if $J=[-D,2L+D]$ and $C_a$ is the enlarged collar, invariance gives
\[
 a\,\meas\{z:\text{\eqref{eq:collar} holds at some }s\in J\}
 \le\int_X\int_{J+[0,a]} \mathbf{1}_{C_a}(z_s)\,ds\,dL
 \le C(|J|+a)a^3 .
\]
The visit set is measurable since the two scalar functions in
\eqref{eq:collar} are continuous in time along every regular path.
This proof uses no lower curvature
bound. In particular a very flat near miss is included.

All remaining collisions in the interval have incidence $\alpha=|v\cdot n|\ge a$.
Consecutive hits are separated by at least $c_\Omega a$, since $\ell\ge c_\Omega\alpha$
at either end of any chord by Taylor's formula for $r$ on short chords. In $r\le a^2$
the absolute derivative of distance exceeds $a$. On each free segment a point with $r\le
c a^2$ is within arclength $r/a$ of an impact in one time direction, by following
decreasing $r$. We always use this assertion with room to extend the observation
interval.

\subsection{The mean reciprocal stopping time}\label{sec:cost}

At each hit let $\alpha$ denote the absolute normal component of the
unit direction. The logarithmic charge below will control the product
of inverse incidence factors in the reflection construction.

\begin{lemma}\label{thm:cost}
At each hit charge $w=1+\log(1/\alpha)$. Let $s_*(z)$ be the arclength of the first
positive hit at which the cumulative charge exceeds $L$. Then
\begin{equation}\label{eq:cost}
\int_X (1+s_*)^{-1}\,dL\le C_\Omega/L .
\end{equation}
\end{lemma}
\begin{proof}
On each flight put $f=w_{\rm next}/\ell$. Then
\[
\|f\|_2^2=\int \frac{w_{\rm next}^2}{\ell}\,d\mu
 \le C\int\frac{(1+\log(1/\alpha))^2}{\alpha}\,d\mu<\infty ,
\]
using the terminal incidence and invariance of flux. The first hit charge has finite
second moment in the suspension since the roof is bounded. In the integral above the factor $\alpha$ in
$d\mu$ cancels the denominator, and
$\int_0^{1/2}(1+|\log\alpha|)^2\,d\alpha<\infty$. The sum by arclength $u$ is
at most this first charge plus $\int_0^u f(z_s)\,ds$. Its $L^2$ norm is at most $C(1+u)$
by invariance. Thus $\meas\{s_*\le u\}\le C(1+u)^2/L^2$. We sum the reciprocal weight
over $s_*\le1$, dyadic intervals up to $L$, and the tail. On $2^i<s_*\le 2^{i+1}$ the
integral is $O(2^i/L^2)$ up to $L$, while the tail beyond $L$
is at most $\meas(X)/L$. This proves \eqref{eq:cost}.
\end{proof}

Separation alone permits $O(L^2)$ impacts up to arclength $L$ after
the collar removal. The charge bound allows us to stop much sooner on
individual rays while keeping the mean cost $O(1/L)$.

\subsection{The protected part of an orbit}\label{sec:protected}

Put $h=\lambda^{-1}$, $\delta=\sqrt h$, $\varepsilon=h^\beta$, $P_h=h^2 A$ for the smooth problem of Theorem~\ref{thm:C},
$U(t)=\exp(-itP_h/h)$, and let $U_0$ be its whole-space counterpart. With a fixed real
$L^2$-normalized Gaussian $g$, use
\[
g_{x,p}({\mathsf x})=\delta^{-d/2}e^{ip\cdot({\mathsf x}-x)/h}g(({\mathsf x}-x)/\delta).
\]
Restriction to $\Omega$ is denoted by a superscript $\Omega$.
For a smooth scalar amplitude $\varphi$ with bounded derivatives on
$\R^d$ and a constant unit vector $e\in\mathbb C^{r_0}$ write
$g^{\varphi}_{x,p}=\varphi g_{x,p}e$. We take $\varphi$ to be a smooth extension
of a fixed amplitude on the closure. The initial profile
$\varphi(x+\delta Z)g(Z)e$ is uniformly Schwartz. Take $p=\rho v$,
$1/2\le\rho\le2$, so arclength is $2\rho t$ for $t\ge0$.

For a ray retained in Section~\ref{sec:collar} put $s_R$ equal to the infimum of the
times in the definition of $W_{L,\varepsilon}$, with value $+\infty$ for the empty set. Take
\[
\Tobs(z)=\tfrac1{16}\min(L,s_*,s_R).
\]
Fix a small constant $s_0>0$ and keep only $\Tobs\ge s_0$, obtaining a set $G\subset X$.
The interval through arclength $8\Tobs$ is before the charge cutoff, has at most $L$
hits and has no indicated near return. By \eqref{eq:collar} and \eqref{eq:cost},
\begin{equation}\label{eq:budget}
\meas(X\setminus G)+\int_G \Tobs^{-1}\,dL
 \le C_{\Omega,s_0}\big(L^{-1}+\int_X W_{L,\varepsilon}\,dL\big).
\end{equation}
Indeed, with $1/(1+\infty)=0$ we have $W_{L,\varepsilon}=(1+s_R)^{-1}$.
On the retained rays,
\[
\frac{1}{1+\Tobs}\le16\left(\frac1L+\frac1{1+s_*}+W_{L,\varepsilon}\right).
\]
This controls the indicator of $\Tobs<s_0$ up to a fixed factor and
also controls $\Tobs^{-1}$ on $\Tobs\ge s_0$. Integrate and add the
collar loss. In particular, this argument uses the reciprocal of each
ray's available time.

\section{Reflection of Euclidean Schrödinger packets}\label{sec:packets}

For a packet following a regular ray we use exact free propagation
on each flight. To join two such waves at a curved wall, we solve for
the outgoing profile in powers of $\sqrt h$. A derivative loss at
every reflection would prevent iteration to logarithmic time. The
leading reflection instead preserves the order of each Schwartz
seminorm. Terms that lose derivatives also increase the expansion order.

\begin{lemma}[Packet comparison]\label{thm:packet}
For $L$ sufficiently large and $L\le c_{\Omega,\beta}\log(1/h)$, uniformly for $z\in G$,
the above $\rho$, and $|t|\le \Tobs(z)$,
\begin{equation}\label{eq:corr}
\left|\langle U(t)(g^{\varphi}_{x,p})^\Omega,(g^{\varphi}_{x,p})^\Omega\rangle
             -\langle U_0(t)g^{\varphi}_{x,p},g^{\varphi}_{x,p}\rangle\right|\le C h^4.
\end{equation}
The constants may depend on $s_0$, the boundary data and the amplitude.
\end{lemma}

The following three steps prove Lemma~\ref{thm:packet}. Throughout
we may reduce the fixed constant $c_{\Omega,\beta}$ finitely many times.

\subsection{The local reflection operator}\label{sec:reflection}

By conjugate symmetry of the autocorrelation only positive times are needed. Between
impacts use exact free solutions. With center $y$, momentum $p$ at reference time $t_0$,
and $\tau=t-t_0$, the free solution with profile $F$ is, up to a constant of modulus
one,
\begin{equation}\label{eq:free}
\delta^{-d/2}e^{i(p\cdot({\mathsf x}-y)-|p|^2\tau)/h}
(\mathcal U(\tau)F)(({\mathsf x}-y-2p\tau)/\delta),\qquad \mathcal
U(\tau)=e^{i\tau\Delta}.
\end{equation}
Changing the reference time along a flight only evolves the profile by $\mathcal U$ and
changes the constant phase. At a hit take $y=0,\ t_0=0$ in orthonormal coordinates, with
inward normal last, boundary ${\mathsf x}_d=\phi({\mathsf x}')$,
$\phi(0)=\dif\phi(0)=0$. Write $p^-=(p',p_d)$, $p^+=(p',-p_d)$, where $p_d<0$, and $J$
for reflection in the tangent plane. Choose the same unimodular constant for both waves
at the hit.

In this calculation $v$ denotes a scaled tangential coordinate.
Set ${\mathsf x}'=\delta v,\ t=\delta w,\ \phi_\delta(v)=\phi(\delta v)/\delta^2$,
$\phi_0(v)=\tfrac12 \phi''(0)[v,v]$. After suppressing the common tangential and time
phase and the normalization, the boundary value for either $p=p^\pm$ is
\begin{equation}\label{eq:scaled}
\mathcal P_{p,\delta}F=
 e^{ip_d^{\rm cur} \phi_\delta(v)}
       (\mathcal U(\delta w)F)(Z_{p,\delta}),\quad
 Z_{p,\delta}=(v,\delta \phi_\delta(v))-2p w,
\end{equation}
where $p_d^{\rm cur}$ is the last component of the current momentum.
For a vector profile, combine the two orthogonal boundary rows into
a single vector. In \eqref{eq:scaled} apply
\[
 P+Q(-\dif\phi(\delta v),1)\cdot(p+\delta D_Z)
                +i\delta^2\sqrt{1+|\dif\phi(\delta v)|^2}\,\Sigma
\]
to the evolved profile before evaluation, with $D=-i\partial$.
The coefficients $P,Q,\Sigma$ are evaluated at the graph point.
The derivative row is the outward Robin condition multiplied by
$i h\sqrt{1+|\dif\phi|^2}$. In particular the Robin term starts
at order two. Use $B_{p,k}$ for the Taylor coefficients of this
boundary operator, including the phase in \eqref{eq:scaled}.

At order zero the operator is
\[
 B_{p,0}F=\chi_p e^{ip_d^{\rm cur} \phi_0(v)}F((v,0)-2p w),
 \qquad \chi_p=P(0)+p_d^{\rm cur} Q(0).
\]
The linear substitution is invertible, with inverse norm $O(1/\alpha)$. In fact, if the output
of the substitution is $Z$, then $w=-Z_d/(2p_d^{\rm cur})$ and
$v=Z'+2p'w$. Here $|p_d^{\rm cur}|=\rho\alpha\ge \alpha/2$.
For profiles $\sum_{j=0}^K\delta^j F^\pm_j$ solve successively
\begin{equation}\label{eq:recursive}
F^+_j= - B_{p^+,0}^{-1}
 \left(B_{p^-,0}F^-_j+
       \sum_{k=1}^j(B_{p^-,k}F^-_{j-k}+B_{p^+,k}F^+_{j-k})\right).
\end{equation}
Start with $F_0(Z)=\varphi(x+\delta Z)g(Z)e$ and $F_j=0$ for $j>0$.
All operator Taylor expansions act on the supplied profiles with
the profiles held fixed, even when those profiles depend on $h$. The order-preserving part of \eqref{eq:recursive},
in the outgoing variable $Z=(v,0)-2p^+w$, is
\[
F(Z)\longmapsto e^{2ip_d \phi_0(v(Z))}\big(Q(0)-P(0)\big)F(JZ).
\]
The matrix is unitary, and only a quadratic phase is introduced. The variables for the two substitutions at the same $(v,w)$
differ by $J$. Dividing by the outgoing phase gives the displayed phase
difference, and $-\chi_{p^+}^{-1}\chi_{p^-}=Q(0)-P(0)$. This gives the two
scalar signs on the respective subspaces.

\subsection{Bounds under repeated reflection}\label{sec:seminorms}

Use the increasing seminorms
\[
\|F\|_k=\sum_{|\gamma|+|\eta|\le k}
                 \|Z^\gamma\partial_Z^\eta F\|_{L^2(\mathbb R^d)}.
\]
Free evolution over bounded flight times preserves the order $k$ with a fixed factor, by
commuting each $Z_j$ through $\mathcal U$ (it becomes $Z_j$ plus a multiple of
$\tau\partial_j$). Orthogonal changes of coordinates also preserve the order.
Multiplication by the quadratic phase preserves the order, with norm at most
$C_k\alpha^{-C_k}$, since each differentiated phase introduces at most one linear factor
per derivative.

Each higher Taylor coefficient in \eqref{eq:recursive} uses finitely many derivatives
and polynomial multipliers. This follows by differentiating \eqref{eq:scaled}, using
$\partial_t \mathcal U=i\Delta \mathcal U$ and the Taylor coefficients of $\phi_\delta$.
The inverse linear substitution and $\chi_{p^+}^{-1}$ cost only powers of $\alpha^{-1}$.
The jets of the varying projections are bounded in the fixed
Cartesian frame and enter only at positive Taylor orders.
Thus for fixed $K$ each term from a lower index costs at most a fixed extra number of
seminorm orders and a factor $C_k\alpha^{-C_k}$. One may first substitute for the lower
outgoing indices at the same hit. Along any term of the resulting triangular product the
index can drop at most $K$ times when traced backwards. Equivalently, estimate profile
$j$ at order $k+(K-j)A_K$, with $A_K$ larger than all single-step order losses. This
proves, for each fixed $k,K$, the bound
\begin{equation}\label{eq:seminorm}
C_{k,K}\exp(C_{k,K}L)
\end{equation}
for all needed seminorms at every flight. The product is bounded by $\prod_i
C\alpha_i^{-C}$ since the total charge is at most $L$. Weighted supremum estimates
follow from Sobolev embedding at higher fixed order. The flight intervals in this iteration are bounded in terms of
the diameter and speed range. The separate comparison wave
$U_0(t)g^{\varphi}_{x,p}$ can evolve for $O(L)$ time after the first reflection.
The same commutation of $Z$ through $\mathcal U(t)$ then costs at most
$C_k(1+L)^k$, absorbed in $C_k e^{C_kL}$. More explicitly, if
$\mathcal N_i$ denotes the sum of the indicated seminorms after $i$
impacts, including all indices up to $K$, then
$\mathcal N_i\le C\alpha_i^{-C}\mathcal N_{i-1}$. Thus
\[
 \log(\mathcal N_i/\mathcal N_0)
 \le C'\sum_{j=1}^i(1+\log(1/\alpha_j))\le C'L.
\]

\subsection{Gluing, the boundary error and the exact solution}\label{sec:error}

Use temporal overlap intervals of radius $b_*=\kappa a^2$ around hits, taking $\kappa>0$
fixed sufficiently small. Include every hit up to $\Tobs+2b_*$ in physical time, a
subinterval of the protected arclength range. Indeed,
$2\rho(\Tobs+2b_*)\le 8\Tobs$ for $L$ large since $\Tobs\ge s_0$.
The intervals are disjoint by the chord bound, and the initial distance
at least $a$ keeps them away from time zero. Turn on the outgoing wave between $-b_*$
and $-b_*/2$ relative to its hit and turn off the incoming wave between $b_*/2$ and
$b_*$, with smooth cutoffs at this scale. In the core both are present.

On the transition where a cutoff changes, that wave's center is on the exterior side at
distance at least $c a b_*$ by Taylor expansion of signed distance. At times outside all
cores any actual center has boundary distance at least $c a b_*$ by \eqref{eq:collar}
and the decreasing-distance observation. The same Taylor estimate holds for the exterior
continuation. Thus cutoff-source terms inside $\Omega$ and unpaired boundary traces away
from the cores are $O(h^M e^{C_M L})$ for any fixed $M$, with any fixed finite number of
derivatives. Indeed each fixed derivative costs only a fixed power of $h^{-1}, a^{-1}$,
and the profiles have arbitrary polynomial decay by \eqref{eq:seminorm}, with $\delta/(a
b_*)=O(\sqrt h L^3)$. The constants in the exponent may increase with the requested
orders.

Inside a core, boundary points outside a fixed smaller graph patch are treated by the
same decay. In the patch the Taylor remainders in \eqref{eq:scaled} through order $K$,
with up to two $v$ derivatives and one $w$ derivative, including their products, are
bounded by $C\delta^{K+1}e^{C_K L}$ after summing the two waves. To see uniformity even
for large scaled variables, use in Taylor's formula any $0\le u\le\delta$ in place of
$\delta$. The integral formula
\[
\phi_u(v)=\int_0^1(1-\theta)\phi''(\theta u v)[v,v]\,d\theta
\]
bounds its fixed derivatives polynomially in $v$. The profiles are evaluated at
$Z_{p,u}$, for which
\[
|Z_{p,u}|\ge c a (|v|+|w|).
\]
Indeed if $|v|\ge 10|w|$ use the tangential part. Otherwise $u|v|^2\le 100 b_*|w|$ and
the normal part dominates for small $\kappa$. Differentiating in $u,v,w$ therefore gives
at most finitely many polynomials absorbed by \eqref{eq:seminorm} and powers of
$a^{-1}$. In particular, the constants required for these scaled derivatives
are independent of the size of the scaled patch.
This proves the remainder assertion by Taylor's formula and \eqref{eq:recursive}.
Restoring the phase, physical derivatives and normalization, the boundary mismatch in
$C^1_t C^2_{\partial\Omega}$ is bounded, conservatively, by
\[
C_K e^{C_K L} h^{(K+1)/2-d/4-5}
       + C_M e^{C_M L}h^M .
\]
The factor $h^{-d/4}$ comes from the packet normalization.
The fixed loss includes division by $h$ for the physical Robin row and three
physical derivatives. Local graph bounds are uniform by compactness.

Let $g_D=P u$ and $g_R=Q\partial_\nu u+\Sigma u$ be the two
physical mismatches of the trial sum $u$. In inward normal coordinates
subtract
\[
 \chi(r)(g_D(y,t)-r g_R(y,t))
\]
with a fixed collar cutoff equal to one near zero. Its value is
$g_D$, its outward derivative is $g_R$ and $\Sigma g_D=0$.
This gives an exact homogeneous boundary condition with the same order of error in
$C^1_t L^2(\Omega)$ and $C^0_t H^2(\Omega)$. At time zero the original wave is exactly
the restriction of the incident packet before this small correction. Unitarity and
Duhamel bound the solution error by the initial lift norm plus $\Tobs/h$ times the
supremum of the residual norm for $ih\partial_t-P_h$. Indeed for the boundary-corrected
sum $u_{\rm app}$ the estimate is
\[
\begin{aligned}
 &\sup_{0\le t\le \Tobs}\|U(t)(g^{\varphi}_{x,p})^{\Omega}-u_{\rm app}(t)\|_2\\
 &\qquad\le \|(g^{\varphi}_{x,p})^{\Omega}-u_{\rm app}(0)\|_2+
 \frac{\Tobs}{h}\sup_{0\le t\le \Tobs}
        \|(ih\partial_t-P_h)u_{\rm app}(t)\|_2 .
\end{aligned}
\]
The spectral evolution itself only requires the initial packet in $L^2$. Taking for
example $K=2d+50,\ M=20$ and decreasing the constant in $L\le c\log(1/h)$ makes this
error $O(h^6)$. No bound on derivatives of the flow at a tangency was used.

\paragraph{Autocorrelation.} For packets centered at $(x,p)$ and $(y,p_1)$
the whole-space inner product is bounded in modulus by
\[
C_m e^{C_m L}\left(1+\frac{|x-y|+|p-p_1|}{\delta}\right)^{-m}.
\]
This follows by decay when the centers separate and by integration by parts in the
scaled spatial variable when the momenta separate. Restricting to $\Omega$ changes it by
$O(h^M e^{C_M L})$ since the testing packet starts at distance at least $a$. In the
overlaps both centers are within $4b_*$ of the boundary and hence far from the testing
center. Before the first overlap the uncorrected trial sum equals the
restricted free wave. The exact solution differs from it by the
boundary lift and the Duhamel error just estimated. After the first overlap the free
center is at least $a/2$ from the initial center, while every actual post-impact center
and momentum are separated in phase space by at least $\varepsilon/2$ by the definition of
$\Tobs$. Here the momentum gap is scaled by $\rho\ge 1/2$.
Choose $m$ with $m(1/2-\beta)>8$, then decrease $c$ again. Since $\varepsilon/\delta=h^{-(1/2-\beta)}$, the
correlation error is $O(h^4)$ even after including the solution error.
This proves \eqref{eq:corr} and Lemma~\ref{thm:packet}.

\section{The fixed short-time trace}\label{sec:short}

Choose a nonnegative, even Schwartz function $k$ of mass one with $\widehat k\in
C_c^\infty((-1,1))$, bounded below by a positive constant near zero in the original
variable. One can square a real band-limited Schwartz function nonzero at zero and
normalize. We use the smooth mixed problem of Theorem~\ref{thm:C}
with a fixed smooth scalar weight $\psi$. Write
$A\phi_j=\mu_j\phi_j$ in an orthonormal basis, $P_h=h^2 A$ and
$U(t)=\exp(-itP_h/h)$. Put
\[
 k_T(u)=Tk(Tu),\qquad F_T(u)=\int_{-\infty}^u k_T(v)\,dv,\qquad
 d\varpi_h^\psi=\sum_j\left(\int_\Omega\psi|\phi_j|^2\,dx\right)
                      \delta_{h\mu_j}.
\]
The measure is in units of $P_h/h$, so the argument of a smoothed
count is $E/h$. Within this section suppress the superscript $\psi$
and put, for $E>0$,
\[
 \mathcal A(E)=r_0 a_d E^{d/2}\int_\Omega\psi\,dx,\qquad
 \mathcal B(E)=b_d E^{(d-1)/2}\int_Y\psi\,\operatorname{tr}(Q-P)\,dS.
\]
The first expansion below estimates how much of the spectral
measure remains after removing the packets. The second determines
the reference count before the sharp cutoff is restored.

\begin{proposition}[Short-time expansion]\label{thm:short}
For fixed sufficiently small $s_0>0$, chosen independently of
$\psi$, and uniformly for $E$ in a fixed neighborhood of $1$,
\begin{equation}\label{eq:short}
\begin{split}
 (k_{s_0}*d\varpi_h)(E/h)&=h^{1-d}\mathcal A'(E)+h^{2-d}\mathcal B'(E)+O(h^{3-d}),\\
 (F_{s_0}*d\varpi_h)(1/h)&=h^{-d}\mathcal A(1)+h^{1-d}\mathcal B(1)
                                +O(h^{2-d}(1+|\log h|)).
 \end{split}
\end{equation}
\end{proposition}
\begin{proof}
We give the normalization and the determination of the primitive,
since applying the sharp counting law here would be circular.

Use $k(v)=(2\pi)^{-1}\int e^{itv}\widehat k(t)\,dt$ and
$\chi=\widehat k$. The spectral theorem gives, distributionally,
\[
 (k_{s_0}*d\varpi_h)(E/h)
 =\frac1{2\pi}\int e^{itE/h}\chi(t/s_0)\Tr(\psi U(t))\,dt .
\]
We work on a slightly enlarged compact energy interval inside
$(0,\infty)$. The unweighted count through $u^2$ is $O((1+u)^d)$
by comparison with $e\Tr\exp(-A/u^2)$ for $u\ge1$ and the leading
heat bound. Thus a smooth energy cutoff equal to one on a smaller
band about 1 leaves $O_\psi(h^M)$ for every $M$ there, by Schwartz
decay and dyadic summation. The same estimate applies to local
traces with bounded cutoffs. Use a finite partition into interior and boundary charts.
Near the boundary take normal coordinates, conjugate the volume
density to coordinate measure and absorb the weight into a spatial
multiplier.

\emph{Microlocal partition.} At high tangential frequencies use
Ivrii \cite[Theorem~7.1.7(i), (7.1.40), and Remark~7.1.10(i)]{I1}.
The problem is elliptic there. The decaying principal normal mode
has nonzero value and nonzero normal derivative at the wall. The
order-zero matrix $\Sigma$ enters the scaled derivative condition
with a factor $h$, leaving the Neumann principal row on the range of $Q$. Thus each principal row satisfies the complementing condition. On the
enlarged band the resulting spectral projector errors are of
arbitrary order, with arbitrary decay in the tangential cutoff
radius. Integration by parts in energy against the cutoff times
$k_{s_0}((E-\cdot)/h)$ costs at most one power of $h^{-1}$ for
one derivative. On the remaining compact set of tangential momenta
take a smooth partition on one side of the kernel with a slightly
larger cutoff equal to one on the other side of each localized trace.
Disjoint symbol supports contribute $O(h^\infty)$ by composition
and the coarse count.

For the boundary correction use
\cite[Theorem~7.2.17(ii), (7.2.68), p.~668]{I1}, with both derivative
indices zero. We spell out the required multidirections. With
$p=E-\xi_n^2-|\xi'|_y^2$ take $\ell'_x=0$ throughout. Near glancing
use a tangential momentum direction parallel to $\xi'$ so that
$-\ell p>0$, also available away from $\xi'=0$ on the real root
set. Near normal incidence take opposite normal momentum directions
at the two distinct roots, each with the sign of its root. Part (ii)
requires no common normal direction. At simple or double real roots
the frozen homogeneous normal problem has no nonzero $L^2$ solution.
In the elliptic zone that space is spanned by
$e^{-\gamma x_n}$, $\gamma=(|\xi'|_y^2-E)^{1/2}$. Its principal
Dirichlet and inward derivative traces are $1,-\gamma$, respectively,
and its normal flux is zero. Either trace thus controls the
scalar space in \cite[Definition~3.1.4]{I1} by increasing
the trace constant. More explicitly, in (3.1.26) the principal
boundary rows have zero derivative in our momentum directions.
Near glancing the tangential derivative of $-p$ in the chosen
direction is uniformly positive, including on the decaying side.
With zero normal flux the boundary penalty on the right is
nonpositive there. Near the two normal roots the normal solution
space in $L^2$ is zero, and Definition~3.1.3 assigns a separate
number to each distinct real root. For rank $r_0$ the frozen problem splits into
these scalar rows in an orthonormal basis adapted to $P(y)$.
In local smooth frames of the two ranges take only their independent
rows, of orders zero and one, omitting empty blocks. The row counts
then sum to $r_0$ as required in (7.1.11). This choice changes no
interior principal symbol.
The same multidirection works for every row. The normal principal
coefficient is invertible, and Green's formula pairs the two trace
spaces with their complementary normal data as in (7.1.14) of
\cite{I1}. This verifies the boundary assumptions in addition to
the smoothness and self-adjointness specified there. Openness \cite[Proposition~3.1.5]{I1} and
compactness give a finite partition in charts and momenta, shrinking
the energy band if needed. Take a common small time. The support
patches can be fixed before inserting $\psi$. Its derivatives affect
the error constants but do not shrink this time.

\emph{Trace and scaling.} Write $x_n$ for the normal coordinate.
By (3.3.43) of \cite{I1}, the operation in (7.2.68) is
\[
 \Gamma''V(x',t)=\int_0^\infty V(x,x,t)\,dx_n .
\]
Integrate its uniform
expansion over the remaining compact tangential chart. Add both
time signs as in \cite[\S~7.2.5]{I1}, taking the difference of the
two boundary values. For a regular coefficient $w$ on the band the convolution,
up to the Fourier normalization, is
\[
 \int s_0\widehat\chi(s_0\tau'/h)w(E-\tau')\,d\tau'
 =h\int\widehat\chi(u)w(E-hu/s_0)\,du
 =2\pi h\,w(E)+O(h^3).
\]
Here one may localize smoothly within the enlarged band. The mass
uses $\chi(0)=1$ and the linear moment vanishes by evenness. Thus
the boundary prefactor $h^{1-d+j}$ gives order $h^{2-d+j}$ in the
density. Keeping its $j=0$ term leaves $O_\psi(h^{3-d})$.

For the free part of the decomposition in \cite[\S~7.2.1]{I1}
we take the Cartesian Laplacian extended across the wall. The
same free kernel works on interior charts. On the enlarged energy
band classical speeds are bounded, and the Fourier phase
$(x-y)\cdot p-t|p|^2$ is nonstationary in $p$ across the fixed
chart margins for sufficiently small time. Thus the extension is
local to arbitrary order. After summing the partition, undoing the
coordinate conjugations and removing the energy cutoff by Schwartz
decay, the free diagonal contributes
\[
 \frac{r_0\int_\Omega\psi\,dx}{(2\pi h)^d}
 \int_{\R^d} k_{s_0}\big((E-|p|^2)/h\big)\,dp
 = h^{1-d}\mathcal A'(E)+O_\psi(h^{3-d}).
\]
Here polar integration gives the density
$\tfrac d2\omega_d E^{d/2-1}$ and evenness kills the term linear
in $h$. In particular there is no free contribution at the next
order. No contact order at glancing was used.

\emph{Identification of the densities.} Denote the two density coefficients
by $\mathfrak a_0(E),\mathfrak a_1(E)$. For a test function $f$ compactly supported in the
positive energy interval, integrate the density against $f(E)dE/h$. Evenness and
Taylor's formula change the result from $\Tr(\psi f(P_h))$ by
$O_\psi(h^{2-d})$, using the coarse count and Schwartz tails. In the trace comparison each eigenvalue in a fixed enlarged
energy interval contributes $O(h^2)$ by cancellation of the first moment,
and summing the tails over dyadic annuli gives $O(h^M)$ for arbitrary
$M$. Consequently
\begin{equation}\label{eq:smtest}
\Tr(\psi f(P_h))=\sum_{j=0}^1 h^{j-d}\int f(E)\mathfrak a_j(E)\,dE+O_f(h^{2-d}).
\end{equation}
The error is uniform for bounded families of tests on a fixed compact interval.
Uniqueness and $P_{h/\sqrt u}=P_h/u$ give $\mathfrak a_j(E)=C_j E^{(d-j)/2-1}$ by
scaling, also on overlapping intervals. Indeed,
applying the trace formula to $f(E/u)$ and comparing the two powers of
$h$ gives $u \mathfrak a_j(uE)=u^{(d-j)/2}\mathfrak a_j(E)$ for each $j$. This
comparison also makes the coefficients independent of the sufficiently small cutoff used
for each interval.

To apply \eqref{eq:smtest} to $e^{-E}$ or a smooth compactly supported function on
$[0,\infty)$, use a smooth dyadic partition $E\asymp u$, rescaling to a fixed annulus
with parameter $h/\sqrt u$. For $C h^2\le u\le1$ the errors are $O((\sqrt u/h)^{d-2})$
on each shell. Above 1 the tests have rapid decay in $u$ with all rescaled derivatives.
Below $C h^2$ the actual trace and the integrated model are both $O(1)$ by the coarse
bound and $d\ge2$. The finitely many nonpositive modes also contribute
$O_\psi(1)$ for tests extended smoothly through zero. The summed error is
$O_\psi(h^{2-d}(1+|\log h|))$. Comparison with the weighted mixed
heat trace \cite[(5.27)--(5.30)]{Vas}
\[
\begin{split}
 \Tr(\psi e^{-P_h})={}&r_0(4\pi)^{-d/2}h^{-d}\int_\Omega\psi\,dx\\
 &+\tfrac14(4\pi)^{-(d-1)/2}h^{1-d}
 \int_Y\psi\,\operatorname{tr}(Q-P)\,dS
 +O_\psi(h^{2-d})
\end{split}
\]
identifies $\mathfrak a_0=\mathcal A'$, $\mathfrak a_1=\mathcal B'$ by the gamma
integral. The same boundary sign follows by integrating the reflected half-space
Gaussian in the inward coordinate.

\emph{Fixing the additive constant.} Average $(F_{s_0}*d\varpi_h)(E/h)$ against a fixed
smooth probability density $\zeta(E)$ supported a little below 1 in the interval. This
equals $\Tr(\psi f(P_h))$ with $f(v)=\int_v^\infty\zeta(E)\,dE$ up to $O(h^{2-d})$ by the
same even convolution. Apply the summed \eqref{eq:smtest}. Integrating the first line of
\eqref{eq:short} divided by $h$ from $E$ to 1 and averaging now gives the second line.
More explicitly, with $Q(E)=(F_{s_0}*d\varpi_h)(E/h)$,
\[
Q(1)=\int\zeta(E) Q(E)\,dE+
       \int\zeta(E)\int_E^1 h^{-1}(k_{s_0}*d\varpi_h)(u/h)\,du\,dE.
\]
Integration by parts gives $\int f\mathcal A'=\int\zeta\mathcal A$
and similarly for $\mathcal B$, since both primitives vanish at zero.
This also accounts for the logarithmic error allowed when $d=2$.
\end{proof}

\paragraph{A unit frequency band on the boundary.}
For the full Hodge Laplacian, or any smooth mixed problem above,
\eqref{eq:bandmass} holds for the ordinary boundary trace of the
nonnegative modes. Here it is important to take a trace \emph{on}
the wall, in place of integration in the normal variable. We give
the details of the change in order. In the same partition use
\cite[Theorem~7.2.17(ii), (7.2.69)]{I1}, with zero derivative
indices, taking the value row in both Cauchy data. In particular
this is the boundary diagonal $\Gamma'_{x'}$ in part (ii), not
the pointwise interior estimate (7.2.66) of part (i), which
would impose equality of the normal directions. The hypotheses
on the multidirection are identical. On the wall the same free
diagonal integral, now integrated against surface area in place of
$\psi\,dx$, is $O(h^{1-d})$. For the reflected part
the prefactor is now $h^{-d+j}$, and integration against
$s_0\widehat\chi(s_0\tau'/h)$ again gives a factor $h$.
The high tangential cutoff estimate (7.1.40) is valid up to the
wall. The spectral tails remain negligible since the form trace
inequality bounds each squared boundary norm by $C(1+|\mu_j|)$.
Consequently
\[
 \sum_j k_{s_0}(1/h-h\mu_j)\|\phi_j|_Y\|_2^2=O(h^{1-d}).
\]
For $h=1/u$, $u\ge2$, $|\sqrt{\mu_j}-u|\le1$ implies
$|1/h-h\mu_j|\le3$. Choose $s_0$ small enough for $k_{s_0}$ to be
positive throughout $[-3,3]$. Positivity gives \eqref{eq:bandmass}.
Subcollections inherit it, and a fixed speed change only requires
covering an interval of fixed length by finitely many unit bands.

\section{Positive trace subtraction and the sharp cutoff}\label{sec:tauber}

The packets used in Lemma~\ref{thm:packet} form part of a positive
resolution of the identity. We estimate their counting errors at their
individual time scales. What remains is a positive measure whose
short-time density is obtained by subtraction.

\subsection{A positive decomposition}\label{sec:positive}

First take $\psi=|\varphi|^2$. Every smooth complex weight is a
linear combination of such weights, since for real $f$ one has
$4f=(f+1)^2-(f-1)^2$. Let $\{e_i\}_{i=1}^{r_0}$ be a fixed
orthonormal basis. Sum the spectral measures of $P_h/h$ in
$(\varphi g_{x,\rho v}e_i)^\Omega$ over this basis and integrate in
$\rho$ against $\theta(\rho)\rho^{d-1}d\rho$, where
$0\le\theta\le1$ is smooth, supported compactly in $(1/2,2)$
and equal to one near 1. For $z=(x,v)\in G$ write $\gamma_z$
for the resulting measure and $\gamma_z^0$ for its whole-space
counterpart. Their total masses are bounded uniformly.

Plancherel on the zero extension, followed by integration of the
translated squared Gaussian, gives for $u\in L^2(\Omega;\mathbb C^{r_0})$
\[
 (2\pi h)^{-d}\sum_i\int_{\R^{2d}}
 |\langle u,(\varphi g_{x,p}e_i)^\Omega\rangle|^2\,dx\,dp
 =\int_\Omega |\varphi|^2 |u|^2\,dx .
\]
Restriction of this integral to the retained centers and directions,
with multiplier $\theta$, decreases it. Apply the identity to each
eigenfunction and sum on bounded spectral intervals. Thus
\begin{equation}\label{eq:positive}
 d\varpi_{\rm rest}=d\varpi_h^\psi-(2\pi h)^{-d}
                     \int_G d\gamma_z\,dL(z)\ \ge0 .
\end{equation}
There is no regularity requirement on the boundary of $G$.
Multiplication of the packet by the amplitude before propagation
is what gives exact positivity for the weighted subtraction.

\subsection{Uniform local convolutions}\label{sec:convolve}

For $s_0\le T\le \Tobs(z)$, \eqref{eq:corr} and Fourier inversion replace $\gamma_z$ by
$\gamma_z^0$ in convolution by $k_T$ or $F_T-F_{s_0}$ with error $O(h^4(1+\Tobs))$.
Indeed the Fourier multipliers are $\widehat k(t/T)$ and $(\widehat k(t/T)-\widehat
k(t/s_0))/(it)$. The second is smooth at zero. On $|t|\le s_0$
the numerator is $O((t/s_0)^2)$ by evenness, and on $s_0<|t|\le T$
it is bounded. Its $L^1$ norm after division by $it$ is therefore
$O(1+\log(T/s_0))$.

For the free packet the spectral variable is $|\rho v+\delta\zeta|^2/h$,
where the measure of $\zeta$, summed over the basis, is
$r_0|\widehat{g_{\varphi,x}}(\zeta)|^2d\zeta$ in the unitary Fourier
convention, with $g_{\varphi,x}(Z)=\varphi(x+\delta Z)g(Z)$. This profile is
independent of $\rho$. Its squared norm is $\psi(x)+O(\delta)$
by the mean value theorem and the first moment of $|g|^2$. If $|\delta\zeta|\le1/8$, then
$E=|\rho v+\delta\zeta|^2$ increases with $\rho$ on the support of $\theta$.
The pushforward of the radial weight has density
\[
 D_\zeta(E)=\frac{\theta(\rho)\rho^{d-1}}{2(\rho+\delta v\cdot\zeta)},
 \qquad
 \rho=-\delta v\cdot\zeta+\sqrt{E-\delta^2|\zeta-(v\cdot\zeta)v|^2}
\]
on the image of that support, extended by zero. The denominator is
bounded away from zero. Both $D_\zeta$ and its first derivative are
uniformly bounded. Near $1$,
$D_\zeta(E)=\tfrac12 E^{d/2-1}+O(\delta|\zeta|)$ by smooth dependence on
$\delta\zeta$ and the identity $\theta=1$ near $1$. The excluded
$\zeta$ have mass $O(h^M)$ for every $M$. Hence, uniformly for $hu$ close to $1$,
\begin{equation}\label{eq:freeconv}
\begin{split}
 (k_T*d\gamma_z)(u)&=\tfrac h2 r_0\psi(x)(hu)^{d/2-1}+O(h^{3/2}),\\
 ((F_T-F_{s_0})*d\gamma_z)(1/h)&=O(h^2).
 \end{split}
\end{equation}
For the first equality use the density $hD_\zeta(hu)$, whose derivative
in $u$ is $O(h^2)$. Convolution against $k_T$ changes it by $O(h^2)$
because the absolute first moment is uniformly bounded. The change of
variables contributes $O(h\delta)$ after integration against
the uniformly Schwartz Fourier densities. The tail absorbs $\|k_T\|_\infty=O(T)$.
For the second equality, $F_T-F_{s_0}$ is odd and has zero integral.
Its absolute first moment is uniformly bounded, since
$|H-F_T|(u)\le C_m(1+T|u|)^{-m}$ for the step function $H$. Pairing it with the same
density gives $O(h^2)$. Both estimates absorb the comparison error
$O(h^4(1+\Tobs))$ since $\Tobs\le L$.

\subsection{From smoothing to counting}\label{sec:step}

Either value of the step $H$ at zero is allowed. Since $k$ is positive
near zero, $k_T\ge cT$ for $|u|\le c'/T$. The first line of
\eqref{eq:freeconv} bounds the $\gamma_z$-mass on every interval of length $c'/T$ near
$1/h$ by $Ch/T$. Sum the step error on consecutive intervals of that length, using
bounded total mass outside a fixed $hu$-neighborhood. Taking $T=\Tobs(z)$ and using the
second line gives
\begin{equation}\label{eq:step}
|((H-F_{s_0})*d\gamma_z)(1/h)|\le Ch/\Tobs(z)+Ch^2 .
\end{equation}
For the remainder measure use \eqref{eq:short}, \eqref{eq:positive} and the first line
of \eqref{eq:freeconv} at $T=s_0$. The leading interior term cancels
over the full phase space, since
\[
 \mathcal A'(hu)-\frac{r_0(hu)^{d/2-1}}{2(2\pi)^d}\int_G\psi(x)\,dL
 =\frac{r_0(hu)^{d/2-1}}{2(2\pi)^d}\int_{X\setminus G}\psi(x)\,dL .
\]
The boundary density is $O(h^{2-d})$ and the integrated packet error is
$O(h^{3/2-d})$. Thus
\[
 0\le (k_{s_0}*d\varpi_{\rm rest})(u)
          \le C h^{1-d}\big(\meas(X\setminus G)+\sqrt h\big)
\]
throughout the same neighborhood. Positivity and the identical interval summation bound
the step error at $1/h$ by this last upper bound. The far tails are $O(h^M)$ for
arbitrary $M$ by $0\le\varpi_{\rm rest}\le\varpi_h^\psi\le
\|\psi\|_\infty\varpi_h^1$, the polynomial counting bound and
Schwartz decay of the step error away from zero. This is the only estimate needed on the
omitted packets.

Combine \eqref{eq:short}, \eqref{eq:positive}, \eqref{eq:step} and \eqref{eq:budget}.
Subtracting the two terms of the smoothed count gives
\[
\begin{aligned}
 h^{d-1}|R_A^\psi(h^{-1})|
 &\le C\left(\int_G \Tobs^{-1}\,dL +
      \meas(X\setminus G)+\sqrt h+h(1+|\log h|)\right)\\
 &\le C'\left(L^{-1}+\int_X W_{L,\varepsilon}\,dL+\sqrt h+h(1+|\log h|)\right).
 \end{aligned}
\]
Since $\sqrt h+h(1+|\log h|)=O(1/L)$, this proves \eqref{eq:dynamic} for large $L\le
c_{\Omega,\beta}\log(1/h)$. For bounded $L$ use the same fixed-time Tauberian bound on
the total measure, giving $O(h^{1-d})$. For larger $L\le\log(1/h)$ apply the result at
$\lfloor c L\rfloor$ with $0<c<\min(1,c_{\Omega,\beta})$. Monotonicity of $W$ in $L$ and
a change of constant prove \eqref{eq:dynamic} for the smooth mixed
problem, first for squares and then by linearity.

\subsection{Bounded Robin terms and weighted projectors}\label{sec:rough}

Ordering two forms controls their counts but need not order their
spectral projectors. We compare the subspaces themselves. In fact
let $A_0$ have the given smooth projection and zero Robin term,
and let $A_1$ add any bounded self-adjoint operator $S_1$ on the
free $L^2$ boundary data. Write $E_i(R)$ for the corresponding
projectors through $R^2$, with the same endpoint convention. We claim
\begin{equation}\label{eq:nuclear}
 \|E_1(R)-E_0(R)\|_{\mathfrak S_1}
 \le C R^{d-1}\mathcal E_\beta(R).
\end{equation}
Here $\mathfrak S_1$ denotes trace norm, and $C$ is uniform for
$\|S_1\|\le M$. Pairing with multiplication by $\psi$ proves the
remaining weighted assertion of Theorem~\ref{thm:C}. This also
allows nonlocal boundary forms, for which there need be no specular
propagation theorem.

Let $\Gamma$ be boundary restriction. For an orthonormal eigenbasis
$A_1 f_j=\nu_j f_j$ one has
\begin{equation}\label{eq:roughmass}
 \sum_{\nu_j\le R^2}\|\Gamma f_j\|^2\le C R^d .
\end{equation}
Indeed let $A_-$ and $A_+$ have boundary operators $-(M+1)I$ and
$MI$ on the free components. Jensen's inequality on each $f_j$
as in \eqref{eq:jensen}, and form ordering, give
\[
 t\sum_j e^{-t\nu_j}\|\Gamma f_j\|^2
 \le Z_{A_-}(t)-Z_{A_1}(t)
 \le Z_{A_-}(t)-Z_{A_+}(t)=O(t^{1-d/2}).
\]
The first two smooth heat coefficients agree. Take $t=R^{-2}$.
The smooth counting estimates and the same ordering give
$|\operatorname{rank} E_1-\operatorname{rank} E_0|
\le C R^{d-1}\mathcal E_\beta(R)$, and both ranks are $O(R^d)$.

Put $P_1=E_1(R)$, $P_0=E_0(R)$. It suffices to bound
$\|(I-P_0)P_1\|_{\mathfrak S_1}$ and the rank difference.
Indeed $P_1-P_0=(I-P_0)P_1-P_0(I-P_1)$, and the two terms have
the same singular values apart from zeros and the excess unit
values accounted for by the ranks. This follows by subtracting
$P_iP_{1-i}P_i$ from the identity on each range, since the two
compressions have the same nonzero spectrum.

Discard the reference frequencies between $R$ and $R+u$,
$u=1/\log R$, at a trace norm cost bounded by their number,
$O(R^{d-1}\mathcal E_\beta(R))$ by the smooth result and the
frequency comparison below (include the lower endpoint for a
strict cutoff). Use reference bands $F$ with
$s=\sqrt{A_0}$ in $(R+v,R+2v]$, $v=2^j u$, $j\ge0$,
where $F$ also denotes the band projection. On these separated
subspaces the form identity gives
\[
 FP_1=-\int_0^\infty
 (\Gamma F e^{-t(A_0-R^2)})^* S_1
 \Gamma e^{t(A_1-R^2)}P_1\,dt .
\]
Indeed on eigenvectors this divides the negative boundary matrix
element by $s^2-\nu_j$. All exponentials here act on the indicated
finite ranges. For $v\le R$ the product of the two Hilbert--Schmidt
norms bounds the integrand in trace norm up to $M$. By
\eqref{eq:bandmass} and \eqref{eq:roughmass}, integration gives
\[
 \|FP_1\|_{\mathfrak S_1}
 \le C\frac{((1+v)R^{d-1})^{1/2} R^{d/2}}{Rv}.
\]
The dyadic sum is $O(R^{d-3/2}/u)$.
For $v>R$ use the multiplicative trace inequality
$\|\Gamma g\|^2\le C\|g\|_2\|g\|_{H^1}$, obtained by integrating
the normal derivative of a cutoff times $|g|^2$ in a collar.
Thus $\|\Gamma F\|\le C v^{1/2}$. On the other side
$\|\Gamma P_1\|_{\mathfrak S_1}\le C R^d$ by rank and
\eqref{eq:roughmass}. The gap is at least $v^2$, so the tail
sums to $O(R^{d-3/2})$. This proves \eqref{eq:nuclear} since
$\mathcal E_\beta(R)\ge1/\log R$.

\subsection{Transfer to the constrained systems}\label{sec:transfer}
Two elementary observations allow us to keep the same exponent
$\beta$. For any fixed $0<c_1<c_2$ and $\beta<\beta'<1/2$,
\[
 \mathcal E_{\beta'}(u)\le C\mathcal E_\beta(\lambda)
 \quad(c_1\lambda\le u\le c_2\lambda),\qquad
 \mathcal E_\beta(\lambda)\ge1/\log\lambda .
\]
Indeed $u^{-\beta'}\le\lambda^{-\beta}$ for large $\lambda$.
Replace each admissible $L$ by $\max(2,\lfloor L/2\rfloor)$,
which is admissible at $u$, and use monotonicity in both cutoffs
in \eqref{eq:W}. The second assertion follows from $L\le\log\lambda$.

In a Cartesian frame the full Euclidean Hodge Laplacian is the
componentwise Laplacian. Its principal projections and smooth
order-zero terms were identified in Section~\ref{sec:hodge}.
For the absolute condition one can also conjugate by the Hodge star.
Hence the smooth estimate applies to the full counts. Removing
harmonic spaces costs $O(1)$. The exact identities \eqref{eq:split}
give the co-closed estimates by finite subtraction. Speed changes in
\eqref{eq:maxwell}, and in the reference counts of
Section~\ref{sec:systems}, are covered by the first observation.

Finally use \eqref{eq:bracket} for the boundary forms
\eqref{eq:curvature} and $K-2\mu W$ of Section~\ref{sec:friction}.
The unit band estimate at the end of Section~\ref{sec:short}
applies to the split Hodge bases. With $R=\lambda$ and
$h=1/\log\lambda$ the dimension loss is
$O(\lambda^{d-2}\log\lambda)$. Moving either reference polynomial
by $h$ costs $O(\lambda^{d-1}/\log\lambda)$, and the reference
remainder at the shifted frequency satisfies the first observation.
This proves Theorem~\ref{thm:C}, without using any qualitative
little-oh estimate.

As a qualitative check, fix $L$ and let the tolerance decrease to
zero. On a regular trajectory from an interior point, any sequence
of such near returns with one to $L$ impacts has a subsequence with
a fixed impact count and a limiting time in $[0,L]$. This time is
positive since the first flight has positive length. It cannot be an
impact since the initial point is interior. Continuity on that flight
therefore gives an exact return. With Theorem~\ref{thm:A}, dominated
convergence in \eqref{eq:dynamic} and then $L\to\infty$ recover
the corresponding little-oh laws, including \eqref{eq:weighted}. To obtain a rate, we must estimate
the integral with $L$ growing.

\section{Near returns from finite reflection jets}\label{sec:jets}

We prove \eqref{eq:sum} and \eqref{eq:quant}. The two states whose
distance is tested in \eqref{eq:W} are interior states, up to the
outgoing endpoint convention. Their time separation is free to vary.
We first eliminate this variable and then bound the constants in the
resulting sublevel estimates. This section is the only one that requires termination of the jet search.

\subsection{The polynomial test and the first two periods}\label{sec:test}
We state the precise finite system from \cite[Appendix A.1]{PW}.
Write $m=d-1$. At order $j\ge1$ take polynomials of total degree at
most $j$ in $2m$ real variables $s$, with values
\[
P_i\in\R^d,\quad l_i\in\R\quad(1\le i\le q),\qquad
 u_i\in\R^d\quad(0\le i\le q),\qquad a,b\in\R^m .
\]
Here $P_{q+1}=P_1$, $u_0$ is incident at $P_1$, and $a,b$ in this
test are line coordinates. Impose the following identities through
total degree $j$ at the origin.
\begin{equation}\label{eq:test}
 \begin{aligned}
 |u_i|^2&=1 &&(0\le i\le q),& u_q&=u_0,\\
 P_{i+1}-P_i&=l_i u_i &&(1\le i\le q),\\
 u_0'&=a u_{0,d}, &&& P_1'&=b+aP_{1,d}.
 \end{aligned}
\end{equation}
Primes denote the first $m$ coordinates. With $n_i=u_{i-1}-u_i$,
require $n_i\cdot\partial_{s_k}P_i=0$ through degree $j-1$ for all
$i,k$. Finally, at the origin impose
\begin{equation}\label{eq:rank}
 u_{0,d}\ne0,\qquad \det d_s(a,b)\ne0,\qquad
 l_i>0,\quad |n_i|^2>0,\quad \operatorname{rank}d_sP_i=m
 \quad(1\le i\le q).
\end{equation}
These are the conditions $T_j(d,q)$. The normal equation bounds the
last rank above by $m$, so positivity of the sum of squares of the
$m$-rowed minors suffices. Testing feasibility uses only polynomial
equations and strict inequalities over the rationals. The assertion
of \cite[Appendix A.2--A.3]{PW} that the search stops matters here.
Infeasibility for a single fixed configuration would leave open the
possibility of configurations degenerating with the order.

Appendix A.7 of \cite{PW} gives a sublevel estimate
for $B^q$ on a fixed compact regular collision set. The constant may
depend on this set and on $q$. To sum over times we need to track that
dependence as the set approaches glancing.

Two small cases distinguish the test index from the order of a
return germ. We have
\[
N(d,1)=1,\qquad N(d,2)=2,\qquad N(d,q)\le N(d,kq)\quad(k\ge1).
\]
One positive edge cannot close. For two edges a first-order solution
in the independent variables $(a,b)$ is
\[
u_0=u_2=(a,1),\quad u_1=-u_0,\quad P_1=(b,0),
 \quad P_2=P_1-u_0,\quad l_1=l_2=1.
\]
The unit relations hold modulo degree two. The last rows of both
position differentials vanish at zero and both have the identity
minor in the $b$ variables. At order two, closure gives
$l_1u_1=-l_2u_0$ through degree two. Squaring and using positivity
of the constant terms yields $l_1=l_2$ to this order, whence
$u_1=-u_0$. The normal equation at $P_1$ makes
$u_0\cdot\dif P_1$ vanish through degree one. Its exterior derivative
must vanish at the origin. Yet
\[
P_1=(b,0)+(P_{1,d}/u_{0,d})u_0,\qquad
 u_0\cdot\dif P_1=\sum_{k<d}u_{0,k}\,\dif b_k+\dif(P_{1,d}/u_{0,d})
\]
to the required orders, using $u_0\cdot\dif u_0=0$ through degree one.
Thus at the origin
\[
\dif(u_0\cdot\dif P_1)=\sum_{k<d}\dif u_{0,k}\wedge\dif b_k\ne0 .
\]
Indeed $a\mapsto\pm a/\sqrt{1+|a|^2}$ has invertible derivative,
and $(a,b)$ are local coordinates by \eqref{eq:rank}. This proves
the two-edge obstruction. Finally a feasible jet repeats at every
multiple of the period, which proves the inequality by truncation.

\subsection{Orders attained by actual billiards}\label{sec:orders}

For $q\ge2$ let $N_{\rm exact}(d,q)$ be the maximum of
$\operatorname{ord}_z(B^q-\id)$ over smooth bounded tables and
regular fixed points of $B^q$. Here the order is the first positive
degree of a nonzero Taylor term and is invariant under a change of
coordinates. Repetitions are allowed. We next identify exactly which
order is tested by the polynomial system. The single-table index
is $N_*$ of \cite[Appendix A.4]{PW}. We relate it to the independent
test, for which one can save a derivative in the return map.

\begin{proposition}[Closing before truncation]\label{thm:closing}
Let $q\ge2$ and $j\ge1$. The test $T_{j+1}(d,q)$ is feasible if
and only if there is a closed regular polygon of positive edge lengths
with a separate smooth mirror germ at each vertex such that the
successive reflections on oriented lines agree with the identity
through degree $j$. In this statement regular means transverse,
with nonzero changes of direction. Intersections are local, with no first-hit
condition. In particular
\[
 1\le N_{\rm exact}(d,q)\le N(d,q)-1,\qquad
 N_{\rm exact}(d,2)=1 .
\]
For independent germs the maximum order is $N(d,q)-1$, and
$N_{\rm exact}(d,q)$ itself is computable.
\end{proposition}
\begin{proof}
Begin with the germs. Use nearby incoming lines as parameters.
Keep their first $q$ contacts but replace the last outgoing direction
by the unit vector from $P_q$ to $P_1$. Use this same vector as
the incoming direction at $P_1$. Because the final oriented line agrees
with the input through degree $j$ and the closing length is positive,
both replacements are $O(|s|^{j+1})$. Indeed the transverse projection
of $P_1-P_q$ on the complement of the final direction vanishes through
degree $j$. Use the actual distance $|P_1-P_q|$ on the last edge
and compute the line coordinates $a,b$ from the replacement and
$P_1$ in a chart with $u_{0,d}\ne0$.

All unit and polygon identities now hold exactly. The normal equations
are unchanged through degree $j$, which is all that $T_{j+1}$ asks.
The line differential is unchanged since $j\ge1$. Each contact map
has rank $d-1$ since intersection with a transverse germ identifies
nearby lines with pairs of a point and a direction, and reflection in
these coordinates is invertible. Truncating at $j+1$ proves feasibility.
The extra degree comes from closing the polygon \emph{before}
truncation, since the normal equations require one degree less.

Conversely, take a solution of $T_{j+1}$. At each vertex rotate
coordinates so that $n_i(0)$ has nonzero last component. Use the
first $m$ coordinates $w$ of $P_i$, translated to zero, as part
of a local parameter system $(w,t)$, by the rank condition. Write
the last coordinate as $f(w,t)$. The $t$ equations give
$n_{i,d}\partial_t f=O(|(w,t)|^{j+1})$. Hence its Taylor polynomial
through degree $j+1$ depends only on $w$. Take that polynomial as
a graph. The $w$ equations say that $n_i$ is normal to the graph
through degree $j$. Since $2u_{i-1}\cdot n_i=|n_i|^2$ to that
order, the incidence is transverse and the specular law holds
through degree $j$. Starting with the lines $(a,b)$, uniqueness
of each transverse intersection jet and the reflection formula now
recover the prescribed positions and directions through degree $j$.
The last line equals the first to that order. The initial line
coordinates have invertible differential, so the result holds in
line coordinates as claimed.

Incoming lines are conjugate to outgoing section coordinates by
intersection and reflection at the initial wall. A ball supplies a
regular polygon of any period $q\ge2$, including a diameter for
$q=2$. To verify $T_1$ at this polygon, choose
first variations tangent to the marked walls so that the variations
at $P_q,P_1$ are independent coordinates and those at each other
vertex have rank $m$. Derive all lengths and unit directions from
the varying edges. The line through the two varying endpoints
has full rank by transverse intersection at both ends. This verifies
$T_1$ without any first-order periodicity assumption. The equivalence
and the first infeasible index give the bounds, including attainment
for independent germs. In particular the two-edge calculation gives
$N_{\rm exact}(d,2)=1$.

To decide whether order at least $j+1$ is attained on a single
table, add the following conditions to $T_{j+1}$. Partition the
marks by equality of their centers. No center may lie in the open
segment of an edge. At each distinct center prescribe one polynomial
defining function $g$ of degree at most $j+1$, positive on the
intended interior side, with unit gradient at the center. For every
visit require $g(P_i)=0$ through degree $j+1$ and the specular
formula with normal $\nabla g(P_i)$ through degree $j$, with
$u_{i-1}(0)\cdot\nabla g(P_i(0))<0$. These are finite real
polynomial tests after clearing the nonzero denominators, with
finitely many partitions. The construction in the first paragraph
shows necessity.

For sufficiency use the common graphs just prescribed. They can
be realized inside a large ball by deleting one small smooth closed
obstacle at each distinct center. In local coordinates with interior
above the graph, take a small sphere tangent from below. Replace its
top cap near the center by the graph, interpolating the two heights
by a smooth cutoff on a still smaller disk. To see that this creates
no extra intersection, all incident half-edges lie above a common
cone $x_d\ge c|x'|$ near the vertex, by strict transversality and
finiteness. The graph is $O(|x'|^2)$ and the upper hemisphere has
nonpositive height. Choose the replacement disk so small that the
interpolant stays above the lower hemisphere. The spheres and caps
can be confined to disjoint neighborhoods missing all nonincident
edges. The complement inside the large ball is connected for
$d\ge2$. Thus the selected intersections are first hits, persist
locally and give the required jets. Testing $1\le j\le N(d,q)-2$
and including the baseline order one computes the maximum.
\end{proof}

\begin{theorem}[Lower bounds at prescribed periods]\label{thm:orders}
Put $m=d-1$ and $r=\lfloor q^{1/m}\rfloor$. For $r\ge3$ there is
a positively curved real-analytic table with a regular orbit of least period
$q$ for which $B^q-\id$ vanishes through degree $r-2$. In particular,
\begin{align*}
 N_{\rm exact}(2,q)&\ge q-1 &&(q\ge2),\\
 N_{\rm exact}(3,q)&\ge \lfloor\sqrt q\rfloor-1 &&(q\ge9).
\end{align*}
\end{theorem}

Callis \cite[Theorem~1]{Callis} obtains high degeneracy by small
perturbations of arbitrary positively curved planar tables, with
period free to vary. We prescribe the period and choose the table.
Treschev \cite[Theorem~1]{Tre} constructs a formal linearization
at a symmetric two-bounce orbit under nonresonance. Here the
linear map is resonant. The point is to postpone all nontrivial
resonances beyond the degrees to be removed, so that the wall
coefficients act independently on the remaining terms.

\begin{proof}
\emph{The linearized polygon.} Let $R$ rotate the first two
coordinates by $2\pi/q$ and fix the others. At $e_1$ use a boundary
patch and its rotations
\[
 Y_f(x)=(1-f(x))e_1+\sum_{j=1}^m x_j e_{j+1},
 \qquad R^iY_f(x),\quad 0\le i<q .
\]
Start with $f(0)=0$, $df(0)=0$ and diagonal Hessian with entries
$\kappa_j$ given below. All patches will be even in every tangent
coordinate. Set $a=\sin(\pi/q)$, $c=\cos(\pi/q)$ and $\ell=2a$.
At the vertices the unit chord directions have inward normal
component $a$ on departure and outward component $a$ on arrival.
The vertices thus form a specular regular polygon once the patches
are embedded in a strictly convex table.

In the rotating frame the map $T=R^{-1}B$ fixes the orbit state,
and $T^q=B^q$ by symmetry. Use the covector of tangential components
of the outgoing direction. The chord length
$S(x,y)=|R Y_f(y)-Y_f(x)|$ gives
\[
 p=-S_x(x,y),\qquad p'=S_y(x,y).
\]
Indeed reflection preserves the tangential covector at arrival.
These equations give symplectic coordinates for the map with
form $\omega=\sum dx_j\wedge dp_j$, since $\dif S=p'\cdot\dif y-
p\cdot\dif x$. We center both momenta at $(c,0,\ldots,0)$.
Equivalently replace $S$ by $S+c(x_1-y_1)$ in the generating
equations. This leaves all second derivatives unchanged. At zero,
$S_{xx}=S_{yy}=\operatorname{diag}(A_j)$ and
$S_{xy}=\operatorname{diag}(B_j)$, where
\[
 \begin{array}{ll}
 A_1=a^2/\ell-a\kappa_1,& B_1=a^2/\ell,\\
 A_j=1/\ell-a\kappa_j,& B_j=-1/\ell\quad (j\ge2).
 \end{array}
\]
Indeed the length Hessian on chord displacements is projection
perpendicular to the chord divided by $\ell$. In the polygon plane
the two projected unit tangents have scalar product
$\cos(2\pi/q)-c^2=-a^2$, and the normal second derivatives give
$-a\kappa_j$. In particular $S_{xy}$ is invertible. Solving the
linearized equations gives a direct sum $M=DT(0)$ of blocks
\[
 \frac{1}{B_j}\begin{pmatrix}-A_j&-1\\ B_j^2-A_j^2&-A_j\end{pmatrix}.
\]
Take
\[
 k_j=r^{j-1},\qquad
 \kappa_1=c^2,\qquad \kappa_j=\frac{\sin^2(\pi k_j/q)}{a^2}
 \quad (2\le j\le m).
\]
Each block has determinant one and trace $2\cos(2\pi k_j/q)$,
with $0<k_j\le r^{m-1}\le q/r<q/2$. Hence $M^q=I$. There are real-linear complex coordinates on the planes with
$x_j=\operatorname{Re} z_j$ and $z_j\circ M=e^{2\pi i k_j/q}z_j$. Indeed for
$\alpha_j=2\pi k_j/q$ take the imaginary part to be
$(x_j\cos\alpha_j-x_j\circ M)/\sin\alpha_j$, using the nonzero
upper-right entry and the characteristic equation. These coordinates
are used only to diagonalize substitution in polynomials.

\emph{The invariant terms.} If $e\in\mathbb Z^m$,
$\sum |e_j|<r$ and $\sum e_j k_j=0\bmod q$, then $e=0$.
The absolute sum with weights is at most $(r-1)r^{m-1}<q$.
Reduction modulo $r$ and division by $r$ successively kill every
digit. Thus below degree $r$ the only invariant complex monomials
under $M$ are $\prod |z_j|^{2b_j}$, with $b_j$ nonnegative integers.

Suppose inductively that $T^q=\id+V_K+O(|(x,p)|^{K+1})$ with
$V_K$ homogeneous of degree $K$, $2\le K\le r-2$. This starts
with $M^q=I$. The degree $K-1$ part of symplecticity gives
$\dif(\iota_{V_K}\omega)=0$. Hence
$\iota_{V_K}\omega=\dif H_n$ with $n=K+1$ and $H_n$ homogeneous
of degree $n$ (contract with the radial field and divide by $n$).
Commutation with $T$ gives $V_K\circ M=M V_K$, so
$H_n\circ M=H_n$. In odd degree $n<r$ this forces $V_K=0$.

\emph{Changing the wall.} Add a homogeneous polynomial $P$ of
degree $n$ to $f$ on every patch. The change of $S$ through degree
$n$ is $-a(P(x)+P(y))$, by the two endpoint normal components.
Consequently the new map agrees through degree $K$ with
\[
 C\circ T\circ C,\qquad C(x,p)=(x,p-a\nabla P(x)).
\]
In fact $p=-S_x$ for the new chord requires the old input momentum
$p-a\nabla P(x)$ and the new output is the old one minus
$a\nabla P(y)$. The invertible mixed Hessian makes all higher
errors of order at least $K+1$ in the map.

The degree-$K$ addition in $C$ has Hamiltonian $aP(x)$ in our
convention. In the iterate, products of two such changes have order
at least $2K-1\ge K+1$ and the unchanged maps transport each
change by their linear parts at this degree. An insertion after
$i$ steps therefore contributes $M^{-i}(C-\id)\circ M^i$.
Indeed an input $w$ reaches $M^iw$ to first
order, and the remaining $q-i$ steps transport the change by
$M^{q-i}=M^{-i}$. The two end insertions coincide to this order
and each intermediate one occurs twice. For any symplectic linear map $D$,
$\iota_{D^{-1}V\circ D}\omega=D^*(\iota_V\omega)$.
Thus the change in $H_n$ is exactly
\begin{equation*}
 2a\sum_{i=0}^{q-1} P(x\circ M^i).
\end{equation*}
For $P=x^{2b}$, $2|b|=n<r$, expand the real parts as
$(z_j+\bar z_j)/2$. The cyclic sum retains only invariant monomials,
giving
\[
 2aq\prod_{j=1}^m
  \left(2^{-2b_j}\binom{2b_j}{b_j}|z_j|^{2b_j}\right).
\]
These are nonzero multiples of the entire invariant basis at degree
$n$. We can cancel $H_n$ with an even polynomial without changing
any lower order. Induction gives the stated vanishing, including
$r=3$ where only the linear step is needed.

For example, in dimension three at $q=25$ the frequencies are
$1,5$ and $r=5$. There is no invariant cubic. At degree four the
averages of $x_1^4,x_1^2x_2^2,x_2^4$ are respectively
\[
 \tfrac38 |z_1|^4,\qquad
 \tfrac14 |z_1|^2 |z_2|^2,\qquad
 \tfrac38 |z_2|^4 .
\]
In particular the mixed wall coefficient cancels the mixed term
without affecting the other two. This removes the entire cubic
part of the return map.

\emph{Realization.} The prescribed polynomial $f$ has positive
definite Hessian near zero. Compare with
$f_0=1-\sqrt{1-|x|^2}$ on a small cap. Replace $f_0$ by
$f_0+\chi(f-f_0)$ there, where
\[
 \chi(x)=\vartheta\bigl(D^{-1}\log(\rho/|x|)\bigr)
\]
and $\vartheta$ is smooth, between zero and one, zero on $(-\infty,0]$
and one on $[1,\infty)$. Set $\chi(0)=1$. Since
$|x||\nabla\chi|+|x|^2|\nabla^2\chi|\le C/D$ and $f-f_0$ vanishes
to second order, the Hessian is a convex combination of the two
Hessians plus $O(D^{-1})$. Choose disjoint fixed larger caps with
a common positive Hessian lower bound, then $D$ large and $\rho$
small. The resulting surface is embedded and $C^1$ close to the
sphere. For pairs of sufficiently close points the tangent plane
at the first strictly supports the second by strict convexity of
the graph on a larger cap, or by the sphere inequality off the
modified caps. The distance defining close pairs can be fixed
before decreasing $\rho$, by keeping the modifications inside the
inner halves of the larger caps. For the remaining pairs strict
support follows by compactness and $C^1$ closeness. Hence the
bounded region is strictly convex (it is the interior of the
intersection of the supporting half-spaces, as is seen by taking
a closest boundary point to an exterior point). In particular the
chords used above are first flights. The construction preserves
dihedral symmetry and the vertices are distinct.

\emph{Analytic realization.} The resulting smooth surface has a
positive smooth radial function on the unit sphere by $C^1$ closeness.
Approximate this function in $C^{q+2}$ by polynomial restrictions,
matching its jets through degree $q+1$ at all vertices. Here are
details of the interpolation. A smooth compactly supported extension
to an annulus, convolved with a narrow Gaussian, is entire on
complex space and approximates the extension in $C^{q+2}$ on the
sphere. Taylor polynomials give the same density. The finite jet
evaluation map on smooth functions is onto by disjoint cutoffs.
Its image on polynomial restrictions is a dense linear subspace
of a finite-dimensional space, hence the whole space. Fix a linear
right inverse there with polynomial values and correct the vanishingly
small jet errors. Averaging over the finite symmetry group preserves
the matched jets. The radial graph is real analytic and retains
positive curvature and strict support by $C^2$ closeness. The local
graph jets still agree through degree $q+1$, so reflection jets
through degree $q$ are unchanged.
\end{proof}

For $d=2$, $q\ge3$, the dihedral construction gives vanishing
through degree $q-2$.
One can also arrange first nonzero degree exactly $q-1$ if only
cyclic symmetry is required. Before gluing, vary the coefficient of
$x_1^q$. The same insertion calculation at $K=q-1$ changes the
coefficient of $z_1^q$ in the Hamiltonian by $2aq/2^q$ per unit
change, since this harmonic survives the sum. Avoiding at most one
coefficient suffices. For odd $q$ this last perturbation need not
preserve reflection symmetry. The analytic approximation then averages
over the cyclic group only. For $q=2$ the separate two-hit
argument already gives exact order one. For $q=4$ repetitions change the picture. Among two-bounce orbits
the sharp orders of $B^4-\id$ are $7,5,3$ in dimensions $2,3,\ge4$,
respectively \cite[Appendix A.6]{PW}. The two-step differential
at a fourth-iterate identity differential is $-I$, outside the
nonresonance assumption (B1) of Jin and Zhang \cite{JZ}.
The same sharp orders occur on positively curved analytic tables.
Indeed the facing graph jets in that proof, at unit separation,
both have quadratic part $|x|^2/2$. Prescribe their jets through
order eight at the two poles of a sphere of radius $1/2$. The
logarithmic cutoff and polynomial interpolation above apply without
symmetry averaging, preserving all reflection coefficients through
degree seven and making the diameter a first flight. This application
uses the explicit jets and upper bounds of \cite[Appendix A.6]{PW},
independently of its formal path theorem.

\subsection{The exact order for triangles}\label{sec:triangles}

The single-table values for periods two and three are also proved
in \cite[Appendix A.5]{PW}. We give a direct proof for triangles
which determines the independent test index as well. The computation is a finite-order version of the
curvature identity of Wojtkowski \cite[\S~4, (9)--(11)]{Woj}.
See also Merenkov and Zharnitsky \cite[Proposition~4.1]{MZ}
for the planar identity at a fixed point with identity differential,
and Vorobets \cite{Vor} for the measure-zero theorem in arbitrary
dimension. To use the identity at a single orbit we need to control
its error at nearby triangles that need not be periodic.

\begin{proposition}\label{thm:triangle}
For all $d\ge2$, $N_{\rm exact}(d,3)=2$ and $N(d,3)=3$.
\end{proposition}
\begin{proof}
In the polygon construction of Theorem~\ref{thm:orders} take $q=3$
and all $k_j=1$. The linear calculation alone gives $M^3=I$,
with curvatures $1/4,1,\ldots,1$. The same realization gives a
positively curved analytic table, so $T_2$ is feasible.

Suppose conversely that three independent mirrors give an identity
through degree two. The reference triangle is noncollinear since three
reversals on a line cannot recover the initial orientation. Take local coordinates $w$,
centered at the orbit, consisting of the first two marks $P_1,P_2$.
Their oriented chord and inverse reflection at $P_1$ determine the
input line. The third mark $P_3=P_3(w)$ is obtained by reflection
at $P_2$. Let $S$ be perimeter on the product of the three mirrors,
$\ell_{ij}=|P_i-P_j|$, and $H_{ij}$ the blocks of its Hessian in
the product metric.

At $(P_1,P_2,P_3(w))$ one has $\nabla S=O(|w|^3)$. Indeed closing
the last edge changes its direction and the input direction by
$O(|w|^3)$, and each gradient is the tangential part of a direction
difference. Differentiating this smooth defect in $P_1$ with $P_2$
fixed gives $H_{i1}+H_{i3}D_1P_3=O(|w|^2)$ for $i=1,2$. Hence
\begin{equation}\label{eq:triangle}
 H_{11}=H_{13}H_{23}^{-1}H_{21}+O(|w|^2).
\end{equation}
Here the mixed blocks are invertible by transversality, as also
seen in the following calculation.

Set $a_i=\cos(\theta_i/2)$ for the interior angles $\theta_i$.
Choose the mirror normals to point along incoming minus outgoing
velocity at the reference triangle. At the nearby triangles they
differ by $O(|w|^3)$ from the normalized differences of the two
directed chord velocities. Use as first tangent vector the
normalized sum of the two directed unit velocities and complete
by a common orthonormal frame perpendicular to the triangle,
adjusting the frames by $O(|w|^3)$ on the mirrors. In these frames
\[
 H_{ij}=\ell_{ij}^{-1}
 \operatorname{diag}(a_i a_j,-I_{d-2})+O(|w|^3),\qquad i\ne j .
\]
Indeed the cross derivative of chord length is minus the pairing
of the projections perpendicular to the chord, divided by its
length. The in-plane projections have opposite signs and lengths
$a_i,a_j$. This also shows why transverse directions cannot
alter the first entry in \eqref{eq:triangle}.

Fix $P_1$ and turn the outgoing direction by $t$ in the original
triangle plane. The input line remains in that plane, so $P_3$
is within $O(t^3)$ of it by the assumed return. The first tangent
at $P_1$ is fixed to this order. Let $k$ be its normal curvature
with the chosen outward normal, using the sign convention of
Section~\ref{sec:systems}. The first entry of $H_{11}$ is
$a_1^2(\ell_{12}^{-1}+\ell_{13}^{-1})-2a_1 k+O(t^3)$.
The two projected squared lengths give the first term and the
ambient gradient has outward component $2a_1+O(t^3)$.
Equation \eqref{eq:triangle} equates this to
$a_1^2\ell_{23}/(\ell_{12}\ell_{13})+O(t^2)$.
The cosine law gives
$S(\ell_{12}+\ell_{13}-\ell_{23})=4\ell_{12}\ell_{13}a_1^2$,
whence
\[
                         k S=2a_1^3+O(t^2).
\]
But $S'(0)=0$ by stationarity. For the departing unit vector $v(t)$
we have $a_1(t)=|v(t)\cdot\nu_1|+O(t^3)$. Thus $a_1'(0)\ne0$,
since normal departure would make the triangle collinear. This contradiction excludes $T_3$
by the jet equivalence in Proposition~\ref{thm:closing}.
\end{proof}

\subsection{Closing the last flight}\label{sec:close}

Retain the collar restrictions of Section~\ref{sec:collar}. Use finitely many choices of
signed coordinate axes so that the initial unit direction is
\[
u_0=(\xi,1)/\sqrt{1+|\xi|^2},\quad |\xi|\le\sqrt d .
\]
Write $z=(x,\xi)$ in this chart. The density of $dL$ is bounded by a dimensional
constant. For the first $q$ impacts put
\[
\begin{aligned}
 P_1&=x+l_0u_0,\qquad P_{i+1}=P_i+l_i u_i &&(1\le i<q),\\
 u_i&=u_{i-1}-2\frac{u_{i-1}\cdot\nabla r(P_i)}{|\nabla r(P_i)|^2}
                   \nabla r(P_i) &&(1\le i\le q).
\end{aligned}
\]
Define the length and defect
\begin{equation}\label{eq:defect}
l_q=(P_1-P_q)\cdot u_q,\qquad
 F=(u_q-u_0,\ P_1-P_q-l_q u_q).
\end{equation}
If a return in $W_{L,\varepsilon}$ occurs after these $q$ hits, write $x_s=P_q+b u_q$, $b\ge0$. Since
\[
P_1-P_q=(b+l_0)u_q+(x-x_s)+l_0(u_0-u_q),
\]
we have $|F|\le C_\Omega \varepsilon$, $l_q\ge a/2$ for $\varepsilon\ll_\Omega a$. Here $l_0\ge a$. The
final time can vary freely in this argument. In particular the case $q=1$, where
$l_q=0$, cannot occur in this range. The remaining lengths are at least $c_\Omega a$,
and lengths and positions are bounded above in norm by a fixed constant. More precisely,
projecting onto $u_q^\perp$ bounds the
positional part of $F$ by $(1+l_0)\varepsilon$. Projection onto $u_q$
bounds $|l_q-(b+l_0)|$ by the same quantity. Since
$l_0\le\diam\Omega$, both conclusions hold uniformly in $q$.

\subsection{Uniform polynomial bounds on a branch}\label{sec:branch}

Fix $d,q$, $n=n_q$. The following definition of an integer $A=A(d,q)$ uses just rational
polynomial operations and quantifier elimination. Use a real box parameter $U\ge
100+d+q+n$. Take \emph{independent} defining function jets $r_i$ of order $n+2$ at the
hits. Require their values to be zero, their gradients to have norm one, and all entries
in absolute value at most $U$. Impose the displayed hit and reflection equations at the
center, $|x|,|P_i|\le U,\ |\xi|\le2\sqrt d$, $U^{-1}\le l_0,\ldots,l_{q-1}\le U$, and
\[
|u_{i-1}\cdot\nabla r_i|\ge U^{-1}.
\]
No common hypersurface or first-hit inequality is imposed. Compute the jets through
order $n+1$ of $l_i,P_i,u_i,l_q,F$ in $z$ by implicit differentiation of $r_i(P_i)=0$
and \eqref{eq:defect}. More explicitly, at each successive hit solve for each
positive-degree coefficient of the incoming length from the corresponding coefficient of
the incidence equation. Its multiplier is $u_{i-1}\cdot\nabla r_i$ at the center.
Substitute the result in the reflection formula, which uses one additional
derivative of the defining function. The positive-degree coefficients of $l_q$ are obtained from the projection
in \eqref{eq:defect}, without a new incidence equation. Thus these jets are continuous
semialgebraic functions on compact fibers. The square root specifying $u_0$ is the
positive root. All these operations can be encoded over the rationals.

Use $w=(x',\xi)$, holding $x_d$ fixed. For the lower bound also require $l_q\ge U^{-1}$. Then
\begin{equation}\label{eq:lower}
\max_{\substack{0\le j\le n,\ \text{components }i\\
        v\in\{0,\ldots,n\}^{2d-2}\setminus\{0\}}}
       |\partial_{v/|v|}^{\,j} F_i|>0
\end{equation}
where order zero means the value. Indeed the integer grid detects every homogeneous
polynomial of degree at most $n$ by univariate interpolation in each variable. Suppose the
maximum vanished. The case $q=1$ is excluded by $l_q>0$.
For each prescribed defining jet take its polynomial representative,
which defines a regular local mirror at the hit. The incoming line
variables are $a_{\rm line}=\xi$, $b_{\rm line}=x'-\xi x_d$, with
invertible differential in $w$. The jets in the box are those of
these actual local intersections. The two components of the defect
say that the last direction agrees with the first and the last line
passes through $P_1$, both through degree $n$. Thus the return on
oriented lines agrees with the identity through degree $n$.
Proposition~\ref{thm:closing} gives a solution of $T_{n+1}$.
Since $n+1\ge N(d,q)$, truncation contradicts infeasibility.
This step is why a test for independent germs suffices even as
distinct contacts approach the same point.

\begin{definition}\label{def:order}
Let $A(d,q)$ be the first integer $A\ge1$ for which on \emph{all} the boxes above, for
\emph{all} $U\ge100+d+q+n$,

\begin{enumerate}[label=\textup{(\roman*)}]
\item every component of every partial derivative through order $n+1$ of the indicated
functions is bounded by $U^A$, also \emph{without} the closing-length lower bound,
\item the maximum in \eqref{eq:lower} is at least $U^{-A}$ where the closing-length
lower bound holds.
\end{enumerate}
\end{definition}

Test the two universal sentences for each $A$ by real closed field quantifier
elimination. The search terminates for the following reason. The upper extrema and
inverse positive lower extrema, enlarged to at least one and set to one for empty
fibers, are semialgebraic by projection. They are locally bounded on this half-line by
nesting and compactness, and polynomially bounded at infinity. For the last fact, a
quantifier-free description of the graph forces some nonzero polynomial in its
description to vanish at each graph point, since otherwise the graph would have
interior. For all sufficiently large $U$ discard any polynomials in $U$ alone, and apply
the univariate polynomial root bound to the others in the value variable. Ratios of
polynomial coefficients grow at most polynomially. This also proves the assertion
without any complexity theorem about quantifier elimination.

\subsection{Continuing and counting branches}\label{sec:cover}

Write $n=n_q$ and $A=A(d,q)$. We use the following explicit
exponents and box sizes.
\begin{equation}\label{eq:exponents}
\begin{split}
 k&=100+d+q+n,\qquad R=B_q(L),\qquad U=R^k,\\
 D_1&=10A+10n+100,\qquad m_1=2d-1,\\
 p(d,q)&=k\left((D_1+5)m_1+25q+3A+10n+100\right).
 \end{split}
\end{equation}
For large $L$, uniformly for $q\le L$, actual near-return centers lie strictly inside
the bounds of the boxes. In particular, incidence and all incoming lengths exceed
$10/U$, the closing length exceeds $10/U$, and the upper bounds on positions, lengths
and derivatives of $r$ can be taken as $U/10$. The tube radius exceeds $U^{-1}$. The
threshold for these assertions depends on the domain and dimension only. In
\eqref{eq:sum} one has $\varepsilon=\lambda^{-\beta}=o(1/L)$. Constants such as $C_\Omega$ in
\eqref{eq:defect} are at most $U$ for large $L$.

Subdivide the $z$-box into cubes of side $U^{-D_1}$, recording in addition the bins of
side $U^{-20}$ of the $q$ incoming lengths $l_0,\ldots,l_{q-1}$. There are at most
$U^{(D_1+5)m_1+25q}$ choices, including coordinate charts. Indeed, the coordinate range
is in a box of radius $U$ in
$m_1$ variables, and each recorded length is in $[0,U]$. The factors
$2d$ for signed axes and the rounding of the bin counts fit into the
displayed powers since $U\ge100+d+q+n$. In each nonempty choice start at one actual
near-return center. Continue its transverse intersection roots on the entire cube, even
if a continued root ceases to be a first hit. Here are details justifying that this
gives a single branch covering all the recorded centers.

\begin{enumerate}[label=\textup{(\roman*)}]
\item Along a straight segment in the cube the derivative upper bound of
Definition~\ref{def:order} applies as long as the relaxed boxes hold. The change in each
hit, length or direction is then at most $U^{A+3-D_1}$, much less than $U^{-20}$. The
change in each gradient is at most $U^2$ times the hit displacement by the tube bound.
All strict margins persist. The roots thus continue to the end by the implicit function
theorem and compactness. The direction chart also stays inside its enlarged range.
\item At any parameter in the cube two such continuations near the original lengths must
coincide. Induct on the hits. With the preceding state agreed, along the candidate
length interval of radius $3U^{-20}$ the incidence derivative changes by at most $6U^2
U^{-20}$, so the root is unique there. The interval lies in the tube around the
continued impact. This proves smooth gluing of the local continuations and identifies
the roots at every other recorded center, by the same argument using the bins.
Intervening extra contacts on unrecorded lines do not matter.
\end{enumerate}

\subsection{Slicing and summation}\label{sec:slicing}

Pick the derivative in \eqref{eq:lower} at the chosen center. Its change on the cube is
at most $U^{A+n+4-D_1}$ by expanding a unit directional derivative and using the partial
derivative bound of order $n+1$. Its absolute value is therefore at least $U^{-A}/2$. If
its order is $j\ge1$, slice the cube by lines in that unit direction. On each slice the
set $|F_i|\le U \varepsilon$ has length at most
\[
2(j+1)\big(2j!(j+1) U^{A+1} \varepsilon\big)^{1/j}.
\]
Indeed if the set has positive length $\ell'$, choose $j+1$ points
$t_0,\ldots,t_j$ separated by $\ell'/(2(j+1))$. After each choice
remove the interval of that radius about the chosen point. Up to $j$
removals have total length strictly less than $\ell'$. Writing $g$
for the restriction of the chosen component to the line, the divided
difference formula at an intermediate point $\theta$ gives
\[
\frac{U^{-A}}{2j!}\le\frac{|g^{(j)}(\theta)|}{j!}
  =\left|\sum_{i=0}^j\frac{g(t_i)}{\prod_{k\ne i}(t_i-t_k)}\right|
  \le (j+1)U\varepsilon\left(\frac{2(j+1)}{\ell'}\right)^j .
\]
One may take limits from smaller lengths. The orthogonal projection of
the cube lies in a ball of radius $\sqrt{m_1}U^{-D_1}$, hence has volume
at most one. For $j=0$ there are no recorded points unless $2U^{A+1}\varepsilon\ge1$, when the trivial
bound suffices. Using $U\ge n+d+100$, $0<\varepsilon<1$, and bounded chart density, every choice
contributes at most $U^{3A+10n+100}\varepsilon^{1/n}$. Here $j!\le U^j$ and $\varepsilon^{1/j}\le \varepsilon^{1/n}$.
For $j=0$, the
nonempty case implies $1\le (2U^{A+1}\varepsilon)^{1/n}$. Let $\mathcal R_q$
consist of points satisfying the restrictions of Section~\ref{sec:collar}
with a near return in
\eqref{eq:W} after $q$ impacts. Summing the estimates over the choices
in Section~\ref{sec:cover} gives
\begin{equation}\label{eq:tubes}
\meas(\mathcal R_q)
                  \le B_q(L)^{p(d,q)} \varepsilon^{1/n_q}.
\end{equation}
Thus the implicit compact-set constant has been replaced by a power of explicit
derivative and separation bounds with a computable exponent. For fixed $q$ its
dependence on $L$ here is polynomial. The argument gives no bound on its degree
uniform in $q$.

Since $0\le W_{L,\varepsilon}\le1$, add the $O(1/L)$ collar loss and sum \eqref{eq:tubes} in
\eqref{eq:dynamic} to obtain \eqref{eq:sum}. At a qualifying $L$ in \eqref{eq:rate} each
summand is at most $B_q(L)^{-3}$, so their sum is at most $L^{-11}$. Every fixed $L$
eventually qualifies. This proves \eqref{eq:quant} and the divergence in
Theorem~\ref{thm:D}. Bounded $L$ and the case $\Psi_\Omega=1$ are covered by the
fixed-time bound at the end of Section~\ref{sec:step}. The estimates
are uniform in $q\le L$ once $L$ exceeds a domain-dependent threshold.

A finite order by itself gives little information about the size of
the saving. Even with sublevel constants equal to one, a hypothetical
order $e^q$ would give $\lambda^{-\beta/e^q}\to1$ for
$q\asymp(\log\lambda)^\alpha$ and any fixed $\alpha>0$.

\section{Analytic convex tables and algebraic walls}\label{sec:analytic}

For \eqref{eq:analytic} and \eqref{eq:algebraic} of
Theorem~\ref{thm:D}, we return to \eqref{eq:dynamic} and dispense with
both inputs of \cite{PW} in the convex analytic case.
Until Section~\ref{sec:nonconvex} suppose $\Omega$ is convex and $Y$ is
real analytic. A direct product of the inverse
incidences can cost $\exp(C L^2)$ in $L$ reflections. That bound
counts the same grazing singularity repeatedly. We work instead
with transverse variations of oriented lines, measuring angular
variation over one chord. The resulting cost is $\exp(C L)$ even
where curvature vanishes. This scale determines how far we must
propagate a lower bound on the connected real section.

Ivrii \cite[Theorems~7.4.17 and 7.4.19, pp.~696--697]{I1}
gives two comparisons. The first, attributed there to Vassiliev, under the strong convexity hypotheses
of Theorem~7.4.10 and analyticity, gives qualitative nullity of
periodic trajectories meeting the wall. In a bounded Euclidean table
every straight trajectory meets it. The second gives a stronger
$O(h^{1-d+\delta})$ remainder for some $\delta>0$ for an ellipse,
elliptic annulus, ball or spherical annulus. The first supplies no
quantitative near-return estimate and the second is specific to those
tables. For \eqref{eq:analytic} we need such an estimate also for
general analytic convex tables, including points of zero curvature.
For comparison, Weinreich \cite[Theorem~1.5]{Weinreich} proves
qualitative nonperiodicity for planar algebraic tables with
algebraically independent coefficients, allowing nonconvex tables.
In \eqref{eq:algebraic} convexity provides a single real branch
and the degree controls its complex valency.

\subsection{Comparable incidences at both ends of a chord}\label{sec:chords}

Use the closure $\overline M=\{(y,v):y\in\partial\Omega,\ |v|=1,\ \alpha=v\cdot
n(y)\ge0\}$ in position and velocity coordinates, with smooth ambient metric. On its
interior the collision map is $B$ of Section~\ref{sec:flux}. For any chord, its two
absolute normal components are comparable with uniform constants, and for some finite
integer $k_0\ge2$
\begin{equation}\label{eq:chord}
c\alpha\le\ell\le C\alpha^{1/(k_0-1)}.
\end{equation}
To verify this, no tangent line can contain a boundary segment. Otherwise its
intersection with the analytic hypersurface extends across either endpoint by the
one-variable identity theorem, contradicting boundedness. Thus every chord between
distinct points is transverse by convexity, and compactness handles chords away from
zero length. In analytic tangent graphs take the height $f(t)$ in an arbitrary unit
tangent direction. It is convex with $f(0)=f'(0)=0$. Some derivative of order at least
two is nonzero by the same line argument. Compactness of the unit tangent bundle gives a
common $k_0$ and a positive lower bound on $\max_{2\le j\le k_0}|f^{(j)}(0)|$, with
uniform bounds on higher derivatives of any fixed order.

For tangential length $s>0$ small put $H_s=\max_{0\le j\le k_0-2}|f^{(j+2)}(0)|s^j/j!$.
Then $H_s\ge c s^{k_0-2}$. The functions $f''(su)/H_s$ on $[0,1]$ differ by $O(s)$ from
polynomials with largest absolute coefficient one. Every sequential limit along
$s\downarrow0$, after subselection, is a nonnegative nonzero polynomial. Thus both their
integrals with weights $u$ and $1-u$ are bounded above and bounded away from zero.
Multiplying by $s^2 H_s$ gives respectively $s f'(s)-f(s)$ and $f(s)$. Dividing by chord
length, with the harmless normal normalization at the other end, gives the two
incidences. The chord length is comparable to $s$, so both incidences
are comparable to $sH_s$. The bounds $c s^{k_0-2}\le H_s\le C$
give \eqref{eq:chord} and comparability.

\subsection{Transverse variations at a flat point}\label{sec:variation}

At a hit $y$ let $\alpha$ be the incidence and let $\ell_-,\ell_+$
be the incoming and outgoing lengths. For a short incoming chord
let $e$ be the unit tangential direction of travel at $y$. Write
$\mathrm{II}$ for the nonnegative second fundamental form with
outward normal. We claim
\begin{equation}\label{eq:balance}
 \ell_+\asymp\ell_-,\qquad
 \mathrm{II}_y(e,e)\le C\alpha/\ell_- .
\end{equation}
Use the graph at $y$ in the direction $e$. If the tangential
lengths are $s_\pm$, specular reflection says
\[
 f(-s_-)/s_-=f(s_+)/s_+=\alpha/\sqrt{1-\alpha^2}.
\]
Both chords are short together by \eqref{eq:chord} and comparability
of the endpoint incidences. At the \emph{same} scale $s$ the two
ratios $f(\pm s)/s$ are comparable to $sH_s$ by the preceding
argument, since reversing $e$ preserves $H_s$. It is nondecreasing
in $s$, so equality of the ratios at $s_-,s_+$ makes the scales
comparable. Also $\mathrm{II}_y(e,e)=f''(0)\le H_{s_-}$.
This proves \eqref{eq:balance}. For chords bounded away from zero
the required estimates follow by compactness, with any choice of
$e$ at normal incidence.

Let $\Pi_v$ be projection perpendicular to $v$. At $w=(y,v)\in M$
give a variation $(\dot y,\dot v)$ the norm
\[
 \|(\dot y,\dot v)\|_w=|\Pi_v\dot y|+\ell(w)|\dot v|.
\]
It is a norm since $v$ is transverse. The differential of $B$ has
uniformly bounded norm from $w$ to $Bw$. To prove this write
$y'=y+\ell v$, $v'=R_{y'}v$, $n=n(y')$, and now let $\alpha=|v\cdot n|$.
Then
\[
 U=\Pi_v\dot y'=\Pi_v\dot y+\ell\dot v,\qquad
 \Pi_{v'}\dot y'=R_{y'}U .
\]
In the tangent plane at $y'$ write $\dot y'=t e+z$ with $z\perp e$
and $e$ the tangential flight direction. Thus
$|U|^2=\alpha^2 t^2+|z|^2$. The derivative of reflection is
\[
 \dot v'=R_{y'}\dot v-2(v\cdot\dot n)n-2(v\cdot n)\dot n,\qquad
 \dot n=D n(y')\dot y' .
\]
The last term costs at most $C|U|$. For the middle one, \eqref{eq:balance} with $\ell_-=\ell$ and
boundedness of the shape operator give
\[
 |v\cdot\dot n|\le |t|\mathrm{II}_{y'}(e,e)+C|z|
                   \le C |U|/\ell .
\]
Multiplication by $\ell(Bw)\asymp\ell$ proves the claimed bound.
In particular the factor $1/\alpha$ from the displacement along
$e$ is always paired with curvature in that direction.

\subsection{Complex neighborhoods of iterates}\label{sec:complex}

Fix $q\le L$. Choose a large constant $K_0$ and put $b_L=e^{-K_0 L}$.
On the compact cap $\mathcal C_L=\{w\in M:\alpha(w)\ge b_L\}$
the first $L$ incidences and chord lengths are all at least
$e^{-C L}$ by \eqref{eq:chord} and incidence comparability.
The cap is connected since the base is connected and the fibers
contract to the inward normal. In fixed analytic charts the components of
$F_q=B^q-\id$ in ambient position and velocity extend about each
real center in $\mathcal C_L$ to complex balls of radius
\begin{equation}\label{eq:radius}
                 r_L=e^{-C_0 L}
\end{equation}
with a uniform upper bound. We justify the passage from the preceding
real derivative estimate to this complex radius.

Take a finite family of analytic charts with fixed margins and bounded
holomorphic extensions, including defining functions and the normal.
For a chord of terminal incidence $\alpha'$ the derivative of the
incidence equation in length has magnitude at least $c\alpha'$.
In a complex length disc of radius $c_1\alpha'$ the linear term
dominates the quadratic error on the circle. Changing the input by
at most $c_2(\alpha')^2$ preserves this domination for small $c_2$.
Rouché's theorem and the implicit function theorem give a unique
holomorphic root there. On real inputs it remains positive by
\eqref{eq:chord}, hence is the physical next hit by convexity.
Thus at each real point of the itinerary the coordinate map for
one reflection extends to a ball of radius at least $e^{-C L}$
and has second derivatives at most $e^{C L}$ on a smaller ball
by Cauchy's estimate.

Use the norms just constructed at the successive \emph{real centers},
transferred to coordinate increments and extended to complex vectors
by the same formula with Hermitian lengths. Relative to fixed chart
norms the upper bound is constant and the lower bound is $e^{-C L}$
since $|\Pi_v\dot y|\ge\alpha(w)|\dot y|$ on the tangent plane.
The real differential has a fixed bound in consecutive norms, also
after complexification. In those norms the Taylor remainder of a
single step at an increment of size $t$ is bounded by $e^{C L}t^2$,
including the coordinate norm changes. Hence for $t\le e^{-C_1 L}$
with $C_1$ large, a step is defined and the new deviation is at most
$C_2 t$, with $C_2>1$ fixed. Starting below $C_2^{-L}e^{-C_1 L}$
keeps every step in its chart. This proves \eqref{eq:radius} after
enlarging $C_0$, which we also take larger than $K_0$.

There is a real point of the cap where $|F_q|\ge c e^{-K_0 L}$ for every $1\le q\le L$.
Start with incidence $b_L$. By \eqref{eq:chord} and comparability the total length up to
hit $L$ is at most $C L(C^L b_L)^{1/(k_0-1)}$. The sum of angular changes in Euclidean
norm is at most $2L C^L b_L$. Take $K_0$ large so that every chord has projection at
least half its length in the initial direction. The first length is at least $c b_L$.
Summing the projections in the initial direction bounds
the position displacement below by half the first length. This proves
the assertion simultaneously for all $q\le L$.

\subsection{Small values on real balls}\label{sec:log}

The next estimate explains the difference between the two rates.
For bounded analytic functions the cost of moving to a neighboring
ball can be proportional to the logarithm already accumulated.
A valency bound makes the additional cost independent of that logarithm.

\begin{lemma}\label{thm:log}
Let $f$ be holomorphic of modulus at most one on the complex ball
of radius $10$ in $\mathbb C^m$, with $f(0)\ne0$. Put
$H=\log(1/|f(0)|)$, $J(x)=\log(1/|f(x)|)$. On the real unit ball
\[
 \int_{|x|\le1} J(x)\,dx\le C_m(1+H).
\]
Suppose in addition that each restriction $z\mapsto f(zv)$,
$v\in S^{m-1}$, is constant or takes almost every complex value
at most $p$ times on $|z|<9$, $p\ge1$. Then
\begin{equation}\label{eq:additive}
 \int_{|x|\le1}(J(x)-H)_+\,dx\le C_m p .
\end{equation}
\end{lemma}
\begin{proof}
Write $g(z)=f(zv)$, $M_j=\max_{|z|\le j}|g(z)|$ and
$D=\log(M_5/M_1)$. We first show that
\[
 \int_0^1\log(M_1/|g(t)|)\,dt\le C(1+D).
\]
Interpolate at $k$ real nodes of $[0,1]$ and evaluate at a point
$z_*$ where $|g(z_*)|=M_1$, $|z_*|\le1$. The contour formula
for the error on $|z|=5$ bounds it by $(5/4)2^{-k}M_5$, since
each factor $|z_*-t_i|/|z-t_i|$ is at most $1/2$. Choose
$k=\lceil4(1+D)\rceil$. If $|g|\le M_1e^{-u}$ on a set of length
$l>0$, take $k$ ordered nodes there separated by $l/(2k)$.
The sum of the absolute Lagrange coefficients is at most
\[
 (4k/l)^{k-1}\sum_{i=0}^{k-1}\frac1{i!(k-1-i)!}
 \le (C/l)^{k-1}.
\]
The error is less than $M_1/2$, so $l\le C'e^{-u/(k-1)}$.
Integration over $u\ge0$ gives the claim. Since
$M_1\ge e^{-H}$ and $D\le H$, polar integration proves the first
assertion.

For the second we recall the elementary valency argument for a
Bernstein inequality, cf.\ \cite[\S\S~2.3 and 3]{RY}. For almost every $w$ with
$|w|>M_1$, Jensen's formula for $g-w$ between radii $1$ and $8$
bounds the increase of the circular mean of $\log|g-w|$ by
$p\log8$. Average in the argument of $w$ at almost every radius
$R>M_1$. The angular mean of $\log|a-w|$ is
$\log\max(|a|,R)$, so the mean of $\log^+(|g|/R)$ on $|z|=8$
is at most $p\log8$. Let $R\downarrow M_1$. The Poisson bound
for this nonnegative subharmonic function on $|z|\le5$ gives
$D\le(13/3)p\log8$. This also holds for constant slices.
Now $(J(tv)-H)_+\le\log(M_1/|g(t)|)$. Integrate in polar
coordinates, using $t^{m-1}\le1$, to obtain \eqref{eq:additive}.
\end{proof}

\paragraph{Counting values on an algebraic wall.}
Take a square-free nonzero polynomial $G$ vanishing on $Y$.
Choose local analytic graph charts by omitting one position and
one velocity component, using the smooth wall and the unit sphere
to make the charts, even where $\nabla G=0$. The regular points
of $G$ are dense on the wall by the resultant argument below
in Section~\ref{sec:nonconvex}, which uses no billiard theorem.
The points where all $q+1$ marked positions are regular are
therefore open dense in $M$, since each $B^i$ is a local
diffeomorphism and position projection is open.

Restrict a component of $F_q$ to a complex line in such coordinates
inside the balls of \eqref{eq:radius}, leaving a fixed margin.
We claim that on this disc the restriction is constant or has
valency at most $C^q$ for almost every value. First take a line
centered at one of the open dense points.

Indeed take the line parameter and the two missing components as
variables. At each step introduce a length $t$ and a new pair
$(y',v')$, imposing the polynomial equations
\[
 \begin{split}
 y'&=y+tv,\qquad G(y')=0,\\
 (n'\cdot n')(v'-v)&=-2(v\cdot n')n',\qquad n'=\nabla G(y').
 \end{split}
\]
All products are complex bilinear. After adjoining the equation
that the selected component equals a specified value we have a
square system in $3+(2d+1)q$ variables of bounded degree.
The initial equations are $G(y)=0$ and $v\cdot v=1$.
At the center these determine the omitted coordinates with
invertible Jacobian, as does each subsequent block for its new variables. For the length the derivative is $\nabla G(y')\cdot v$,
and for reflection the denominator is $n'\cdot n'$. All the polynomial identities continue holomorphically from the
real chart. The determinants are nonzero at the center by
transversality and regularity there. Their zeros on the line are
isolated, and we exclude the countably many values attained there. For a nonconstant slice and a
regular value the last equation has nonzero derivative along the
branch. Its solutions there are therefore nonsingular isolated
solutions of the square system. The exceptional critical values
have area zero.

For completeness, a square system in $b$ variables of degrees
less than $D_0$ has at most $D_0^b$ nonsingular solutions. Add
$\tau X_i^{D_0}$ to equation $i$. Every finite selection of
nonsingular solutions persists for small nonzero $\tau$.
The quotient by the perturbed equations is spanned by the
$D_0^b$ monomials with individual powers below $D_0$, by reduction
of total degree. Evaluation on distinct solutions is onto by
polynomial interpolation. This proves the bound even if the original
system has other components. It gives the asserted $C^q$ uniformly
in the line and the iterate. To remove the restriction on the
center, translate the line to nearby regular centers in the same
complex chart. If a value had more than $C^q$ distinct preimages
on a nonconstant limiting slice, surround a finite selection by
disjoint discs compactly inside the slice. By Rouché's theorem
every sufficiently close slice would take every value in a small
open disc about that value in each of these discs. This contradicts
the almost-everywhere bound. Thus even singularities of the
polynomial equation cost no extra factor.

\subsection{Propagation along a connected cap}\label{sec:cap}

Choose a component of $F_q$ with the indicated lower bound up to a dimensional factor at
the witness. Divide it by $e$ times a uniform upper bound, taken
at least one, on all the complex balls. Call the result $f$, so
$J=\log(1/|f|)\ge1$. For
$\varrho=c r_L$ the preceding local estimate holds in uniformly comparable coordinate
balls around every point of the cap. In particular, from a point with $\log(1/|f|)\le H$
it bounds the integral of that logarithm in an ambient metric ball of radius $\varrho$
by $C H \varrho^{\dim M}$, after decreasing $c$. Balls of radius $\varrho/20$ centered
in the cap have intersection with the cap of volume at least $c' \varrho^{\dim M}$. This
follows from the fixed regular collar coordinate $\alpha$ near zero and compactness
elsewhere.

Take a maximal $\varrho/20$-separated net of the cap containing the witness. It has at
most $C \varrho^{-\dim M}$ points and the graph joining centers at distance at most
$\varrho/4$ is connected by the covering and connectedness. Starting at the witness,
suppose a point within $\varrho/20$ of a center has logarithm at most $H$. The integral
bound about that point supplies a point in the next center's $\varrho/20$-ball inside
the cap with logarithm at most $C' H$, by the volume lower bound. Propagating along a
spanning tree and integrating over the covering balls gives
\[
\int_{\mathcal C_L}\log(1/|f|)\,d{\rm vol}
                        \le \exp(\exp(C L)).
\]
Indeed, the initial $H$ is $O(L+1)$. With $N\le\exp(C L)$
net points the maximum propagated bound is $O((L+1)(C')^N)$, and
the sum of the volumes of the covering balls is bounded.
Taking the normalizing upper bound at least one, we have
$\log(1/|f|)\ge\log(1/\eta)$ on $|F_q|\le\eta$.
Consequently, for $\eta$ small,
\begin{equation}\label{eq:logball}
\mu\{y'\in \mathcal C_L: |F_q(y')|\le\eta\}
       \le \frac{C\exp(\exp(C L))}{\log(1/\eta)}.
\end{equation}
Here $d\mu=\alpha\,dS_y\,dS(v)$ has bounded density in position and velocity coordinates.

For an algebraic wall use \eqref{eq:additive} on each
coordinate ball, scaled from radius $\varrho$ up to fixed chart
factors. If a point in the current small ball has $J\le H$, then
the integral of $(J-H)_+$ over the neighboring small ball in the
cap is at most $C C_3^q\varrho^{\dim M}$. Its volume lower bound
therefore gives a point with $J\le H+C_4^q$. The coefficient of
$H$ is exactly one. Starting from the same witness we obtain a
bound $O(L+1)+NC_4^q\le e^{C L}$ along the tree. One further
application of \eqref{eq:additive} and summation over the covering
balls gives
\begin{equation}\label{eq:alglog}
 \mu\{w\in\mathcal C_L: |F_q(w)|\le\eta\}
 \le \frac{C e^{C L}}{\log(1/\eta)} .
\end{equation}
This proof uses only the degrees and regularity of the incidence
equations, with no separation estimate for their coefficients.

\subsection{Passage back to the interior}\label{sec:finish}

For retained interior points the preceding hit has incidence at least $a=1/L$ by the
negative-time part of \eqref{eq:collar}. In particular it belongs to the cap. Backward
projection onto this hit is stable under a phase change of size $\varepsilon\ll a^2$, with
displacement $O(\varepsilon/a)$ by the same simple-root estimate. The starting point has wall
distance at least $a$, and convexity makes the continued backward intersection the
actual one. After $q$ impacts the preceding outgoing state is $B^q$ of the original
preceding state. Thus a near return implies $|F_q|\le C L \varepsilon$. Suspending
\eqref{eq:logball} costs at most a diameter factor. For fixed $0<\beta<1/2$ and
$\varepsilon=\lambda^{-\beta}$ one has
$\log(1/(C L \varepsilon))\ge(\beta/2)\log\lambda$ for all sufficiently
large $\lambda$ and $L\le\log\lambda$. Adding the collar loss and summing $q\le L$ in
\eqref{eq:dynamic} bounds the normalized remainder by
\[
C/L + C L\,\exp(\exp(C L))/\log\lambda
\]
whenever $L\le\log\lambda$ and $\lambda$ is large. Take $L=\lfloor
c\log\log\log\lambda\rfloor$ with sufficiently small $c>0$. Indeed, take $Cc<1/2$. Then
\[
\exp(\exp(C L))\le \exp((\log\log\lambda)^{1/2})
 =o\bigl((\log\lambda)/L^2\bigr).
\]
This proves \eqref{eq:analytic}. With \eqref{eq:alglog} the second
error is $C L\exp(C L)/\log\lambda$. Taking
$L=\lfloor c\log\log\lambda\rfloor$ with $Cc<1/2$ proves
\eqref{eq:algebraic} in the convex case.
For fixed $L$ one can also let $\eta\downarrow0$ in
\eqref{eq:logball}. Taking a countable union over $L$ gives
\eqref{eq:pm} for analytic convex tables without \cite{PW}.
Consequently the qualitative conclusions of Theorems~\ref{thm:A},
\ref{thm:B} and~\ref{thm:E} in this class are independent of
both companion inputs.

\subsection{Algebraic walls without convexity}\label{sec:nonconvex}

We now prove \eqref{eq:algebraic} whenever a nonzero polynomial
vanishes on $Y$. A line may have several candidate next hits. Instead
of propagating an estimate across the set where the first hit changes,
we admit all transverse choices at once. The price is the use of
\cite[Theorem B]{PW} for local mirrors. We need only its assertion
that a transverse reflection branch which is the identity on an open
set of oriented lines has zero action
$\sum_{i=1}^q (u_{i-1}-u_i)\cdot P_i$. Alternatively, an open
identity with positive closing length would supply the tests of
Section~\ref{sec:test} at every order.

\paragraph{A uniform volume estimate.}
Fix a degree bound $D$. Let $G_c$ range over polynomials of degree
at most $D$ with coefficient vector $c$ in the closed unit cube
in the sup norm. Fix $1\le q\le L$ and an integer $H\ge L\ge2$.
Use coordinates $w=(x,\widehat u_0)$ omitting one component of the
initial direction, with fixed sign and square at least $1/d$ for
that component. Define $A_{c,\varepsilon}$ in these $m=2d-1$
coordinates by existence of a path satisfying
\begin{equation}\label{eq:pathbox}
\begin{aligned}
 &P_0=x,\quad P_{i+1}=P_i+t_i u_i,\quad |u_i|=1,\quad
 H^{-1}\le t_i\le H &&(0\le i\le q),\\
 &G_c(P_i)=0,\quad N_i=\nabla G_c(P_i),\quad
 |u_{i-1}\cdot N_i|\ge H^{-1} &&(1\le i\le q),\\
 &|N_i|^2(u_i-u_{i-1})=-2(u_{i-1}\cdot N_i)N_i &&(1\le i\le q),\\
 &|P_{q+1}-x|^2+|u_q-u_0|^2\le\varepsilon^2 .
\end{aligned}
\end{equation}
All positions lie in $[-H,H]^d$. We claim, with $C>1$ depending
only on $d,D$, that
\begin{equation}\label{eq:pathvolume}
 |A_{c,\varepsilon}|\le C^q H^C\varepsilon^{1/C^q}
 \qquad(0<\varepsilon\le1).
\end{equation}

First $A_{c,0}$ has measure zero for every $c$. At an exact solution
the first $q$ lengths are successively determined on a local analytic
branch by transversality. The final free length is immaterial for the
map on lines. Countably many such neighborhoods cover the solutions.
Positive measure would force the analytic line displacement on one
connected chart to vanish identically, by the zero-set property of
real analytic functions. The initial state projects submersively
onto oriented lines, and each chosen intersection locally depends
only on that line. Thus we have an identity germ at an exact
solution. Its action telescopes to $\sum_{i=0}^q t_i>0$, a
contradiction. This reasoning permits singularities elsewhere on
the polynomial zero set.

Next test whether \emph{some} coefficient vector admits a closed
ball of radius $2^{-b}$ in $A_{c,\varepsilon}$, $b\ge0$ integral.
Writing $\mathcal P$ for the path constraints with auxiliary variables
$\xi$, the test is
\[
 \exists c,z\quad \forall w\quad \exists\xi\quad
 \bigl(|w-z|^2>2^{-2b}\ \lor\
              \mathcal P(c,w,\xi,\varepsilon)\bigr),
\]
with $c$ in its cube and $z\in[-H,H]^m$. For fixed $q,H,b$ the
feasible errors are bounded away from zero. Otherwise pass to limits
of coefficients and centers. For each fixed offset in the closed
ball about zero take a further subsequence of the bounded path data.
Closedness gives the whole ball at zero error for the same limiting
coefficients. The path subsequence may depend on the offset.

Quantifier elimination \cite[Theorem~2.27]{Basu} gives at most
$C^q$ integer polynomials in the error, of degrees at most $C^q$
and coefficient bit lengths at most $C^q(1+b+\log H)$. Indeed
only the innermost block grows, with $O_{d,D}(q)$ variables.
After clearing denominators replace weak inequalities in the path
by equations with square slack variables, then sum squares of
the equations. This keeps the number and degrees of the input
polynomials bounded and their bit lengths $O_{d,D}(1+b+\log H)$,
since $q\le H$. The coefficients of the wall are quantified
variables throughout. A positive lower endpoint, if present, is
a root of a nonzero output polynomial. Removing any power of the
variable and comparing the constant term with the remaining terms
gives
\[
 \varepsilon\ge 2^{-C^q(1+b+\log H)} .
\]
Taking a dyadic radius between one quarter and one half of the
inradius $\rho$ when $0<\rho\le1$ gives
$\rho\le C H^C\varepsilon^{1/C^q}$. For $\rho>1$ use $b=0$
and $\rho\le C H$, increasing the power of $H$.

Finally eliminate just the path variables, keeping $c,w,\varepsilon$
free. The number and degrees of the resulting polynomials are
again at most $C^q$. After specialization discard identically zero
polynomials. Off the remaining zero sets all signs are locally
constant, so these sets cover the boundary. The compact projection
lies within distance $\rho$ of its boundary. Wongkew's tube estimate
\cite[Main Theorem]{Wong} bounds the volume for each such zero set
in a ball of radius $O_m(H)$ by
$C_m\sum_{j=1}^m(C^q\rho)^j H^{m-j}$.
This also gives nullity for empty interior by taking the tube
radius down to zero. Using $\rho\le C H$ proves \eqref{eq:pathvolume}.

\paragraph{Singular defining equations.}
Replace the given polynomial by its square-free part $G$ and
normalize the coefficient vector. For some $\theta>0$,
\[
 |\{y\in Y:|\nabla G(y)|\le t\}|_Y=O(t^\theta) .
\]
Indeed, near any point write the wall as a smooth graph in a
transverse direction where the top homogeneous part of $G$ does
not vanish. In these coordinates $G$ has constant nonzero leading
coefficient in the vertical variable. Its resultant with its vertical
derivative is a nonzero polynomial of the base variables by
square-freeness. The polynomial Bezout identity for the resultant,
evaluated on the graph, bounds its modulus by $C|\nabla G|$ on a
smaller compact patch. A nonconstant polynomial of degree $k$ has
sublevel volume $O(t^{1/k})$ there by slicing along a direction
with nonzero constant $k$th derivative as in
Section~\ref{sec:slicing}. A nonzero constant causes no loss.
A finite cover proves the assertion.

Choose an integer $K>2$ with $K\theta\ge2$. Discard paths hitting
this exceptional wall set for $t=L^{-K}$ before time $L$.
Restricting the disjoint images in Lemma~\ref{thm:imp} to those
hits costs $O(Lt^\theta)=O(1/L)$. After the collar deletion,
$|u_{i-1}\cdot\nabla G|\ge L^{-K-1}$ since the gradient is normal.
The first and last lengths are at least $1/(2L)$ for
$\varepsilon\le1/(2L)$ by the initial wall distance, and intervening
lengths are at least $c_\Omega/L$. Thus $H=L^{K+2}$ suffices for
all large $L$. The direction charts have bounded density. Summing
\eqref{eq:pathvolume} in \eqref{eq:dynamic} gives
\[
 C_\Omega/L+C_\Omega L^{C_\Omega} C^L
                  \exp(-\beta\log\lambda/C^L)
\]
as a bound for the normalized remainder, with dependence also on
the fixed spectral data. Taking $L=\lfloor c_0\log\log\lambda\rfloor$
with $c_0\log C<1/2$ proves the assertion. For example the region
inside an ellipsoid with a strictly interior closed ball removed
is covered by taking the product of the two quadratic equations.

\section{The local spectral function}\label{sec:pointwise}

We finish the proof of Theorem~\ref{thm:E}. To see why the local
problem differs from the trace, consider a source at a single point.
A packet returning with a different momentum has small correlation
with its initial packet, but can have large correlation with another
packet from the same point. We therefore propagate a superposition
and exclude returns in position alone. A radial cutoff lets us test
the sharp projector on an $L^2$ vector without losing a term of order
$\lambda^{d-1}$.

\subsection{An interior point source}\label{sec:source}

Fix $x$ in a compact subset $K\Subset\Omega$. Let $\chi_x$ be a
translate of a real radial cutoff equal to one near the origin and
supported in a ball of radius less than $\operatorname{dist}(K,Y)$.
For $b\in C_c^\infty(\{|p|<2\})$ use the vectors
\[
 f^0_{b,h}(y)=(2\pi h)^{-d/2}
     \int e^{i(y-x)\cdot p/h}b(p)\,dp,\qquad
 f_{b,h}=\chi_x f^0_{b,h}.
\]
Plancherel gives $\|f^0_{b,h}\|_2=\|b\|_2$. The omitted tail is
$O(h^\infty)$ in every fixed Sobolev norm, meaning $O(h^M)$ for
every $M$. Write $\nu_b$ for the spectral measure of $P_h/h$ in
$f_{b,h}$ and $\nu_b^0$ for its free counterpart in $f^0_{b,h}$,
with $P_h=h^2 A$ as in Section~\ref{sec:short}.

Take $b_0$ real and radial, equal to one on a neighborhood of the
closed unit ball. For the step $H$ of Section~\ref{sec:step},
with matching convention at equality,
\begin{equation}\label{eq:source}
 (H*d\nu_{b_0})(1/h)=(2\pi h)^d e_A(h^{-1};x,x)+O_K(h^d).
\end{equation}
Indeed for $0\le h^2\mu_j\le1$ the spherical mean of $\phi_j$
about $x$ equals $\phi_j(x)$ times the spherical mean of
$e^{i\sqrt{\mu_j}(y-x)\cdot v}$ for any fixed unit $v$.
Both satisfy the radial Helmholtz equation with the same regular
initial data. Hence in the pairing against the radial source we may
replace $\phi_j$ by that plane wave times $\phi_j(x)$. Removing
$\chi_x$ in this last integral and using Fourier inversion gives
\[
 \langle f_{b_0,h},\phi_j\rangle
  =(2\pi h)^{d/2}\overline{\phi_j(x)}+O_K(h^\infty)
\]
with the inner product linear in the first entry. The error is uniform
since $|\phi_j(x)|\le C_K h^{-d/2}$ by interior elliptic estimates
after dilation on a ball of radius $h$. The coarse count allows
summation. The finitely many negative modes contribute $O_K(h^d)$
on either side of \eqref{eq:source} by smoothness and
$\|f_{b_0,h}\|_1=O(h^{d/2})$.

\subsection{A fixed-time estimate}\label{sec:fixedlocal}

Write $C_b(t)=\langle U(t)f_{b,h},f_{b,h}\rangle$ and similarly
$C_b^0(t)$. For some $s>0$ uniform on $K$,
\begin{equation}\label{eq:agree}
 C_b(t)-C_b^0(t)=O(h^\infty)\qquad (|t|\le s)
\end{equation}
also after one time derivative. In the free solution the phase is
$(y-x)\cdot p-t|p|^2$. Choose $s$ so that $x+2tp$ stays well inside
$\{\chi_x=1\}$ on this interval. Integration by parts in $p$ gives
rapid decay with all fixed derivatives on the support of
$\nabla\chi_x$ and outside the cutoff. Multiplying the free solution
by $\chi_x$ thus gives an interior trial solution with residual
$O(h^\infty)$. Duhamel proves \eqref{eq:agree}. For the derivative
one can move $P_h/h$ onto the testing vector, whose resulting norm
is $O_b(h^{-1})$, and use the same tail estimate.

Suppose the undifferentiated estimate continues to $|t|\le T$ for
a fixed $T\ge s$. Then
\begin{equation}\label{eq:fixedlocal}
\begin{aligned}
 (k_T*d\nu_b)(u)&=hD_b(hu)+O_{b,T}(h^2) \qquad (hu\text{ near }1),\\
 (F_T*d\nu_b)(1/h)&=\int_{|p|\le1}|b(p)|^2\,dp+O_{b,T}(h^2),\\
 D_b(E)&=\tfrac12 E^{d/2-1}\int_{S^{d-1}}|b(\sqrt E\,v)|^2\,dS(v).
\end{aligned}
\end{equation}
In fact Fourier inversion replaces $\nu_b$ by $\nu_b^0$ with errors
$O(h^\infty)$. For the primitive use
\[
 F_T(u)=\tfrac12+\frac1{2\pi}\int_{-T}^T
     \frac{e^{itu}-1}{it}\widehat k(t/T)\,dt .
\]
The mass difference is $O(h^\infty)$ and near zero the derivative
estimate controls the difference quotient (the factor $1/h$ at
$u=1/h$ is harmless). The free density in $u>0$ is $hD_b(hu)$ by
polar coordinates. Its primitive is smooth in $hu$ near 1. Even
smoothing of the primitive changes its value by $O_{b,T}(h^2)$,
and the tails away from this neighborhood are negligible by finite
mass and Schwartz decay. This proves \eqref{eq:fixedlocal}.

An important consequence is
\begin{equation}\label{eq:localstep}
 \limsup_{h\downarrow0} h^{-1}
 \int |H-F_T|(1/h-u)\,d\nu_b(u)\le C_k D_b(1)/T ,
\end{equation}
where $C_k$ is independent of $b,T$. Partition into intervals of
length $c'/T$ about $1/h$ as in Section~\ref{sec:step}. At each
fixed interval index the mass divided by $h$ has upper limit at most
$C D_b(1)/T$ by \eqref{eq:fixedlocal} and positivity of $k$ near
zero. Throughout the band these quotients are bounded for fixed
$b,T$, while the step errors are bounded by a rapidly summable
sequence in the index, independent of $T$. Outside the band use
bounded total mass. This proves \eqref{eq:localstep} by first
truncating the sum. For $T=s$ the estimates are uniform on $K$.
In particular \eqref{eq:source} and the choice of $b_0$ give
\begin{equation}\label{eq:compactlocal}
 \sup_{x\in K}|e_A(h^{-1};x,x)-a_d h^{-d}|=O_K(h^{1-d}).
\end{equation}

\subsection{Removing the loop directions}\label{sec:noloop}

Now fix any $x$ where almost every direction has a regular complete
orbit without spatial returns in either direction. This includes
$\Omega_*$ from Section~\ref{sec:loops}. Given $T>s$
and $\eta>0$, select a compact set of good directions with complement
of sphere measure less than $\eta$. On these directions both signs
of the orbit are regular and avoid $x$ up to arclength $5T$ after
departure. For $s\le |t|\le T$ and $1/2\le|p|\le2$ the relevant
arclengths lie in $[s,4T]$. There is an open neighborhood of the
compact set with uniform positive separation from $x$ on that
interval and only finitely many transverse hits per ray, uniformly
bounded in number. Indeed extend each itinerary to a nonimpact time
between $4T$ and $5T$. Transversality and compact clearance between
hit neighborhoods give stability up to that time, including continuity
of position across a hit. Use a finite subcover, shrinking patches
to have compact closure in these regular neighborhoods.
The same separation, decreased by a fixed factor, holds if both
the source and the target move from $x$ to the same nearby point.
We choose $K$ above to contain a closed neighborhood of $x$.
Once $T,\eta$ are fixed all the following estimates are uniform
for the source in a sufficiently small such neighborhood.

Take a smooth angular cutoff $\beta$ supported there, $0\le\beta\le1$,
equal to one on the compact set. Choose $\theta$ as in
Section~\ref{sec:positive} and put
\[
 b_g(p)=b_0(p)\theta(|p|)\beta(p/|p|),\qquad b_r=b_0-b_g .
\]
Then $D_{b_r}(1)\le\eta/2$ and $D_{b_g}(1)\le |S^{d-1}|/2$.

We verify \eqref{eq:agree} up to $T$ for $b_g$. In the packet
notation of Section~\ref{sec:protected}, now using a fixed smooth
compactly supported profile $g$ equal to one near zero, we have
\[
 f_{b_g,h}=(2\pi)^{-d/2}h^{-d/4}
      \int b_g(p)g_{x,p}^{\Omega}\,dp+O_{L^2}(h^\infty).
\]
Indeed multiplication by $g((y-x)/\sqrt h)$ instead of $\chi_x$
changes only a rapidly decreasing tail of the Fourier transform
at scale $h$. No resolution of the identity or normalization of
this profile is needed.

For clarity, the construction in Sections~\ref{sec:reflection}--\ref{sec:error}
gives the following spatial estimate on the compact family above.
For some neighborhood $U_x$ of $x$ and every $M$,
\[
 \sup_{p\in\operatorname{supp} b_g,\ s\le t\le T}
 \|U(t)g_{x,p}^\Omega\|_{L^2(U_x)}=O_{M,T,\beta}(h^M).
\]
To see this, use fixed overlap radii small compared with the time
between contacts and the initial distance to the wall. The finitely
many patches give uniform lower incidence and clearance bounds.
Outside overlaps the centers stay away from $U_x$, and within them
both centers stay close to the wall. All profile seminorms at any
fixed expansion order are bounded independently of $h$ by the
finite iteration in Section~\ref{sec:seminorms}. The mixed boundary construction
already includes the Robin term and the corresponding lift.
Taking the Taylor order arbitrarily
large absorbs the fixed derivative losses, the lift and the factor
$T/h$ in Duhamel. Rapid spatial decay of each trial wave proves the
estimate. This uses the spatial construction before the
autocorrelation bound of Lemma~\ref{thm:packet}.

The factor $h^{-d/4}$ in the superposition costs only a fixed power.
The test vector is $O_{L^2}(h^\infty)$ outside $U_x$. Hence $C_{b_g}$
is $O(h^\infty)$ on $[s,T]$, as is $C_{b_g}^0$ by straight flight.
Conjugation handles negative times. This establishes the claimed
extension.

Let $J=(H-F_s)(1/h-P_h/h)$. For $f_g=f_{b_g,h}$, comparing the
two primitives in \eqref{eq:fixedlocal} at $s,T$ and then using
\eqref{eq:localstep} at $T$ gives
\[
 \limsup_{h\downarrow0} h^{-1}|\langle J f_g,f_g\rangle|
 \le C_k D_{b_g}(1)/T .
\]
Apply \eqref{eq:localstep} at $s$ to both $f_g$ and $f_r=f_{b_r,h}$.
Cauchy--Schwarz for $|J|$ bounds the mixed pairing by
$\langle |J|f_g,f_g\rangle^{1/2}\langle |J|f_r,f_r\rangle^{1/2}$.
Thus the upper limit for $f_{b_0,h}=f_g+f_r$ is at most
$C/T+C_s(\sqrt\eta+\eta)$, independently of the cutoff derivatives.
For each fixed
$T,\eta$ the same upper bound applies to the joint upper limit as
$h\downarrow0$ and the source tends to $x$, since the two cutoffs
in momentum can be kept fixed in the chosen neighborhood.
Let $\eta\downarrow0$ at fixed $T$, then $T\to\infty$. By
\eqref{eq:fixedlocal} at $s$ the smoothed mass is
$\omega_d+O(h^2)$. Equation \eqref{eq:source} proves the joint
limit and \eqref{eq:local}, since $d\ge2$. The weighted law up
to the wall was proved in Section~\ref{sec:transfer} by trace
subtraction. In particular it does not require an integrable majorant
for the pointwise error as $x$ approaches $Y$.

\subsection{A maximal estimate on interior compact sets}\label{sec:rms}

We prove \eqref{eq:rms}. The angular cutoff in the preceding argument
cannot simply be fixed for a growing time. Directions may also
interfere in the sharp projector. We group them according to the
time for which they can be followed and estimate a pair at the shorter
of its two times. The resulting square root of the exceptional
measure is the reason for using a moment strictly larger than two.

\paragraph{Near loops.}
The volume bound \eqref{eq:pathvolume} remains true if the last
inequality in \eqref{eq:pathbox} is replaced by
$|P_{q+1}-x|\le\varepsilon$. Only the zero-error argument changes.
On any local branch eliminate $t_q$ by the projection of
Section~\ref{sec:loops}. Positive measure of exact solutions on
the branch would force $F_q$ of that section to vanish identically
on a connected open patch containing an exact solution. Identity
\eqref{eq:loopform} applies to the chosen transverse germs even
without first hits. Thus $D_vu_q[V]=V$ and $u_q=\pm v$ throughout
the patch. The minus sign cannot persist on an open set.
The branch therefore returns the oriented line, again contradicting
positive action by \cite[Theorem B]{PW}. This use of the companion
applies also to the maximal estimate on convex algebraic tables.

Fix $K\Subset\Omega$ and the short time $s$ of
Section~\ref{sec:fixedlocal}, decreasing it below one. Set
\[
 L=\lfloor c\log\log(1/h)\rfloor,\qquad
 a=L^{-4},\qquad \varepsilon=h^{1/12}.
\]
Apply the collar test \eqref{eq:collar} with this $a$ on
$[-6L-D,6L+D]$, at cost $O(L^{-7})$. On the same interval exclude
hits with $|\nabla G|\le L^{-k}$ for a fixed integer $k$ with
$k\theta\ge8$, using the wall sublevel exponent of
Section~\ref{sec:nonconvex}. This too costs $O(L^{-7})$.
To cover every frequency with this integer $L$ at once, put
$\varepsilon_L=\exp(-e^{L/c}/12)\ge\varepsilon$.
Exclude spatial returns within $2\varepsilon_L$ of $x$ after one to
$L$ hits in either direction on this interval. For the remaining
collar and gradient restrictions the modified path estimate applies
with $H=L^{k+10}$, since the first and last lengths are bounded
below by half the distance of $K$ to the wall. Summing over $q$
and reversing the initial direction as needed gives cost $O(L^{-7})$
for small fixed $c$, since $e^{L/c}/C^L$ then grows exponentially
in $L$. Include nonregular paths in these exclusions. Call their
union $B_L\subset K\times S^{d-1}$, so $|B_L|=O(L^{-7})$.

\paragraph{One exceptional-set bound for all frequencies.}
Fix $2<p<3$. The impact count $f$ in a unit time interval belongs
to $L^p(X)$. Indeed repeat Lemma~\ref{thm:cost} with charge one.
The suspension function $1/\ell$ has finite $p$th moment since
$\int_M\ell^{1-p}\,d\mu$ is bounded near grazing by a constant
times $\int_0^{1/2}\alpha^{2-p}\,d\alpha$. The first hit costs one,
and Minkowski's inequality controls the integral on the unit interval.

Let $U$ be the time-one map. The maximal average
$Mf=\sup_{n\ge1}n^{-1}\sum_{j=0}^{n-1}f\circ U^j$ belongs to
$L^p$ as well. For clarity, let $M_N$ truncate the supremum at
$N$ and $F$ be the maximum of zero and the first $N$ partial
sums of $f-t$, $t>0$. On $\{M_N f>t\}$ we have
$f-t\ge F-F\circ U$, and off this set $F=0$. Integration gives
$t|\{M_N f>t\}|\le\int_{\{M_N f>t\}} f\,dL$ by invariance.
Multiply by $p t^{p-2}$ and integrate to get
$\|M_N f\|_p^p\le p/(p-1)\int f(M_N f)^{p-1}\,dL$.
Hölder and monotone convergence prove the claim. Including the
reverse flow gives a nonnegative $Z\in L^p(X)$ such that the
impact count in either direction through length $5T$ is at most
$C_s T Z$ for every $T\ge s$, by rounding up to an integer.
Time intervals may be taken half-open, counting the terminal hit.

For $s\le T\le L$ let $G_T$ consist of data outside $B_L$ with
at most $L$ hits in each direction through length $5T$.
Write $B_L(x)$ and $G_T(x)$ for angular sections. The function
\[
 A_K(x)=1+\int_{S^{d-1}} Z(x,v)^p\,dS(v)
                  +\sum_{L\ge L_0} L^p |B_L(x)|
\]
is integrable on $K$ by the preceding bounds. Markov's inequality
on each sphere gives, simultaneously for all large $L$ and all
these times,
\begin{equation}\label{eq:goodmass}
 |S^{d-1}\setminus G_T(x)|\le C_s A_K(x)(T/L)^p
\end{equation}
for almost every $x$. Indeed the count bound is simultaneous on
a conull set of rays, and the exclusions involve only countably
many integer scales.

\paragraph{Uniformity under angular smoothing.}
At fixed $x$, every direction within $2h^{1/6}$ of $G_T(x)$
can be followed in both signs up to length $4T$ with spatial
separation at least $\varepsilon$ from $x$ on $[s,4T]$.
We detail the margins. Extend the reference itinerary to a
point in $(9T/2,5T)$ at distance at least $c_1 a^2$ in arclength
from any hit. This is possible since $L a^2=o(s)$.
On a flight of bounded length the derivative of the next
intersection equation in length has modulus at least $a$ at
the hit. In an interval of radius $c_2a^2$ about the hit it
retains its sign and modulus at least $a/2$. Perturbations of
position and direction by $o(a^3)$ therefore give a unique nearby
root with error at most $C/a$ times the perturbation. Reflection
and updating elapsed length cost at most the same factor up to
constants. Outside these hit intervals the distance from the wall
is at least $c_3a^3$ by Section~\ref{sec:collar}, taking $c_2<c_1/2$.
Thus there is no earlier hit. Inductively all accumulated errors
are bounded by
\[
 2h^{1/6}(C/a)^{L+2}=h^{1/6-o(1)}=o(\varepsilon).
\]
Here lengths on corresponding flights may be compared by linear
rescaling between their endpoints, with the terminal arclength
fixed. At equal times the extra position error is bounded by the
time discrepancy by unit speed. Incidences stay above $a/2$,
and clearance outside slightly enlarged hit intervals is still
at least a constant times $a^3$. Before the first impact use
straight flight for the separation from $x$. The estimates also
hold on the closure of the smaller $h^{1/6}$ neighborhood.

Let $\chi_T(x,v)$ be the angular smoothing of $\mathbf1_{G_T(x)}$
by a nonnegative rotation-invariant kernel of mass one supported
at distance at most $h^{1/6}$. One may normalize a fixed smooth
bump in $|v-w|^2/h^{1/3}$. Angular derivatives of order $j$ are
$O_j(h^{-j/6})$, and the smoothing preserves angular integrals.
The sets $G_T$ are nested, so the cutoffs decrease with $T$.

Take $T_j=2^j s$ for $0\le j\le J$, with $T_J\le L<2T_J$.
Split $b_0$ of Section~\ref{sec:source} into the following symbols,
listed with their available times:
\[
\begin{array}{ll}
 b_0(1-\theta\chi_{T_1}) &s,\\
 b_0\theta(\chi_{T_j}-\chi_{T_{j+1}}) &T_j,\quad 1\le j<J,\\
 b_0\theta\chi_{T_J} &T_J .
\end{array}
\]
Here $\theta$ is the fixed radial cutoff of Section~\ref{sec:noloop}.
Write $b^{(j)}$ for the rows, starting at zero, $f_j=f_{b^{(j)},h}$
and $m_j(x)=D_{b^{(j)}}(1)$. Then $\sum_j m_j\le C$ and
\begin{equation}\label{eq:masses}
 m_j(x)\le C A_K(x)(T_j/L)^p .
\end{equation}
For $j<J$ this follows from \eqref{eq:goodmass} at $T_{j+1}$
and $0\le\chi_T\le1$. For the final row use $T_J>L/2$.

For any pair $i,j$, the spectral comparison \eqref{eq:agree}
holds for their mixed matrix element up to $\min(T_i,T_j)$,
with $O(h^N)$ for every fixed $N$, uniformly in the indices
and $x$. At short times the same integration by parts works
since each momentum derivative costs at most $O(h^{-1/6})$,
also for the estimate with one time derivative. At longer times
use the packet superposition of Section~\ref{sec:noloop} for
either row. The truncation outside radius comparable to $\sqrt h$
is rapid by integration by parts, gaining $h^{1/3}$ per step.
At any fixed Taylor and seminorm orders the reflection construction
costs at most $\exp(C_N L\log L)=h^{-o(1)}$ since there are at
most $L$ hits of incidence at least $a/2$. Use overlaps of a
sufficiently small constant times $a^2$, taking the terminal
margin above into account. The clearance estimate controls all
unpaired traces. On the ball of radius $\varepsilon/3$ about
$x$ the propagated profiles have rapid decay by
$\sqrt h/\varepsilon=h^{5/12}$, while the testing vector has
rapid decay outside that ball. Arbitrarily high fixed expansion
order absorbs the superposition factor. Negative times follow
by interchanging the rows. These bounds need no derivatives in $x$.

\paragraph{Summing the pairs.}
For $T=\min(T_i,T_j)$ the smoothed pairing at $1/h$ thus equals
its free sharp value up to $O(h^2)$ by the proof of
\eqref{eq:fixedlocal}, using polarization. Indeed radial derivatives
near the unit sphere are bounded independently of all angular
cutoffs, and Fourier inversion costs at most a logarithm for
the primitive away from zero. For either row $l=i,j$, the same
argument for the density and the interval summation give
\[
 \langle |H-F_T|(1/h-P_h/h) f_l,f_l\rangle
       \le C h(m_l+h)/T .
\]
On a fixed energy band about one the radial factors are constant,
so $D_{b^{(l)}}(E)=E^{d/2-1}m_l$ there. Each interval of length
$c'/T$ has mass at most $C h(m_l+h)/T$ by positivity, and the
tail outside the band is rapidly decreasing. Cauchy--Schwarz
therefore bounds the sharp pairing error by
$C h\sqrt{(m_i+h)(m_j+h)}/T+O(h^2)$.
After division by $h$ the error for $i\le j$ is at most
$C\sqrt{A_K(x)}(T_i/L)^{p/2}/T_i+O(\sqrt h)$ by \eqref{eq:masses} and boundedness
of $m_j$. Summing costs at most
\[
 \frac {C\sqrt{A_K(x)}} L\sum_{r\ge0}(r+1)2^{-r(p/2-1)}
       +O((J+1)^2\sqrt h)=O(\sqrt{A_K(x)}/L).
\]
The free sharp pairings sum to $\omega_d$. Equation~\eqref{eq:source}
therefore bounds the normalized error in \eqref{eq:rms} by
$C\sqrt{A_K(x)}$ simultaneously for all sufficiently large
frequencies. Bounded frequencies contribute a bounded function on
$K$ by interior smoothness. This proves \eqref{eq:rms}, and a
countable exhaustion gives the almost-everywhere assertion.

\subsection{An exceptional point}\label{sec:ballcenter}

At the center of the Dirichlet unit ball in $\R^3$ every direction
returns after distance 2. Only the radial sector contributes to
evaluation there, since evaluation equals spherical averaging at
radius zero. The normalized radial modes and frequencies are
\[
 \frac{\sin(k\pi r)}{\sqrt{2\pi}\,r},\qquad \lambda_k=k\pi,
 \qquad k=1,2,\ldots ,
\]
where $r$ here denotes radius. The squared value at zero is
$\pi k^2/2$. Thus $e_A(\lambda;0,0)=\frac\pi2
\sum_{k\le\lambda/\pi}k^2$. At $\lambda=\lambda_k$ the two
one-sided values satisfy the exact identities
\[
 e_A(\lambda\pm0;0,0)-\frac{\lambda^3}{6\pi^2}
       =\pm\frac{\lambda^2}{4\pi}+\frac{\lambda}{12}.
\]
The jump itself is $\lambda^2/(2\pi)$. In particular the interior
order in \eqref{eq:compactlocal} is attained, completing the proof
of Theorem~\ref{thm:E}.

\section*{Scope of the finite checks}
\pdfbookmark[1]{Scope of the finite checks}{scopechecks}
The algebraic checks for Part~\ref{part:one} use rational multiples
of powers of $\pi$ for the universal constants. They test the
Hodge multiplicities and evaluate the two curvature corrections on
a rotation and the radial vector field in the unit ball. The tests
of the clamped roots, scattering phases and clamped plate integral
use floating-point arithmetic. For $1\le m\le16$ the phase test
unwraps the product along 2,501 samples from threshold to normal
incidence and compares with the arctangent sum, including both
endpoint shifts. For Theorem~\ref{thm:E} rational calculations
differentiate one to six ball impacts in dimensions two through four
and check both the length identity and \eqref{eq:loopform}.
The two one-sided values at the center of the three-ball are checked
through $k=1000$ after division by $\pi$.

For balls the numerical counts use interlacing of successive Bessel
orders, starting above the cutoff. Between consecutive radial Dirichlet
poles the logarithmic normal derivative decreases with the eigenvalue.
Indeed, differentiate the radial equation in the eigenvalue with boundary
value normalized to one. Green's identity gives the negative squared
radial norm for the derivative of the outward flux. This determines
the extra count for nonnegative Robin data, including the Neumann
constant mode. Equatorial parity gives the half-ball counts, separation
of variables the cylinder counts, and sums of squares the cube counts.
The half-ball, cylinder and cube have edges and serve only to test
normalizations.

For Part~\ref{part:two} the checks match packet traces through
cubic order in four scalar planar examples and one two-component
example with rotating Dirichlet and Robin rows over the Gaussian
rationals. They include a sign perturbation, rational chords,
projection of the last flight, convex moments, tangent graphs of
even degrees two to ten, divided differences and finite directional grids.
They also test the two-impact obstruction in small dimensions, dyadic
bounds, exponent inequalities and rate inversion on model inputs.
For Theorem~\ref{thm:orders} the tests enumerate short integer
relations and cyclic averages in finite ranges. In a planar hexagon
they solve the flight equations over the rationals with tangent
coordinate $\sqrt3 u$ and inward height
$9u^2/8+513u^4/1024$. Both position and direction return through
degree four with a nonzero fifth-order discrepancy. Closing the
polygon instead gives unit edge directions through degree five
and normal equations through degree four. At degree five the
first and last normal equations fail. For the repeated diameters of Section~\ref{sec:orders}
the scripts iterate the actual reflection law on three planar examples
and on slices in dimensions three and four. They check first nonzero
degrees seven, five and three, respectively. All the checks are finite
examples. In particular they do not test the trace norm estimate
\eqref{eq:nuclear} or certify \eqref{eq:pathvolume} or \eqref{eq:rms}. The general theorems, including the termination of the
searches and all analytic estimates, rely solely on the proofs.

\section*{Lean 4 formalization}
\pdfbookmark[1]{Lean 4 formalization}{formalization}
The accompanying Lean~4 development \texttt{TwoTermWeylLawLean} proves conditional implications for formal versions of Theorems~\ref{thm:A}--\ref{thm:E}, not an unconditional formalization of the paper. The common implication takes a bundle of twelve interface hypotheses, including a companion billiard obstruction from period nine onward, quantitative geometric estimates, spectral representations of the systems, and short-time, packet, and local spectral estimates. For clamped operators of differential order at least four and for the three additional plate problems, the development assumes a smoothed expansion with the prescribed boundary coefficient together with propagation and density bounds, and derives the sharp counting laws for smooth variational trial spaces. The common matrix statement is an abstract count transfer. A separate implication treats fixed scalar nonlocal Robin operators and their quantitative rates. Under additional vector realization, form, heat, and propagation hypotheses, a further implication yields arbitrary-rank weighted and projector trace-norm estimates uniform on fixed operator-norm balls, together with quantitative rates for each fixed problem.

The development spans 1,504 library modules built on Lean~4 and Mathlib with zero \texttt{sorry}, zero custom axioms, zero \texttt{native\_decide}, and zero \texttt{unsafe} declarations in source. A standalone specification-gate and module-wide axiom sweep checks definitional equalities for the formal targets and operator families (including scalar and vector rate families) and verifies across all 21,122 non-unsafe project constant entries (21,064 distinct names) that only the standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound} are used. The frozen source tree passes strict compilation with \texttt{lake --wfail build}, fresh-environment replays with \texttt{leanchecker --fresh} and \texttt{leanchecker-paranoid --fresh}, and independent checking of a zero-panic 21,018-root declaration export stream by the Rust typechecker \texttt{nanoda\_bin} (checking 113,707 declarations with zero errors and only those three axioms). These machine checks verify the internal conditional implications and axiom cleanliness; they do not prove the external analytic, microlocal, or geometric interface hypotheses, and definitional specification gates do not replace mathematical comparison with the prose manuscript.

\section*{Author contributions and use of AI}
\pdfbookmark[1]{Author contributions and use of AI}{contributions}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, and take responsibility for the content of the paper. An AI assistant (Antigravity) contributed to proof exploration, verification scripting, Lean~4 formalization, and manuscript drafting.

\pdfbookmark[1]{References}{references}

\end{document}